\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,footskip=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{xcolor,booktabs}
\usepackage[bottom,flushmargin]{footmisc}
\definecolor{ink}{RGB}{22,60,96}
\usepackage[unicode,pdfauthor={Weijia Wang and Hao Zhang},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Borcherds lifts of meromorphic modular forms}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=1}
\allowdisplaybreaks[1]
\newcommand{\HH}{\mathbb H}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\e}{\mathrm e}
\newcommand{\ve}{\mathfrak e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\FP}{\operatorname{FP}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\gam}{\gamma_{\rm E}}
\newcommand{\mat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\cB}{\mathcal B}
\makeatletter
\newcommand{\firstpageaddresses}{%
  \begingroup
    \def\author##1{}%
    \def\address##1##2{\def\contactname{##1}\def\affiliation{##2}}%
    \def\email##1##2{%
      \@footnotetext{\rule{0pt}{11pt}\textsc{\contactname}%
        \quad\href{mailto:##2}{\nolinkurl{##2}}%
        \newline\affiliation}}%
    \addresses
  \endgroup
  \global\let\addresses\@empty}
\g@addto@macro\@adminfootnotes{\firstpageaddresses}
\makeatother

\title[Borcherds lifts of meromorphic modular forms]{Borcherds lifts of meromorphic modular forms}

\author{Weijia Wang}
\address[Weijia Wang]{School of Mathematics, Shandong University,
  Jinan, Shandong 250100, P. R. China}
\email{weijiawang@sdu.edu.cn}

\author{Hao Zhang}
\address[Hao Zhang]{School of Mathematics, Hunan University,
  Changsha, Hunan 410082, P. R. China}
\email{zhanghaomath@hnu.edu.cn}

\subjclass[2020]{Primary 11F27. Secondary 11F03, 11F30, 11F55.}

\begin{document}

\begin{abstract}
We compute Borcherds lifts of vector-valued meromorphic modular forms
by regularised unfolding of Poincar\'e series on $\Gamma_0(N)$.
The interior poles contribute a sum of residues to the invariant
Laplace equation. At a rational cusp of a lattice of signature $(2,l)$
the same principal parts contribute incomplete Gaussian integrals and
their derivatives. Grouping these terms with the corresponding Fourier
coefficients at infinity gives a normally convergent product. Expanding
Fay's resolvent in both variables gives the Fourier coefficients of
the lift as a function of the pole. The zero orbit determines the jump
of the Weyl vector across each wall. A second unfolding gives an
initial Weyl vector at a rational isotropic plane.
We obtain explicit products for meromorphic functions on modular curves and
for differences of their values. In signature $(2,3)$ we compute the
piecewise linear and real analytic parts of the zero orbit.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:main}
For a weakly holomorphic modular form, the Fourier coefficients at infinity
give the exponents of the Borcherds product \cite[Theorem 13.3]{Borcherds}.
If the form has a pole in the upper half-plane, its Fourier expansion at
infinity is valid only above the highest translate of the pole. Unfolding
the theta integral requires a horizontal integral at every positive height.
Each time the line of integration crosses a pole,
the horizontal integral changes by a residue. Higher order poles also
contribute derivatives of the Gaussian in the theta kernel.

We compute these contributions by regularised unfolding. For each lattice
vector we combine the term from the cusp with the terms from the interior
poles. The resulting product converges normally in a region determined by
the negative Fourier indices at the cusp, independently of the heights
of the interior poles. Expanding Fay's resolvent in the pole variable
expresses the lift in terms of incomplete gamma functions and lifts of
weakly holomorphic forms.

Let $L$ be an even lattice of signature $(2,l)$, $l\ge1$, with quadratic
form $q(\lambda)=(\lambda,\lambda)/2$ and dual lattice $L'$. We write
$k=1-l/2$, $\kappa=2-k$, $\tau=u+iv$, $\e(t)=\exp(2\pi i t)$ and
$q=\e(\tau)$. Put $\Gamma_1=\SL(\ZZ)$, $\Gamma=\Gamma_0(N)$ and
$\Gamma_\infty=\langle T\rangle$, where $T\tau=\tau+1$. We use the Weil
representation $\varrho_L$ on $\CC[L'/L]$ in the convention of
\cite[Chapter 1]{Br}.

Let $f$ be a meromorphic modular form of weight $k$ and type $\varrho_L$
on $\Gamma_1$ with finite principal part at infinity. For an input $F$
on $\Gamma$ we take $f=\Tr_\Gamma^{\Gamma_1}F$. For $\delta\in L'/L$
we read the Fourier coefficients above all the poles and put
\[
 M=\max\bigl(\{0\}\cup\{-\nu:\nu<0,\ c_f(\delta,\nu)\ne0
                                    \text{ for some }\delta\}\bigr),
 \qquad c_f(\delta,\nu)=[q^\nu]f_\delta .
\]

For a positive two-plane $Z$, write $\lambda_Z$ and $\lambda_{Z^\perp}$ for
the orthogonal projections and set
$q_Z(\lambda)=q(\lambda_Z)-q(\lambda_{Z^\perp})$. Following
\cite[(2.2)]{Br}, we normalise the Siegel theta function by
\[
 \Theta_L(\tau,Z)=\sum_{\lambda\in L'}
  \e\big(\tau q(\lambda_Z)+\bar\tau q(\lambda_{Z^\perp})\big)
                            \ve_{\lambda+L}.
\]
The Borcherds lift of $f$ is
\begin{equation}\label{eq:mainlift}
 \Phi^L(Z,f)=\FP\int_{\cF}
           \pair{f(\tau)}{\Theta_L(\tau,Z)}\,v\dd\mu(\tau),
 \qquad \dd\mu(\tau)=\dd u\dd v/v^2.
\end{equation}
Here $\cF$ is a fundamental domain for $\Gamma_1$. We use $\FP$
for the circular Cauchy principal value at each pole and the finite
part at each cusp. We use $\CT$ for the constant Laurent coefficient
after analytic continuation. Appendix~\ref{app:reg} gives the
rules for both operations. The change of cusp heights on passing
from $\Gamma_1$ to $\Gamma$ is given by \eqref{eq:widthlift}.

\subsection{The orthogonal group and Heegner divisors}\label{sec:introcusp}
We use the notation of \cite[\S\S3.2--3.3 and Chapter~4]{Br}. Fix a
component of the Grassmannian of oriented positive two-planes in
$L\otimes\RR$. Let $\mathrm O^+(L)$ be the group of isometries of $L$
preserving this component, and let $\Gamma(L)$ be its discriminant
kernel, the subgroup acting trivially on $L'/L$. For $\beta\in L'/L$
and $m\in\ZZ+q(\beta)$ with $m<0$, put
\begin{equation}\label{eq:heegner}
 H(\beta,m)=\sum_{\substack{\lambda\in\beta+L\\q(\lambda)=m}}
             \lambda^\perp,\qquad
 H(f)=\frac12\sum_{\beta\in L'/L}\sum_{m<0}c_f(\beta,m)H(\beta,m).
\end{equation}
Here $\lambda^\perp$ consists of the positive planes perpendicular to
$\lambda$. We count both signs in $H(\beta,m)$ when $2\beta=0$.

To describe the lift near a rational cusp, choose a primitive isotropic
vector $z\in L$ and write $(z,L)=N_z\ZZ$ with
$N_z>0$. Choose $z'\in L'$ and $\zeta\in L$ such that $(z,z')=1$ and
$(z,\zeta)=N_z$. Following \cite[\S2.1]{Br}, we put
\begin{align*}
 K&=L\cap z^\perp\cap z'{}^\perp,\qquad
 L'_0=\{\delta\in L':(\delta,z)\in N_z\ZZ\},\\
 p:L'_0/L&\longrightarrow K'/K,\qquad
 p(\delta)=\delta_K-\frac{(\delta,z)}{N_z}\zeta_K+K,\qquad
 (f_K)_\gamma=\sum_{p(\delta)=\gamma} f_\delta .
\end{align*}
Here the subscript $K$ denotes orthogonal projection, and sums indexed by
$p(\delta)$ run over $L'_0/L$. Let $C$ be a component of the positive
cone of $K$. In the corresponding generalised upper half-plane
$\HH_l=K\otimes\RR+iC$ we write
\[
 Z=X+iY,\qquad Z_L=Z+z'-(q(Z)+q(z'))z,\qquad w=\RR Y .
\]
We identify $Z$ with the oriented plane spanned by the real and imaginary
parts of $Z_L$. The automorphy factor is
$j(\sigma,Z)=(\sigma Z_L,z)$, so that
$\sigma Z_L=j(\sigma,Z)(\sigma Z)_L$.

The walls in $C$ are the hyperplanes
\begin{equation}\label{eq:walls}
 \lambda^\perp,\qquad \lambda\in K',\quad q(\lambda)<0,\quad
 c_f(\delta,q(\lambda))\ne0
       \ \text{for some }\delta\text{ with }p(\delta)=\lambda+K .
\end{equation}
A Weyl chamber $W$ is a connected component of their complement. We
write $(\lambda,W)>0$ if $(\lambda,Y)>0$ throughout $W$. The
zero orbit at $z$ involves the Lorentzian theta lift
\[
 \Phi^K(w,f_K)=\FP\int_{\cF}
       \pair{f_K(\tau)}{\Theta_K(\tau,w)}\,v^{1/2}\dd\mu(\tau),
\]
with the same circular principal values as in \eqref{eq:mainlift}.

\begin{theorem}[Fundamental properties of the Borcherds lift]\label{thm:properties}
\samepage
Let $f$ be a meromorphic modular form of weight $1-l/2$ and type
$\varrho_L$ on $\Gamma_1$ with finite principal part at infinity.
Then its regularised theta lift \eqref{eq:mainlift} has the following
properties.
\begin{enumerate}
\item[(i)] \textup{Transformation law.}
For $\sigma\in\mathrm O^+(L)$ let $\sigma\ve_\beta=\ve_{\sigma\beta}$.
Then
\[
 \Phi^L(\sigma Z,\sigma f)=\Phi^L(Z,f).
\]
In particular $\Phi^L(\cdot,f)$ is $\Gamma(L)$-invariant. At a rational
cusp it is periodic in $X$ with period lattice $K$.

\item[(ii)] \textup{Regularity and singularities.}
As in the weakly holomorphic case, $\Phi^L$ is real analytic off
$H(f)$ and has the usual logarithmic singularities along $H(f)$.

\item[(iii)] \textup{Invariant Laplacian.}
For the invariant Laplacian of \cite[(4.1)]{Br} we have, off $H(f)$,
\begin{equation}\label{eq:laplacian}
 \Omega\Phi^L(Z,f)=\frac l4\,c_f(0,0)
   +\pi i\,\sum_p\Res_p\bigl(f,\xi_k(v^{1-k}\Theta_L(\tau,Z))\bigr),
\end{equation}
where $\xi_k F=2iv^k\overline{\partial_{\bar\tau}F}$. The sum of the
local residue pairings \eqref{eq:resfunctional} runs over the
interior poles of $f$ modulo $\Gamma_1$.
The right-hand side is real analytic on the whole domain.
Each pole $\mathfrak z$
with principal part $\sum_{j=1}^m a_{-j}(\tau-\mathfrak z)^{-j}$
contributes
\begin{equation}\label{eq:polecontribution}
 \frac{\pi i}{\omega_{\mathfrak z}}\sum_{j=1}^m
 \frac{a_{-j}}{(j-1)!}\cdot
 \left.\partial_\tau^{j-1}\bigl(\xi_k(v^{1-k}\Theta_L(\tau,Z))\bigr)
 \right|_{\tau=\mathfrak z},
\end{equation}
once per orbit, where $\omega_{\mathfrak z}$ is the order of the
effective stabiliser and the dot denotes the bilinear pairing.

\item[(iv)] \textup{Wall crossing.}
At a rational cusp the zero orbit for $Y\in W$ is
\begin{equation}\label{eq:linear}
 \sqrt{q(Y)}\,\Phi^K(w,f_K)=8\pi(\varrho_f(W),Y)+\xi^K(Y,f_K),
\end{equation}
where $\xi^K$ is real analytic on $C$, homogeneous of degree one and
independent of $W$. For any two chambers $W,W'$ the Weyl vectors in
$K\otimes\CC$ satisfy
\begin{equation}\label{eq:walljump}
 \varrho_f(W')-\varrho_f(W)
 =\sum_{\substack{(\lambda,W)>0,\;(\lambda,W')<0\\q(\lambda)<0}}
       \ \sum_{p(\delta)=\lambda+K} c_f(\delta,q(\lambda))\,\lambda .
\end{equation}
Only finitely many terms are nonzero. If $f_K$ is weakly holomorphic
or $\dim K=1$, we may take $\xi^K=0$.
\end{enumerate}
\end{theorem}

A simple pole contributes the value of $\xi_k(v^{1-k}\Theta_L)$
at $\mathfrak z$ paired with the residue of $f$ and multiplied by
$\pi i/\omega_{\mathfrak z}$. A double pole also contributes the first
$\tau$-derivative of this kernel. For weakly holomorphic $f$ the sum
is empty and we recover $\Omega\Phi^L=l\,c_f(0,0)/4$, as in
\cite[Theorem 4.7]{Br}.

The negative Fourier coefficients at infinity determine the jumps
in \eqref{eq:walljump}. The interior poles can affect the initial
Weyl vector and give a nonlinear term $\xi^K$ in \eqref{eq:linear}.
Section~\ref{sec:higher} gives an example where this term is nonzero
even for an input with no walls. We prove Theorem~\ref{thm:properties}
in Section~\ref{sec:theta}.

\subsection{The Fourier expansion and the Borcherds product}
For $\delta\in L'/L$ and $\nu\in\ZZ+q(\delta)$ let $c_f(\delta,\nu;v)$
be the integral of $f_\delta(\tau)\e(-\nu\tau)$ over a horizontal
period at height $v$. If the period meets a pole, we first take
the circular principal value in $\tau$. This gives a distribution
in $v$ as in Lemma~\ref{lem:distribution}. For each pole $p=u_p+ih_p$ of order $m_p$
modulo translations write
\[
 \beta_{p,j}(\delta,\nu)=[(\tau-p)^{-j}]f_\delta(\tau)\e(-\nu\tau).
\]
Fix $d\ge1$, $\lambda\in K'$ and a class with $p(\delta)=\lambda+K$. For
$\nu=q(\lambda)$ put
\begin{equation}\label{eq:Gaussian}
\begin{aligned}
 K_{d,\lambda}(v;Y)&=\frac{d\sqrt{q(Y)}}{v^{3/2}}
   \exp\left(-\frac{\pi d^2 q(Y)}v-\frac{\pi(\lambda,Y)^2}{q(Y)}v\right),\\
 I_{d,\lambda}(h;Y)&=\int_0^h K_{d,\lambda}(v;Y)\dd v .
\end{aligned}
\end{equation}
The complete integral is $I_{d,\lambda}(\infty;Y)=e^{-2\pi d|(\lambda,Y)|}$.
A pole at height $h_p$ contributes only up to that height. After
subtracting the constant coefficient for $\lambda=0$ we obtain
\begin{equation}\label{eq:rootintegral}
\begin{aligned}
 B_{d,\lambda,\delta}(Y)
 &=\pair{c_f(\delta,\nu;v)-\mathbf1_{\lambda=0}c_f(\delta,0)}
           {K_{d,\lambda}(v;Y)}_{\rm dist}\\
 &=\mathbf1_{\lambda\ne0}\,c_f(\delta,\nu)e^{-2\pi d|(\lambda,Y)|}
                   + B^{\rm ell}_{d,\lambda,\delta}(Y),\\
 B^{\rm ell}_{d,\lambda,\delta}(Y)
 &=2\pi i\sum_{p\bmod\ZZ}\sum_{j=1}^{m_p}
 \frac{(-i/2)^{j-1}}{(j-1)!}\,\beta_{p,j}(\delta,\nu)
       \left.\partial_h^{j-1} I_{d,\lambda}(h;Y)\right|_{h=h_p}.
\end{aligned}
\end{equation}
A simple pole contributes a multiple of $I_{d,\lambda}(h_p;Y)$.
A double pole adds a multiple of $K_{d,\lambda}(h_p;Y)$. We write $\gam$
for Euler's constant.

\begin{theorem}[Unfolding at a rational cusp]\label{thm:orbit}
If $Y\in W$ and $q(Y)>M$, then
\begin{equation}\label{eq:orbit}
\begin{aligned}
 \Phi^L(Z,f)={}& \sqrt{q(Y)}\,\Phi^K(w,f_K)
         -c_f(0,0)\big(\log(4\pi q(Y))-\gam\big)\\
 &-2\sum_{\substack{p(\delta)=0\\\delta\ne0}}c_f(\delta,0)
                      \log|1-\e((\delta,z'))|\\
 &+2\sum_{d\ge1}\frac1d\sum_{\lambda\in K'}
     \sum_{p(\delta)=\lambda+K}
       \e\big(d((\lambda,X)+(\delta,z'))\big) B_{d,\lambda,\delta}(Y).
\end{aligned}
\end{equation}
The last series and all its derivatives converge normally on compact
subsets when the two contributions to $B_{d,\lambda,\delta}(Y)$ in
\eqref{eq:rootintegral} are kept together.
\end{theorem}

For $\nu>0$ the ordinary Fourier coefficient in
\eqref{eq:rootintegral} can grow exponentially with $\nu$. In
Section~\ref{sec:generalcusp} we move the horizontal period to a height
near $\sqrt{q(Y)/\nu}$. Each residue above that line then multiplies
the difference of an incomplete Gaussian integral and the complete
one. The decay of this difference gives normal convergence in the
stated region.

In the product the same cancellation takes place between a binomial
and the exponential attached to it. The zero orbit supplies the Weyl
factor and the real analytic term of \eqref{eq:linear}.

\begin{theorem}[Borcherds product]
\samepage
Suppose the coefficients $c_f(\delta,\nu)$ are real and choose real Weyl
vectors in \eqref{eq:linear}.\label{thm:generalproduct}
For $Y\in W$ and $q(Y)>M$ the following
product converges normally on compact subsets when the logarithms within
each bracket are added before summation.
\begin{equation}\label{eq:generalproduct}
\begin{aligned}
 \Psi(Z,f)={}&\e((\varrho_f(W),Z))\,e^{-\xi^K(Y,f_K)/4}
       \prod_{\substack{p(\delta)=0\\\delta\ne0}}
                  |1-\e((\delta,z'))|^{c_f(\delta,0)/2}\\
 &{}\times\exp\Bigg(-\frac12\sum_{d\ge1}\frac1d
   \sum_{\substack{\lambda\in K'\\\lambda=0\ \mathrm{or}\ q(\lambda)<0}}
       \sum_{p(\delta)=\lambda+K}
       \e\big(d((\lambda,X)+(\delta,z'))\big)
                  B^{\rm ell}_{d,\lambda,\delta}(Y)\Bigg)\\
 &{}\times\prod_{\substack{\lambda\in K'\\(\lambda,W)>0}}
       \ \prod_{p(\delta)=\lambda+K}
 \Bigg[\big(1-\e((\lambda,Z)+(\delta,z'))\big)^{c_f(\delta,q(\lambda))}\\
 &\hspace{23mm}\cdot
 \exp\left(-\mathbf1_{q(\lambda)\ge0}\sum_{d\ge1}
 \frac{\e\big(d((\lambda,X)+(\delta,z'))\big)}d
                      B^{\rm ell}_{d,\lambda,\delta}(Y)\right)\Bigg].
\end{aligned}
\end{equation}
We define the binomial powers using $\log(1-t)=-\sum_{d\ge1}t^d/d$. The lift
satisfies
\begin{equation}\label{eq:generalnorm}
 \Phi^L(Z,f)=-4\log\big(q(Y)^{c_f(0,0)/4}|\Psi(Z,f)|\big)
                              -c_f(0,0)(\log(4\pi)-\gam).
\end{equation}
For $\sigma\in\Gamma(L)$ and $\alpha\in K$ we have, wherever the products
are defined,
\begin{equation}\label{eq:productlaw}
\begin{aligned}
 |\Psi(\sigma Z,f)|&=|j(\sigma,Z)|^{c_f(0,0)/2}|\Psi(Z,f)|,\\
 \Psi(Z+\alpha,f)&=\e((\varrho_f(W),\alpha))\Psi(Z,f).
\end{aligned}
\end{equation}
If the coefficients of negative index are integral, the products in
different chambers agree under continuation up to a constant of absolute
value one. For arbitrary real coefficients of negative index this holds
locally, with branches chosen off the divisor. For weakly holomorphic input
the formula gives the ordinary Borcherds product at $z$.
\end{theorem}

It remains to fix one Weyl vector. When the cusp belongs to a rational
isotropic plane, a second unfolding gives this vector explicitly.
Suppose that $K$ contains a primitive isotropic vector $z_1$. Choose its
sign so that $h=(Y,z_1)>0$, and choose $z_1'\in K'$ with $(z_1,z_1')=1$.
Applying the construction of Section~\ref{sec:introcusp} to $K,z_1,z_1'$
gives a negative definite lattice, a projection and an input, denoted by
$D,p_1,f_D$, respectively. In particular,
\[
 D=K\cap z_1^\perp\cap z_1'{}^\perp,\qquad
 \Phi^D(f_D)=\FP\int_{\cF}
       \pair{f_D(\tau)}{\Theta_D(\tau)}\dd\mu(\tau).
\]
Write $\mathbb B_2(t)=\{t\}^2-\{t\}+1/6$. In each chamber meeting
$q(Y)>2Mh^2$ the initial Weyl vector is given by
\begin{equation}\label{eq:bernvector}
\begin{aligned}
 8\pi(\varrho_f(W),Y)
   ={}&\big((Y,z_1')-h q(z_1')\big)\Phi^D(f_D)\\
     &+2\pi h\sum_{\lambda\in D'}\sum_{p_1(\delta)=\lambda+D}
      c_{f_K}(\delta,q(\lambda))\\
     &\qquad{}\times\left(\mathbb B_2\left(\frac{(\lambda,Y)}h+(\delta,z_1')\right)
                   -\frac{(\lambda,Y)^2}{h^2}\right).
\end{aligned}
\end{equation}
We evaluate the right-hand side on the indicated part of $W$ and extend it
linearly. Formula~\eqref{eq:walljump} then determines the vector in every
other chamber. Section~\ref{sec:generalwalls} proves the initial value
formula and Theorem~\ref{thm:generalproduct}.

\subsection{Meromorphic Poincar\'e series with prescribed poles}
We now construct the inputs at level $\Gamma$ before taking the trace.
For $\mathfrak z=x_0+iy_0\in\HH$ we follow \cite{BK,BJK} and write
\[
 X_{\mathfrak z}(\tau)=\frac{\tau-\mathfrak z}{\tau-\overline{\mathfrak z}},\qquad
 \omega_{\mathfrak z,N}=|\overline\Gamma_{\mathfrak z}|,\qquad
 \omega_{\mathfrak z}=\omega_{\mathfrak z,1}.
\]
A bar denotes passage to the effective quotient. At $\mathfrak z$ we
prescribe a finite sum of terms
$(1-X_{\mathfrak z})^kX_{\mathfrak z}^{-m}a_{\mathfrak z,m}$ compatible
with the stabiliser. Let $\mathfrak p$ be the collection of these
principal parts at finitely many orbits. At each cusp $\mathfrak a$ we
prescribe negative Fourier coefficients $c_{\mathfrak a,\nu}$ in
coordinates of width one. Denote the cusp data by $\mathfrak c$.

The elliptic sum $\mathbb P_{\mathfrak p}^\Gamma$ is formed from the
negative angular modes of Fay's resolvent. The parabolic sum
$F_{\mathfrak c}^\Gamma$ is formed from the series \eqref{eq:niebur} at
the prescribed cusps. Write $M_{k,L}(\Gamma)$ for the holomorphic forms
of type $\varrho_L$ and $S_{\kappa,L}(\Gamma)$ for the cusp forms of
weight $\kappa$ and type $\varrho_L^*$. For such a cusp form $g$,
$\Res_{\Gamma,p}(f,g)$ pairs the principal part of $f$ at $p$
with $g$ as in \eqref{eq:resfunctional}. The sum over $p$ runs
over the prescribed interior poles modulo $\Gamma$. The dot
denotes bilinear contraction.

\begin{theorem}[Prescribed principal parts]\label{thm:construct}
For $b\in M_{k,L}(\Gamma)$ the form
\begin{equation}\label{eq:pure}
          f=\mathbb P_{\mathfrak p}^\Gamma+F_{\mathfrak c}^\Gamma+b
\end{equation}
is meromorphic if and only if
\begin{equation}\label{eq:obstruction}
 \sum_{\mathfrak a,\nu<0}c_{\mathfrak a,\nu}\cdot
      [q^{-\nu}]g_{\mathfrak a}
       +2\pi i\sum_p\Res_{\Gamma,p}(f,g)=0
                  \qquad(g\in S_{\kappa,L}(\Gamma)).
\end{equation}
For any prescribed $\mathfrak p$ one can choose the cusp data at infinity
alone, supported on at most $\dim S_{\kappa,L}(\Gamma)$ fixed Fourier
coefficients. Every meromorphic
form of the given type with finite principal parts at the cusps has a
representation \eqref{eq:pure}. For fixed compatible data, $b=0$ gives the
unique solution orthogonal to $M_{k,L}(\Gamma)$.
\end{theorem}

For a single principal part $(1-X_{\mathfrak z})^kX_{\mathfrak z}^{-m}a$
we fix the cusp indices once for $\Gamma$ and take $b=0$. Following
\cite[(5.9)]{BK}, we denote the resulting series and its trace by
\begin{equation}\label{eq:primary}
 F(\tau)=\mathcal Y_{k,-m,N}(\mathfrak z,\tau)a,\qquad
 f=\Tr_\Gamma^{\Gamma_1}F,\qquad m\ge1.
\end{equation}
Section~\ref{sec:series} proves Theorem~\ref{thm:construct} and gives
the Poincar\'e series explicitly in Definition~\ref{def:meromorphic}.
The trace sums over the right cosets of $\Gamma$ in $\Gamma_1$.

\subsection{Unfolding and Fourier expansion in the pole}\label{sec:intropole}
In \eqref{eq:mainlift} we can first take the Laurent constant of
the input and then integrate, or we can first integrate and then
continue in $s$. Only the constant Fourier coefficient at the cusp
can give different answers.

Put $s_0=1-k/2$ and $\varepsilon=s-s_0$. Let $F_s$ be the resolvent,
the elliptic series or a parabolic series of negative index at full level,
with the normalisations of \eqref{eq:fay}, \eqref{eq:elliptic} and
\eqref{eq:niebur}, respectively. Thus $F_s$ is one of
\[
 R_s^{\Gamma_1}(\cdot,\mathfrak z)a,\qquad \mathbb P^{\mathfrak z}_{k,-m}(\tau,s)a,\qquad
 (4\pi|\nu|)^{1-k}B_{\nu,a}^{\Gamma_1}(\cdot,s)\quad(\nu<0).
\]
Let $C(s)$ be the coefficient of $v^{1-s-k/2}\ve_0$ at infinity.
We write $\CT_{s=s_0}F_s=[\varepsilon^0]F_s$.

\begin{theorem}[Finite part of the lift]\label{thm:ellipticlift}
Put $F^{[j]}=[\varepsilon^j]F_s$ and $C_j=[\varepsilon^j]C(s)$.
Off the corresponding Heegner divisors we have
\begin{equation}\label{eq:ellipticlift}
        \Phi^L(Z,F^{[0]})=\CT_{s=s_0}\Phi^L(Z,F_s)-C_1 .
\end{equation}
The lift of a Laurent coefficient is defined by \eqref{eq:mainlift}.
When $F_s$ is regular at $s_0$ the term to subtract is $C'(s_0)$.
For the resolvent we have the expansion
\begin{equation*}
 \Phi^L(Z,F_s)=\frac{C_{-1}}{\varepsilon^2}
     +\frac{\Phi^L(Z,F^{[-1]})+C_0}{\varepsilon}
     +\Phi^L(Z,F^{[0]})+C_1+O(\varepsilon).
\end{equation*}
\end{theorem}

To vary the pole of \eqref{eq:primary}, set
$\mathfrak z_\zeta=(\mathfrak z-\overline{\mathfrak z}\zeta)/(1-\zeta)$.
The functional that extracts the elliptic coefficient is
\begin{equation}\label{eq:jet}
 \ell g=\frac{4\pi y_0}{\omega_{\mathfrak z,N}}\,
    a^t[\zeta^{m-1}]\big((1-\zeta)^{k-2}g(\mathfrak z_\zeta)\big).
\end{equation}
Here $[\zeta^{m-1}]$ extracts the pure holomorphic Taylor coefficient.
The matrix kernel $\mathcal K$ in \eqref{eq:kernel} combines the derivative
of the resolvent with the prescribed parabolic terms. Applying $\ell$ to
its rows gives $f$. Lifting its columns gives
\begin{equation}\label{eq:matrixlift}
 \Phi^L(Z,\mathcal K)=
 \FP\int_{\cF}\mathcal K(\tau,\mathfrak z)^t
              \overline{\Theta_L(\tau,Z)}\,v\dd\mu(\tau),
 \qquad
 \Phi^L(Z,f)=\ell\Phi^L(Z,\mathcal K).
\end{equation}

Write $q_{\mathfrak z}=\e(\mathfrak z)$ and let $\cB_\mu$ be a real
orthonormal basis of the $\e(\mu)$-eigenspace of $\varrho_L(T)$ on the
even subspace of $\CC[L'/L]$. We use the conventions
\[
 [q_{\mathfrak z}^{-\mu}]_{y_0}
   =e^{-2\pi\mu y_0}\int_0^1(\cdot)\,\e(\mu x_0)\dd x_0,\qquad
 L_\mu(y_0)=\int_{y_0}^\infty r^{k-2}e^{-4\pi\mu r}\dd r
                  \quad(\mu\ge0).
\]
For $\mu<0$, the weakly holomorphic form $f_{b,\mu}$ is the parabolic
combination \eqref{eq:F}. For $\mu\ge0$, the holomorphic form
$\xi_\kappa G_{\mu,b}$ represents the Fourier coefficient functional
in \eqref{eq:riesz}.

\begin{theorem}[Fourier expansion in the pole]\label{thm:reverse}
For $b\in\cB_\mu$ write $b_0$ for its coordinate in class zero.
Then, with the sum over $X\in L'$, we have
\begin{equation}\label{eq:reversePhi}
\begin{aligned}
 [q_{\mathfrak z}^{-\mu}]_{y_0}\,b^t\Phi^L(Z,\mathcal K)={}&
 \sum_{\substack{q(X)=\mu\\X\ne0}} b_{X+L}
                   \Gamma(0,4\pi y_0q(X_Z))
       -\mathbf1_{\mu=0} b_0\log y_0\\
 &{}-\begin{cases}
       \Phi^L(Z,f_{b,\mu}),&\mu<0,\\
       L_\mu(y_0)\Phi^L(Z,\xi_\kappa G_{\mu,b}),&\mu\ge0.
 \end{cases}
\end{aligned}
\end{equation}
Multiply by $q_{\mathfrak z}^{-\mu} b$, sum over $\mu,b$ and apply $\ell$.
The result is $\Phi^L(Z,f)$ for the original input \eqref{eq:primary}. After
this grouping the series and all its derivatives converge on compact sets
away from the prescribed divisors.
\end{theorem}

Sections~\ref{sec:fayunfold} and~\ref{sec:harm} expand the resolvent and
the meromorphic kernel in both variables. In Section~\ref{sec:theta} we
unfold the theta integral and prove Theorems~\ref{thm:ellipticlift}
and~\ref{thm:reverse}.

\subsection{Applications in low signature}
In signature $(2,1)$ the positive cone of $K$ has just one ray in each
component. Section~\ref{sec:lift} expresses the Weyl exponent as a pairing
with a unary theta series and evaluates the contributions of CM poles of
orders one, two and three.

In signature $(2,2)$ take $L=M_2(\ZZ)$ with $q=-\det$ and
$Z=(\tau_1,\tau_2)$. Write $y_j=\Ima\tau_j$, $q_j=\e(\tau_j)$, and let
$j_1=q^{-1}+O(q)$ be the normalised modular function in \eqref{eq:eG}.
The term $\mu=-1$ in \eqref{eq:reversePhi} selects the matrices of
determinant one. Its Borcherds factor $\Psi(\tau_1,\tau_2)=\Psi(Z,j_1)$
has the following two expansions for $y_1y_2>1$
\cite[Theorem 13.3 and Example 13.5]{Borcherds}.
\begin{equation}\label{eq:denom}
 \Psi(\tau_1,\tau_2)=
 \begin{cases}
 q_1^{-1}(1-q_1/q_2),&y_1>y_2,\\
 -q_2^{-1}(1-q_2/q_1),&y_1<y_2
 \end{cases}
 \ \prod_{a,b\ge1}(1-q_1^a q_2^b)^{c_{j_1}(ab)}.
\end{equation}
The logarithmic singularity along the diagonal cancels in the full
lift. Extracting an elliptic coefficient from this factor gives a
product for the difference of two values of the original series.

\begin{corollary}[Differences on $X(1)$]\label{cor:difference}
Let $F$ be the scalar series \eqref{eq:primary} with $N=1$, $k=0$,
$a=1$ and $m=m_0\omega_{\mathfrak z}$ for a positive integer $m_0$.
Write $c_F(n)=[q^n]F$ above the orbit of $\mathfrak z$. Then
\begin{equation}\label{eq:jetprod}
 F(\tau)-c_F(0)=-m_0[\zeta^m]\log\Psi(\tau,\mathfrak z_\zeta).
\end{equation}
If the pole on $X(1)$ is simple, so that $m_0=1$, we have
\begin{equation}\label{eq:CPinf}
 F(\tau)-c_F(0)=\frac{c_F(1)}{\Psi(\tau,\mathfrak z)}.
\end{equation}
For the same simple pole the difference of two values is
\begin{equation}\label{eq:CPW}
 F(\tau_1)-F(\tau_2)=-c_F(1)
 \frac{\Psi(\tau_1,\tau_2)}
      {\Psi(\tau_1,\mathfrak z)\Psi(\tau_2,\mathfrak z)}.
\end{equation}
\end{corollary}

Section~\ref{sec:split} proves the corollary and determines the leading
term of \eqref{eq:CPW} in each of the six orderings of the three heights.
It also treats higher order poles and a level-two series with vanishing
scalar trace. In signature $(2,3)$, Section~\ref{sec:higher} computes the
Weyl vectors in three adjacent chambers and exhibits a nonlinear real
analytic term in the zero orbit.

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\textbf{Disclosure of AI}\par\smallskip
The authors conceived this project and developed both its main
ideas and its methods at least a year before generative AI came
into widespread use. By then, the authors had devised the proof
strategies and decided how to carry out each computation. The
authors relied on ChatGPT Astra~6.3 to work out the
details of the proofs, perform the calculations and write the
manuscript. The authors take full responsibility for the mathematical
content of this paper and will refine the exposition in a future revision.
\end{minipage}
\par

\section{Meromorphic Poincar\'e series on \texorpdfstring{$\Gamma_0(N)$}{Gamma0(N)}}\label{sec:series}
We prove Theorem~\ref{thm:construct} by continuing the elliptic and
parabolic series to $s_0=1-k/2$ and computing their pairings with dual
cusp forms. The construction for a single pole is given in
Section~\ref{sec:construct}.

\subsection{Weights and the finite part}
In the standard basis $\ve_\beta$ of $\CC[L'/L]$, the metaplectic generators
$T$ and $S$ with automorphy factors $1$ and $\sqrt\tau$ act by
\[
 \varrho_L(T)\ve_\beta=\e(q(\beta))\ve_\beta,\qquad
 \varrho_L(S)\ve_\beta=
 \frac{\e((l-2)/8)}{\sqrt{|L'/L|}}\sum_{\gamma\in L'/L}
             \e(-(\gamma,\beta))\ve_\gamma .
\]
Since $2k=2-l$, invariance under the centre restricts the coefficients to
$V=\{a\in\CC[L'/L]:a_\beta=a_{-\beta}\}$. In the scalar case of weight zero
we take $V=\CC$. Put
\[
 s_0=1-k/2,\qquad \lambda(s)=(s-k/2)(1-s-k/2),\qquad
 \cL_k=-4v^{2-k}\partial_\tau(v^k\partial_{\bar\tau}).
\]
We retain Fay's spectral parameter $s$. In his unitary model the
corresponding function is $v^{k/2} F(\tau)$ and the weight parameter is
$k/2$. For $\widetilde g=(g,J_g)$ with $J_g^2=c_g\tau+d_g$, the slash
operator is
\[
 F|_k\widetilde g=J_g^{-2k}\varrho_L(\widetilde g)^{-1}F(g\tau).
\]
The combined action factors through $\overline\Gamma$. At the dual weight
$\kappa=2-k$ we denote by $|^*_\kappa$ the slash operator for
$\varrho_L^*=\overline{\varrho_L}$. We distinguish the Hermitian pairing
$\pair{a}{b}=\sum_r a_r\bar b_r$ from the bilinear pairing
$a\cdot b=\sum_r a_r b_r$.

At each cusp $\mathfrak a$ choose a coordinate of width one and
cut at height $T_{\mathfrak a}$. At each pole $\mathfrak z$ remove
the disc $|X_{\mathfrak z}|<\epsilon_{\mathfrak z}$ on the quotient.
With these cutoffs the Petersson pairing is
\begin{equation}\label{eq:pairing}
 \FP(F,B)_{k,\Gamma}
  =\FP_{\boldsymbol T,\boldsymbol\epsilon}
       \int_{\cF_\Gamma(\boldsymbol T,\boldsymbol\epsilon)}
               \pair{F}{B}v^k\dd\mu .
\end{equation}
We let the radii tend to zero and the heights tend to infinity
independently. At each cusp we integrate over a full period first.
This removes the unmatched growing terms at every finite height.
We retain the term independent of the cutoff and its logarithm.
For example, $\FP_T\int_A^T\dd v/v=-\log A$.
Sections~\ref{app:discs} and~\ref{app:cusp} justify this prescription.
Lemma~\ref{lem:changingpower} compares it with $\CT$ when the
exponent of $v$ depends on the spectral parameter.

\subsection{The resolvent and its elliptic coefficients}
Write $X=X_{\mathfrak z}(\tau)=re^{i\theta}$ and take powers of $1-X$ on the
holomorphic branch with value one at $\mathfrak z$. For $m\ge0$ the radial
function of \cite[(2.22), (2.28)]{BJK} is
\begin{equation}\label{eq:radial}
 \begin{aligned}
 \widehat{\mathcal Q}^{-m}_{s,k/2}(r)
 &=-\frac{\Gamma(s+k/2)\Gamma(s-k/2+m)}{4\pi\Gamma(2s)}
          r^{-m}(1-r^2)^s\\
 &\qquad{}\times{}_2F_1(s-k/2,s+k/2-m;2s;1-r^2).
 \end{aligned}
\end{equation}
Setting $m=0$ yields the free and automorphic resolvents
\begin{align}
 R_s^{\HH}(\tau,\mathfrak z)&=-\frac{(1-X)^k}{y_0^k(1-r^2)^{k/2}}\,
                         \widehat{\mathcal Q}^{0}_{s,k/2}(r),\label{eq:freefay}\\
 R_s^\Gamma(\tau,\mathfrak z)a&=\sum_{\gamma\in\overline\Gamma}
                   (R_s^{\HH}(\cdot,\mathfrak z)a)|_k\widetilde\gamma(\tau).
                  \label{eq:fay}
\end{align}
With our choice of positive operator the logarithmic singularity of the free
resolvent is $-(2\pi y_0^k)^{-1}\log r$, which accounts for the change of
sign from Fay's kernel \cite[\S\S1--3]{Fay}. Since the sum in \eqref{eq:fay}
includes every element of the stabiliser, the multiplicity at the pole
compensates for the quotient angle. The source thus acts on a test function
by evaluation against $a$.

\begin{definition}\label{def:poincare}
For $m\ge1$, the negative angular modes define the elliptic Poincar\'e
series
\begin{equation}\label{eq:elliptic}
\begin{aligned}
 \mathbb P^{\mathfrak z}_{k,-m,N}(\tau,s)a
 ={}&-\frac{4\pi}{\Gamma(m)\omega_{\mathfrak z,N}}
 \sum_{\gamma\in\overline\Gamma}
  \left(\frac{(1-X)^k}{(1-r^2)^{k/2}}\widehat{\mathcal Q}^{-m}_{s,k/2}(r)
                   e^{-im\theta}a\right)\bigg|_k\widetilde\gamma,\\
 \mathbb P^{\mathfrak z}_{k,-m,N}(\tau)a
 ={}&\left.\mathbb P^{\mathfrak z}_{k,-m,N}(\tau,s)a\right|_{s=s_0}.
\end{aligned}
\end{equation}
The sums in \eqref{eq:fay} and \eqref{eq:elliptic} are initially defined for
$\Rea s>1+|k|/2$. The specialisation in the second line uses the
continuation of Proposition~\ref{prop:construction}.
\end{definition}

To extract these modes, move the pole to
$\mathfrak z_\zeta=(\mathfrak z-\overline{\mathfrak z}\zeta)/(1-\zeta)$. We
write $[\zeta^m]$ for the pure holomorphic Taylor coefficient at zero,
treating $\bar\zeta$ as an independent variable. Then
\begin{equation}\label{eq:fayjet}
 \mathbb P^{\mathfrak z}_{k,-m,N}(\tau,s)a=\frac{4\pi my_0^k}{\omega_{\mathfrak z,N}}
  [\zeta^m]\left((1-\bar\zeta)^{-k}R_s^\Gamma(\tau,\mathfrak z_\zeta)a\right).
\end{equation}
The prefactor
$\Ima(\mathfrak z_\zeta)^{-k}(1-X_{\mathfrak z_\zeta})^k(1-\bar\zeta)^{-k}$
simplifies to $y_0^{-k}(1-X)^k(1-X\bar\zeta)^{-k}$. The radial argument
becomes $(1-r^2)(1-|\zeta|^2)/|1-\bar X\zeta|^2$, which at $\bar\zeta=0$
reduces to $(1-r^2)/(1-\bar X\zeta)$. Taking the coefficient by the binomial
theorem introduces the factor $\bar X^m(s-k/2)_m/m!$ and shifts the first
upper parameter of the hypergeometric series to $s-k/2+m$. Euler's
transformation supplies the remaining factor $r^{-2m}$ in \eqref{eq:fayjet}.
This computation gives the negative angular mode of
\cite[Theorems 2.1--2.2]{Fay} and \cite[(2.22), (2.28)]{BJK}, normalised to
have leading elliptic coefficient one.

The stabiliser average projects the leading vector $a$ to
\[
 \frac1{\omega_{\mathfrak z,N}}
 \sum_{\gamma\in\overline\Gamma_{\mathfrak z}}
    J_\gamma(\mathfrak z)^{-2k+4m}\varrho_L(\widetilde\gamma)^{-1}a .
\]
Indeed,
$X_{\mathfrak z}(\gamma\tau)=J_\gamma(\mathfrak z)^{-4}X_{\mathfrak z}(\tau)$
whenever $\gamma \mathfrak z=\mathfrak z$. Combining this identity with the
weight factor for $(1-X)^k$ gives the displayed projection. We understand
$a$ to be projected in this way whenever we prescribe a germ.

By Gauss summation the leading term is $X^{-m}$ after we remove the weight
factor $(1-X)^k$. At $s=s_0$ the normalised radial function has the
incomplete beta integral representation
\begin{equation}\label{eq:betaseed}
 -\frac{4\pi r^m}{\Gamma(m)(1-r^2)^{k/2}}\widehat{\mathcal Q}^{-m}_{s_0,k/2}(r)
 =\frac{B_{1-r^2}(1-k,m)}{B(1-k,m)}
 =1-\frac{B_{r^2}(m,1-k)}{B(m,1-k)} .
\end{equation}
It follows that subtracting $(1-X)^kX^{-m}a$ from the seed leaves a smooth
function at the centre. For general $s$, the Frobenius expansion of the
hypergeometric function at one gives, at $r=0$, a polynomial in $r^2$ of
degree at most $m-1$ followed by $r^{2m}$ times convergent series in powers
and logarithms.

When $k>2$ and $s=k/2$, the first upper parameter in \eqref{eq:radial}
vanishes. The seed reduces to
$(2iy_0)^k(\tau-\overline{\mathfrak z})^{-k}X^{-m}a$, the meromorphic seed
of \cite[(4.1)]{BJK}. Summation over the effective group with the factor
$1/\omega_{\mathfrak z,N}$ gives leading coefficient one.

Writing
$\Tr_{\Gamma}^{\Gamma_1} F=\sum_{\gamma\in\overline\Gamma\backslash\overline\Gamma_1}
F|_k\widetilde\gamma$, we obtain
\begin{equation}\label{eq:trace}
 \Tr_{\Gamma}^{\Gamma_1} R_s^\Gamma=R_s^{\Gamma_1},\qquad
 \Tr_{\Gamma}^{\Gamma_1}\mathbb P^{\mathfrak z}_{k,-m,N}(\tau,s)a
       =\frac{\omega_{\mathfrak z}}{\omega_{\mathfrak z,N}}\mathbb P^{\mathfrak z}_{k,-m}(\tau,s)a.
\end{equation}
Both identities follow by decomposing the group into cosets in the region of
convergence and then continuing in the spectral parameter. The larger
stabiliser at full level may annihilate the leading vector, so the trace can
lose a principal part. The same decomposition gives
$\Tr_\Gamma^{\Gamma_1} B_{\nu,a}^\Gamma
=B_{\nu,a}^{\Gamma_1}$ for the parabolic series at infinity defined below.

\subsection{Parabolic series with unit Wronskian}
Let $V_\nu$ denote the $\e(\nu)$-eigenspace of $\varrho_L(T)$ in $V$. At
another cusp we conjugate the translation by a scaling of width one and use
the induced unitary multiplier. For $\nu\ne0$ put $t=4\pi|\nu|v$. We
normalise the two radial solutions to have unit Wronskian. In the notation
of \cite[(1.27)--(1.28)]{Br} they are
\begin{equation}\label{eq:bm}
\begin{aligned}
 d_{\nu,s}(v)&=t^{-k/2}W_{\sgn(\nu)k/2,s-1/2}(t),\\
 b_{\nu,s}(v)&=\frac{(4\pi|\nu|)^{k-1}\Gamma(s-\sgn(\nu)k/2)}{\Gamma(2s)}
             t^{-k/2}M_{\sgn(\nu)k/2,s-1/2}(t),\\
 d_{0,s}(v)&=v^{1-s-k/2},\qquad b_{0,s}(v)=\frac{v^{s-k/2}}{2s-1}.
\end{aligned}
\end{equation}
Here $M,W$ denote the Whittaker functions. For a nonzero frequency, $d$ is
the solution that decays at infinity. In the constant mode, $d_{0,s}$ is
square integrable there for $\Rea s>1/2$. With primes denoting derivatives
with respect to $v$, we have
\begin{equation}\label{eq:wronskian}
 v^k(d_{\nu,s}b'_{\nu,s}-d'_{\nu,s}b_{\nu,s})=1 .
\end{equation}
The differential equation makes the left-hand side constant. To evaluate it,
use the small-$t$ terms $t^s$ of $M$ and
$\Gamma(2s-1)t^{1-s}/\Gamma(s-\sgn(\nu)k/2)$ of $W$. At $s_0$ the functions
$d_{\nu,s_0}\e(\nu u)$ reduce to $q^\nu$ for $\nu\ge0$ and to
$\Gamma(1-k,4\pi|\nu|v)q^\nu$ for $\nu<0$.

For $a\in V_\nu$, we define the parabolic Poincar\'e series at infinity by
\begin{equation}\label{eq:parabolic}
 B_{\nu,a}^\Gamma(\tau,s)=\sum_{\gamma\in\Gamma_\infty\backslash\overline\Gamma}
       \bigl(b_{\nu,s}(v)\e(\nu u)a\bigr)|_k\widetilde\gamma(\tau).
\end{equation}
We obtain the series at other cusps by translation. For $\nu<0$ we restrict
Bruinier's Poincar\'e series \cite[Definition 1.8]{Br} to the inverse image
$\widetilde\Gamma$ of $\Gamma$ in $\mathrm{Mp}_2(\ZZ)$. With the
normalisation of \eqref{eq:bm} we obtain
\[
 F^{L,\Gamma}_{\beta,\nu}(\tau,s)=
 \frac{(4\pi|\nu|)^{1-k}}{2\Gamma(s+k/2)}
 \sum_{\widetilde\gamma\in\widetilde\Gamma_\infty\backslash\widetilde\Gamma}
 \big(b_{\nu,s}(v)\e(\nu u)\ve_\beta\big)|_k\widetilde\gamma .
\]
The subgroup $\widetilde\Gamma_\infty$ is generated by the standard lift of
$T$. Since the principal term at $s_0$ is $q^\nu(\ve_\beta+\ve_{-\beta})$,
the combination attached to an even vector $a\in V_\nu$ with principal term
$q^\nu a$ is
\begin{equation}\label{eq:niebur}
 F_{a,\nu}^{L,\Gamma}(\tau):=\frac12\sum_{\beta\in L'/L}a_\beta
       F^{L,\Gamma}_{\beta,\nu}(\tau,s_0)
     =(4\pi|\nu|)^{1-k}B_{\nu,a}^\Gamma(\tau,s_0).
\end{equation}
Here the sum runs only over components satisfying $\nu\in\ZZ+q(\beta)$, with
the factor $1/2$ retained even when $\beta=-\beta$. We omit $\Gamma$ from
the notation for the full modular group and record any other cusp in the
superscript. Before summing over the remaining cosets, the incident term is
\[
 \left(1-\frac{\Gamma(1-k,4\pi|\nu|v)}{\Gamma(1-k)}\right)q^\nu a.
\]
Kummer's integral with $s_0+k/2=1$ gives this expression and fixes the
growing holomorphic coefficient as $a$.

\subsection{Continuation and removal of the spectral pole}
We use $\xi_k$ as in Theorem~\ref{thm:properties} and the spaces
$M_{k,L}(\Gamma)$ and $S_{\kappa,L}(\Gamma)$ of Theorem~\ref{thm:construct}.

\begin{proposition}\label{prop:construction}
The series \eqref{eq:fay}, \eqref{eq:elliptic} and \eqref{eq:parabolic}
converge normally on compact sets away from their sources for
$\Rea s>1+|k|/2$. Each has a meromorphic continuation to $\Rea s>1/2$ with
at most a simple pole at $s_0$. For any orthonormal basis $b_j$ of
$M_{k,L}(\Gamma)$ we have
\begin{equation}\label{eq:reskernel}
 \Res_{s=s_0} R_s^\Gamma(\tau,\mathfrak z)a
     =\frac1{2s_0-1}\sum_j b_j(\tau)\pair{a}{b_j(\mathfrak z)} .
\end{equation}
The elliptic series for $m\ge1$ and the parabolic series for $\nu<0$ are
regular at $s_0$. Their values there are orthogonal to $M_{k,L}(\Gamma)$
with respect to \eqref{eq:pairing}. The elliptic series is then harmonic off
$\Gamma \mathfrak z$ and bounded at the cusps, with principal part
$(1-X)^k X^{-m}a$ for the projected vector $a$. The parabolic series
\eqref{eq:niebur} is harmonic, and its only negative principal term is the
one prescribed at the chosen cusp. In both cases the $\xi_k$-image,
initially defined off the sources, extends to a form in
$S_{\kappa,L}(\Gamma)$.
\end{proposition}

\begin{proof}
Outside a fixed disc about the pole, multiplication by $v^{k/2}$ bounds the
norm of each elliptic summand by
$O((1-|X_{\mathfrak z}(\gamma\tau)|^2)^{\Rea s})$. Since
$1-|X_{\mathfrak z}(\tau)|^2=4y_0v/|\tau-\overline{\mathfrak z}|^2$, we can
sum first over the translations with a given bottom row. The sum of
$|x+n+i(y+y_0)|^{-2\sigma}$ over these translations is
$O_{y_0}((1+y)^{1-2\sigma})$ for $\sigma=\Rea s>1$. Summing over the bottom
rows now gives the usual Eisenstein majorant.

At a cusp we sum over the lower right entry first. The rows with nonzero
lower left entry contribute $O(v^{1-\sigma})$ in unitary weight, and the
translation row satisfies the same bound. After we remove the incident term
from the parabolic series, the estimate follows from
$v^{k/2} b_{\nu,s}(v)=O(v^\sigma)$ at zero. All these bounds are locally
uniform in $s$. On compact sets they hold for invariant derivatives as well,
either by differentiation or by interior elliptic estimates for the tails.

Away from its source each summand satisfies $(\cL_k-\lambda(s))F=0$. For
\eqref{eq:freefay} this follows from the hypergeometric equation. Taking the
coefficient in \eqref{eq:fayjet} proves the assertion for every $m$. In disc
coordinates the operator on $(1-X)^{-k}F$ takes the form
\[
 -(1-|X|^2)^2\partial_X\partial_{\bar X}
                 +k(1-|X|^2)\bar X\partial_{\bar X}.
\]
For the parabolic seed \eqref{eq:bm} the eigenvalue equation reduces to
Whittaker's equation. The logarithmic coefficient of \eqref{eq:freefay}
determines the source of the resolvent on the quotient. More precisely,
$(\cL_k-\lambda(s))R_s^\Gamma a$ acts by $\pair{a}{B(\mathfrak z)}$ on a
test form $B$, since the quotient angle cancels the multiplicity of the
stabiliser.

For continuation we use the $L^2$ resolvent on $\Rea s>1/2$. We take the
nonnegative self-adjoint realisation associated with the quadratic form
$4\int v^k\|\partial_{\bar\tau}F\|^2\dd u\dd v$ on smooth compactly
supported sections. Decompose the sections at each cusp according to the
translation eigenvectors. In the variable $t=\log v$, the unitary
substitution $F_\nu(v)=v^{(1-k)/2}u_\nu(t)$ gives the one-dimensional
operators
\[
 -\partial_t^2+\frac{(1-k)^2}{4}
       +(2\pi\nu e^t)^2-2\pi k\nu e^t .
\]
The nonzero frequencies are bounded away from zero, so their potentials tend
uniformly to infinity sufficiently far up the cusp. The threshold for the
zero modes is $(1-k)^2/4$. We impose Dirichlet or Neumann conditions at a
fixed height. By compact embedding on the core, the spectrum below the
threshold is discrete of finite multiplicity and can accumulate only at the
threshold.

In particular, zero is separated from the rest of the spectrum. Its
eigenspace is $M_{k,L}(\Gamma)$. The quadratic form forces every element of
the kernel to be holomorphic, and square integrability excludes negative
terms at the cusps. Conversely, bounded holomorphic forms are square
integrable because $k<1$, and cusp cutoffs approximate them in the form
norm.

Write $F_s$ for the local singular solution at a pole or for the incident
term at a cusp. At a pole we average over the stabiliser in
\eqref{eq:elliptic} and sum over it in \eqref{eq:fay}. Choose a smooth
function $\chi$ supported in the corresponding disc or cusp neighbourhood
and equal to one near the source. The continuation is
\begin{equation}\label{eq:parametrix}
 \chi F_s-(\cL_k-\lambda(s))^{-1}[\cL_k,\chi]F_s .
\end{equation}
The commutator has support where the cutoff varies. In the half-plane of
convergence the Poincar\'e series minus $\chi F_s$ is smooth and square
integrable. It satisfies the same inhomogeneous equation as the second term
in the display. Uniqueness gives the identity for real $s>1+|k|/2$, hence
throughout the initial half-plane by analytic continuation.

The formula $\lambda(s)=(1-k)^2/4-(s-1/2)^2$ and the spectral theorem now
give the required continuation. The local factors are meromorphic in $s$,
with gamma factors regular near $s_0$ since $k<1$. Off the source, elliptic
regularity gives continuation in the smooth topology. In a cusp
neighbourhood only the $d_{\nu,s}$ modes remain after removal of the
incident term. At any fixed positive distance above its lower boundary the
nonzero modes and their derivatives decay exponentially. This follows from
the large-argument expansion of $W$ and the rapid decay of the Fourier
coefficients of the smooth boundary data. The estimate is uniform on compact
sets of parameters after the poles have been cleared.

For the unfolding in Appendix~\ref{app:unfold} we also need
bounds for the derivatives of the seed. At zero the $M$ solution
has a convergent Frobenius expansion. At infinity the Whittaker
expansions and the differential equation give the same estimates
after differentiation. On the decaying branch, truncating the
expansion of $W$ at any fixed order leaves an error bounded by the
first omitted power of $(|\nu|v)^{-1}$ times the leading factor,
uniformly for $|\nu|v\ge1$. This follows also by Taylor subtraction
in the Laplace integral for $W$ and continuation in its parameters.
A fixed distance inside the cusp, exponential decay in $|\nu|$
makes these errors summable. The zero modes are explicit powers.
Differentiating them in $s$ introduces logarithms. After clearing
poles, Cauchy's estimates give the bounds for the Laurent coefficients.

Projecting the evaluation source onto the kernel gives \eqref{eq:reskernel},
since $-\lambda'(s_0)=2s_0-1$. Since the residue in \eqref{eq:fayjet} is
antiholomorphic in $\zeta$, its pure holomorphic coefficients of positive
order vanish. For a negative parabolic frequency, integration over a
horizontal period makes the commutator at $s_0$ orthogonal to every
holomorphic form. This removes the spectral pole in the parabolic case as
well.

To prove orthogonality of the special values, begin with $\Rea s$ large.
Unfold \eqref{eq:elliptic} against a holomorphic form. On each circle about
the pole, the product of $X^{-m}$ with a conjugated holomorphic series has
no constant angular coefficient, so its integral vanishes. For
\eqref{eq:parabolic} the negative frequency gives the same cancellation on
every horizontal period. Lemma~\ref{lem:unfoldings} justifies these
unfoldings with cutoffs. In both pairings, the product of the outgoing
constant mode with a bounded form remains integrable in a neighbourhood of
$s_0$, so the angular and horizontal cancellations persist at $s_0$.

By \eqref{eq:betaseed}, subtraction of the holomorphic principal part leaves
a smooth function. Its $\xi_k$-image is holomorphic away from the source by
$\cL_k=-\xi_{2-k}\xi_k$ and extends across the source by smoothness. At the
cusps, \eqref{eq:bm} gives cuspidality at $s_0$.
\end{proof}

The evaluation vectors in \eqref{eq:reskernel} span $M_{k,L}(\Gamma)$, since
a form orthogonal to all of them vanishes at every point. Thus the
holomorphic summand of \eqref{eq:pure} also has a construction by Poincar\'e
series.

\subsection{The residue condition and the series with one pole}\label{sec:construct}
For each prescribed elliptic orbit choose finitely many vectors
$a_{\mathfrak z,m}$ fixed by the stabiliser projection. We denote the
corresponding principal parts by $\mathfrak p$ and put
\[
 \mathbb P_{\mathfrak p}^\Gamma=\sum_{\mathfrak z,m}\mathbb P^{\mathfrak z}_{k,-m,N}(\tau)a_{\mathfrak z,m},\qquad
 F_{\mathfrak c}^\Gamma=\sum_{\mathfrak a,\nu<0}
           F^{L,\Gamma,\mathfrak a}_{c_{\mathfrak a,\nu},\nu} .
\]
The second sum ranges over finitely many compatible negative coefficients in
the chosen coordinates of width one. Let $f$ have these interior
principal parts and a smooth remainder at each pole. For a smooth
form $B$ of weight $2-k$ and dual type define the bilinear
residue pairing by
\begin{equation}\label{eq:resfunctional}
 \Res_{\Gamma,\mathfrak z}(f,B)
  =\frac{2i\Ima\mathfrak z}{\omega_{\mathfrak z,N}}
    \sum_{m\ge1}a_{\mathfrak z,m}\cdot [X^{m-1}]
                      (1-X)^{k-2}B(\mathfrak z_X).
\end{equation}
Here $[X^{m-1}]$ extracts the coefficient of $X^{m-1}\bar X^0$ in
the Taylor expansion at the origin. At full level we write
$\Res_{\mathfrak z}(f,B)$. If $f$ is meromorphic
and $B$ holomorphic, the local pairing is the residue of
$f\cdot B\dd\tau$ divided by $\omega_{\mathfrak z,N}$. Compare
the Eichler pairing in \cite[(A.53)]{BKSZ}, where the second
argument enters through its Eichler integral.

\begin{proof}[Proof of Theorem~\ref{thm:construct}]
Away from the sources,
$\dd(f\cdot g\dd\tau)=-\pair{g}{\xi_k f}v^{2-k}\dd\mu$.
The boundary formula in Appendix~\ref{app:stokes} gives
\[
           (g,\xi_k f)_{2-k,\Gamma}=
   \sum_{\mathfrak a,\nu<0}c_{\mathfrak a,\nu}\cdot
      [q^{-\nu}]g_{\mathfrak a}
       +2\pi i\sum_p\Res_{\Gamma,p}(f,g).
\]
Since $g$ is cuspidal, only the negative indices of $f$ can
contribute at a cusp. By Proposition~\ref{prop:construction} the
shadow belongs to the cusp space, where the Petersson pairing is
positive definite. The identity therefore characterises the vanishing
of the shadow.

Because Fourier expansion at a single cusp is injective, we can choose
Fourier coefficient functionals at infinity that form a basis of the dual of
the cusp space. Solving the resulting finite linear system gives cusp data
with the asserted support.

Conversely, the principal parts of any meromorphic solution satisfy the same
condition by the residue theorem. Subtracting the elliptic and parabolic
sums leaves a holomorphic form bounded at every cusp. The orthogonality in
Proposition~\ref{prop:construction} gives uniqueness when $b=0$, and the
residues in \eqref{eq:reskernel} realise every $b$.
\end{proof}

For one pole we solve \eqref{eq:obstruction} with the negative cusp indices
fixed once for the group $\Gamma$. Choose a basis of coefficient functionals
\[
 \ell_j(g)=d_j\cdot[q^{-m_j}]g,\qquad
 m_j<0,\quad d_j\in V_{m_j}\cap\RR[L'/L],\qquad
     1\le j\le r=\dim S_{\kappa,L}(\Gamma) ,
\]
at infinity. Such a choice is possible since Fourier coefficients separate
cusp forms and each $V_\nu$ has a real basis. Denote the dual basis by
$g_j$, so that $\ell_i(g_j)=\mathbf1_{i=j}$. For a projected vector $a$
we use the elliptic coefficient functional $\ell$ of \eqref{eq:jet}.

\begin{definition}\label{def:meromorphic}
The meromorphic elliptic Poincar\'e series on $\Gamma_0(N)$ with these cusp
indices is
\begin{equation}\label{eq:canonicalH}
 \mathcal Y_{k,-m,N}(\mathfrak z,\tau)a=
 \mathbb P^{\mathfrak z}_{k,-m,N}(\tau)a
     +\sum_{j=1}^r(\ell g_j)F^{L,\Gamma}_{d_j,m_j}(\tau).
\end{equation}
Here
$\ell g=-2\pi i\Res_{\Gamma,\mathfrak z}
(\mathbb P^{\mathfrak z}_{k,-m,N}a,g)$.
If $r=0$ the sum is empty. For $m=1$ the functional reduces
to evaluation, $\ell g=4\pi y_0\,a^tg(\mathfrak z)/\omega_{\mathfrak z,N}$.
\end{definition}
On the basis element $g_j$ the elliptic contribution to the obstruction is
$-\ell g_j$. The parabolic sum cancels it, so Theorem~\ref{thm:construct}
gives meromorphy. The only interior principal part is
$(1-X_{\mathfrak z})^kX_{\mathfrak z}^{-m}a$ modulo $\Gamma$. The series is
bounded at every cusp except possibly infinity and is orthogonal to
$M_{k,L}(\Gamma)$. Changing the cusp indices changes the series by a weakly
holomorphic sum of parabolic Poincar\'e series.

The dual basis $g_j$ also admits a construction by Poincar\'e series. At
weight $\kappa$ we take the dual representation in \eqref{eq:parabolic}. The
zero eigenspace in the proof of Proposition~\ref{prop:construction} is now
$S_{\kappa,L}(\Gamma)$, since a nonzero constant term precludes square
integrability. A point mass belongs locally to $H^{-2}$, so the same
argument continues the resolvent applied to that mass.

For $\mu>0$ we evaluate the Fourier coefficient \eqref{eq:fayfourier} above
the source orbit and divide by the outgoing solution of weight $\kappa$,
which equals $e^{-2\pi\mu v}$ at $s_0=\kappa/2$. Thus the residue of
\eqref{eq:parabolic} in the dual weight, multiplied by $1-k$, represents the
functional $g\mapsto\pair{[q^\mu]g}{u}$ under the Petersson pairing by
\eqref{eq:reskernel}. Taking $\mu=-m_j$ and $u=d_j$ and inverting the
coefficient matrix gives $g_j$.

After tracing to full level we suppress the group superscript. The
stabiliser projection at full level in \eqref{eq:trace} determines which
principal parts survive in the lift. To compare the holomorphic exponents we
write
\begin{equation}\label{eq:remove}
          h_f=f-\mathbb P_{\mathfrak p}=F_{\mathfrak c}+b .
\end{equation}
The harmonic Maass form $h_f$ has the same negative holomorphic Fourier
coefficients at the cusps and the same pairings with $M_{k,L}$ as $f$.

\section{Regularised unfolding of the resolvent}\label{sec:fayunfold}

Unfolding against a parabolic series isolates a Fourier coefficient of the
resolvent. For the theta integral we shall also need to unfold about the
pole. Throughout we keep all cutoffs in \eqref{eq:pairing} independent and scale
the cusp at infinity to width one.

\begin{lemma}\label{lem:unfoldings}
Let $F_s$ denote either $R_s^\Gamma(\cdot,\mathfrak z)a$ or
$\mathbb P^{\mathfrak z}_{k,-m,N}(\cdot,s)a$. For $b\in V_\nu$ and initially
for $\Rea s,\Rea t>2+|k|$ we have
\begin{equation}\label{eq:unfoldfay}
 \begin{aligned}
 &\FP(F_s,B_{\nu,b}^\Gamma(\cdot,\bar t))_{k,\Gamma}\\
 &\quad=\FP\int_0^{\infty}
   \left(\int_0^1\pair{F_s(u+iv)}{b}\e(-\nu u)\dd u\right)
                          b_{\nu,t}(v)v^{k-2}\dd v .
 \end{aligned}
\end{equation}
When a period meets a pole, we interpret the inner integral as
a distribution in $v$, as in Appendix~\ref{app:discs}. For
$\nu=0$ we start with $\Rea t<\Rea s$. The two sides have the same
meromorphic continuation. On the diagonal $s=t$ we keep the original
height cutoff.

Let $B$ be a smooth automorphic test form with
$v^{k/2}\|B\|=O(v^A)$ at each cusp. For continuation we assume
that the period integrals of the pairing have the expansions
of Appendix~\ref{app:cusp}. Unfolding about the pole gives
\begin{equation}\label{eq:unfoldpolar}
\begin{split}
 &\FP(\mathbb P^{\mathfrak z}_{k,-m,N}(\cdot,s)a,B)_{k,\Gamma}\\
 &\quad=-\frac{16\pi y_0^k}{\Gamma(m)\omega_{\mathfrak z,N}}
 \int_0^1r(1-r^2)^{k/2-2}\widehat{\mathcal Q}^{-m}_{s,k/2}(r)\\
 &\qquad{}\times\int_0^{2\pi}e^{-im\theta}
       \pair{a}{(1-X)^{-k}B(\mathfrak z_X)}\dd\theta\dd r ,
 \qquad X=r e^{i\theta}.
\end{split}
\end{equation}
Here $e^{-im\theta}$ is the ordinary exponential. The formula holds
initially for $\Rea s>1+\max(A,|k|/2)$. For the resolvent $R_s^\Gamma$ the
prefactor becomes $-4$ and we set $m=0$ in the radial and angular functions.
The powers of $1-r^2$ and $1-X$ are unchanged, by \eqref{eq:freefay}.
\end{lemma}
\begin{proof}
We use the strip and disc unfoldings of Appendix~\ref{app:unfold}.
For the parabolic series, $b\in V_\nu$ makes the integrand
periodic in $u$. On the truncated strip we keep the top edge at
the original height and remove all images of the pole discs.

Consider the band $\epsilon\le v\le2\epsilon$ at the lower end.
Away from fixed hyperbolic discs about the sources,
$v^{k/2}\|F_s\|$ is bounded. On a disc about $p$, use
$(\tau-p)/\Ima p$ as coordinate. In the unitary model the weight factor has modulus
one. Its derivatives in this coordinate are uniformly bounded,
since $|c|\Ima p/|c\tau+d|\le\Ima p/v$ is bounded on the disc. Lemma~\ref{lem:circlefp} thus bounds the integral
against $v^{k/2} F_s$ by finitely many derivatives of the test
function. The factor $v^{k/2} b_{\nu,t}(v)\e(-\nu u)$ and these
derivatives are $O(\epsilon^{\Rea t})$ by \eqref{eq:bm}.
The estimate in Appendix~\ref{app:unfold} gives
$O(\epsilon^{\Rea t-1})$ for the band. This also bounds the
error from the omitted cusp images there. For the unfolding
against a bounded holomorphic form in
Proposition~\ref{prop:construction}, reduction introduces at most
the extra factor $O(\epsilon^{-\max(k,0)/2})$. The bounds remain
summable in the stated range.

At the top of the strip the period integral pairs the outgoing
coefficient with the incident term. For $\nu\ne0$ the Whittaker
asymptotics give $d_{\nu,s}b_{\nu,t}v^{k-2}=O(v^{-2})$.
For $\nu=0$ the integrand is a multiple of $v^{t-s-1}$.
This proves \eqref{eq:unfoldfay}. We continue the pairing by
\eqref{eq:parametrix} on the compact part and \eqref{eq:cuspfp}
at the cusps. We need no convergence of the continued series
at the bottom of the strip.

For the elliptic series consider an annulus of unit width at
hyperbolic distance $R$ from $\mathfrak z$. Its area and the
height after reduction are $O_{\mathfrak z}(e^R)$. The seed in
unitary weight is $O(e^{-\Rea s R})$. The integral outside a
fixed disc therefore converges absolutely in the asserted range.

In the disc we have $v=y_0(1-r^2)/|1-X|^2$ and
$\dd\mu=4r\dd r\dd\theta/(1-r^2)^2$. The angular integral is $O(r^m)$ for
smooth $B$. Substitution gives \eqref{eq:unfoldpolar}, also
when $B$ is holomorphic. For other values of $s$ we continue
the integral from this half-plane by the pairing on the left.
\end{proof}

\subsection{The mixed Fourier coefficients}
For $F_s=R_s^\Gamma(\cdot,\mathfrak z)a$, write $R_{\nu,s}(v;b)$ for the
inner integral in \eqref{eq:unfoldfay} and set
\[
 I_\nu(s,t)=\FP(F_s,B_{\nu,b}^\Gamma(\cdot,\bar t))_{k,\Gamma},
 \qquad
 P_\nu(\mathfrak z,t)=\pair{a}{B_{\nu,b}^\Gamma(\mathfrak z,\bar t)}.
\]

\begin{theorem}\label{thm:fayfourier}
At every height above the orbit of $\mathfrak z$, the resolvent has Fourier
coefficient
\begin{equation}\label{eq:fayfourier}
       R_{\nu,s}(v;b)=d_{\nu,s}(v)P_\nu(\mathfrak z,s).
\end{equation}
For $\nu\ne0$ its pairing with the parabolic series is the divided
difference
\begin{equation}\label{eq:resolventpair}
  I_\nu(s,t)=\frac{P_\nu(\mathfrak z,s)-P_\nu(\mathfrak z,t)}
                         {\lambda(s)-\lambda(t)}.
\end{equation}
For $\nu=0$ the meromorphic expression off the diagonal and the finite part
on the diagonal are, respectively,
\begin{align}
 I_0(s,t)&=-\frac{P_0(\mathfrak z,t)}{\lambda(s)-\lambda(t)}
                         \qquad(t\ne s),\label{eq:nonresonant}\\
 I_0(s,s)&=\CT_{t=s}I_0(s,t)-\frac{2P_0(\mathfrak z,s)}{(2s-1)^2}.
                       \label{eq:resonant}
\end{align}
At a spectral pole each identity holds in the sense of Laurent expansions in
the indicated variables.
\end{theorem}
\begin{proof}
Apply the Lagrange identity to the strip integral in \eqref{eq:unfoldfay}.
On the strip the sources in the differential equation are evaluations
against the translates of $a$ under the slash action, normalised as in
\eqref{eq:freefay}. Pairing these sources with the incident mode gives
$P_\nu(\mathfrak z,t)$. By unitarity each inverse coset contributes the
value of the corresponding summand of \eqref{eq:parabolic} at $\mathfrak z$.
At a fixed point the repeated sources give the stabiliser sum in
\eqref{eq:fay}. Equivalently, on the quotient the logarithmic singularity
contributes $-P_\nu(\mathfrak z,t)$ at the inner boundary, whose outward
normal points into the excised disc.

Near zero we insert a smooth cutoff on a dyadic band and let the lower bound
tend to zero. The derivatives of the cutoff stay bounded in the rescaled
coordinate. The band estimate therefore makes the lower boundary term tend
to zero. Truncating at height $T$ leaves
\[
\begin{aligned}
 &(\lambda(s)-\lambda(t))\int_0^T R_{\nu,s}(v;b)b_{\nu,t}(v)v^{k-2}\dd v\\
 &\qquad=T^k\big(R_{\nu,s}(T;b)b'_{\nu,t}(T)
       -R'_{\nu,s}(T;b)b_{\nu,t}(T)\big)-P_\nu(\mathfrak z,t).
\end{aligned}
\]
Above the orbit $R_{\nu,s}(\cdot;b)$ is a multiple of $d_{\nu,s}$. Setting
$t=s$ and using the unit Wronskian \eqref{eq:wronskian} determines the
multiple and proves \eqref{eq:fayfourier}. For $\nu\ne0$ the weighted
Wronskian of $d_{\nu,s}$ and $b_{\nu,t}$ tends to one even for unequal
parameters. Indeed, the leading incident and outgoing terms at infinity have
normalisations independent of $s,t$. Taking the limit gives
\eqref{eq:resolventpair}.

For the zero mode the upper boundary factor is
$(s+t-1)T^{t-s}/(2t-1)$. Its finite part vanishes for $t\ne s$,
giving \eqref{eq:nonresonant}. Above the orbit the tail of
the strip integral has density
\begin{equation*}
 \frac{P_0(\mathfrak z,s)}{2t-1}v^{t-s}\frac{\dd v}{v}.
\end{equation*}
Set $\varepsilon=s-t$ in Lemma~\ref{lem:changingpower}.
The coefficient of $\varepsilon$ in
$P_0(\mathfrak z,s)/(2s-1-2\varepsilon)$ is
$2P_0(\mathfrak z,s)/(2s-1)^2$. Subtracting this from
$\CT_{t=s} I_0(s,t)$ gives \eqref{eq:resonant}.
\end{proof}

After the change of weight and sign, the expansion above the orbit agrees
with Fay's parabolic expansion \cite[Theorem 3.1]{Fay}. Taking the angular
coefficient in \eqref{eq:fayjet} gives
\begin{equation}\label{eq:jetfourier}
 \begin{aligned}
 &\int_0^1\pair{\mathbb P^{\mathfrak z}_{k,-m,N}(u+iv,s)a}{b}\e(-\nu u)\dd u\\
 &\quad=\frac{4\pi my_0^k}{\omega_{\mathfrak z,N}}\,d_{\nu,s}(v)
       [\zeta^m]\big((1-\bar\zeta)^{-k}P_\nu(\mathfrak z_\zeta,s)\big).
 \end{aligned}
\end{equation}
The residue of $P_\nu(\mathfrak z_\zeta,s)$ at $s_0$ is antiholomorphic in
$\zeta$, so $[\zeta^m]$ annihilates it. This recovers the positive, negative
and zero modes, including the nonholomorphic tail of each elliptic series.

\begin{corollary}
Take $\CT$ in each spectral parameter before taking $\FP$ in
the height. With $p_j=[(s-s_0)^j]P_\nu(\mathfrak z,s)$ we obtain
\begin{equation*}
 \begin{aligned}
 &\FP\big(\CT_{s=s_0}R_s^\Gamma(\cdot,\mathfrak z)a,
      \CT_{t=s_0}B^\Gamma_{\nu,b}(\cdot,t)\big)_{k,\Gamma}\\
 &\qquad=-\frac{p_1}{1-k}+\frac{2p_{-1}}{(1-k)^3}
  +\mathbf1_{\nu=0}\left(\frac{p_{-1}}{(1-k)^3}
                              -\frac{p_0}{(1-k)^2}\right).
 \end{aligned}
\end{equation*}
\end{corollary}
\begin{proof}
At nonzero frequency the upper integral converges uniformly once the poles
are cleared, since the incident product together with the measure is
$O(v^{-2})$. We take the joint Laurent constant at $s=t=s_0$ in
\eqref{eq:resolventpair} using
\[
 \frac{P_\nu(\mathfrak z,s)-P_\nu(\mathfrak z,t)}{t-s}
  =\frac{p_{-1}}{(s-s_0)(t-s_0)}-p_1+O(|s-s_0|+|t-s_0|).
\]
At zero frequency the upper boundary in the preceding proof adds
$P_0(\mathfrak z,s)T^{t-s}/((2t-1)(t-s))$ to \eqref{eq:nonresonant}. On two
small Laurent circles of distinct radii the outgoing remainder is uniformly
$O(T^{1-\Rea(s+t)})$ at every cusp. To extract the part independent of
$\log T$, replace $T^{t-s}$ by one. This gives
\[
 \frac{P_0(\mathfrak z,s)-P_0(\mathfrak z,t)}{(2t-1)(t-s)}
       -\frac{P_0(\mathfrak z,t)}{(s+t-1)(2t-1)} .
\]
Its joint Laurent constant supplies the stated correction for $\nu=0$.
\end{proof}

\subsection{Fourier coefficients at every height}
We can follow a Fourier coefficient as the line of integration descends
through the orbit of the pole. In the strip at infinity write
\[
 \gamma\mathfrak z=x_\gamma+i h_\gamma,\qquad
 \ell_{\gamma,\nu}=
  \e(-\nu x_\gamma)
     \pair{a}{J_\gamma(\mathfrak z)^{-2k}\varrho_L(\widetilde\gamma)^{-1}b},
 \qquad \gamma\in\Gamma_\infty\backslash\overline\Gamma .
\]
The translation eigenvalue makes $\ell_{\gamma,\nu}$ independent of the
coset representative. When several sources coincide, we retain the
multiplicity in \eqref{eq:fay}. For the radial solutions put
\[
 W_{\nu,s}(v,h)=b_{\nu,s}(v)d_{\nu,s}(h)
                       -d_{\nu,s}(v)b_{\nu,s}(h).
\]

\begin{proposition}\label{prop:allheights}
At any height $v>0$ the Fourier coefficient of the logarithmic resolvent is
\begin{equation}\label{eq:allheights}
 R_{\nu,s}(v;b)
 =d_{\nu,s}(v)P_\nu(\mathfrak z,s)
   +\sum_{h_\gamma>v}\ell_{\gamma,\nu}W_{\nu,s}(v,h_\gamma).
\end{equation}
At each height the correction sum is finite, and it varies continuously
across the source heights. The corresponding formula for
$\mathbb P^{\mathfrak z}_{k,-m,N}(\cdot,s)$ follows by applying
\eqref{eq:fayjet} in the sense of distributions in $v$.
\end{proposition}
\begin{proof}
Once the measure is absorbed into the projected operator on the unfolded
strip, its leading term is $-(v^k\partial_v)'$. A unit source at $h$ has
continuous Green kernel $b_{\nu,s}(\min(v,h))d_{\nu,s}(\max(v,h))$. By
\eqref{eq:wronskian} the jump in $v^k\partial_v$ is $-1$. The projected
source masses are $\ell_{\gamma,\nu}$ by Theorem~\ref{thm:fayfourier}.

Above the orbit, \eqref{eq:fayfourier} determines both the coefficient and
its derivative. At each crossing we add the difference of the two branches
of the Green kernel. Only finitely many crossings occur above any given
positive height, since $h_\gamma=y_0/|c_\gamma \mathfrak z+d_\gamma|^2$.
This proves the identity for real $s>2+|k|$ and hence by continuation.

By \eqref{eq:purepv}, pure derivatives of the logarithm with
respect to $\mathfrak z$ give circular principal values.
From the second derivative onwards, differentiating the
condition $h_\gamma>v$ gives distributions supported at the
source heights.
\end{proof}
If $P_\nu$ has a pole at $s_0$, the first term of \eqref{eq:allheights} has
Laurent constant
\[
 d_{\nu,s_0}(v)\CT_{s=s_0}P_\nu(\mathfrak z,s)+
  \left.\partial_s d_{\nu,s}(v)\right|_{s=s_0}
                                      \Res_{s=s_0}P_\nu(\mathfrak z,s).
\]
In the finite sum we may substitute $s_0$ directly.

\subsection{Kloosterman expansion of the parabolic coefficients}
We use Bruinier's generalised Kloosterman sums \cite[(1.38)]{Br}. For $c>0$
and $M=\left(\begin{smallmatrix}a&*\\c&d\end{smallmatrix}\right)$ with
$ad\equiv1\bmod c$, choose the square root of $c\tau+d$ in the first
quadrant. The entry in row $\gamma$ and column $\beta$ is
\[
 H_c(\nu,\mu)_{\gamma\beta}
 =\frac{e^{-\pi i k/2}}{c}
      \sum_{d\bmod c}^{*}\big(\varrho_L(\widetilde M)^{-1}\big)_{\gamma\beta}
                     \e\left(\frac{\nu a+\mu d}{c}\right).
\]
Here we take $\nu\in\ZZ+q(\beta)$ and $\mu\in\ZZ+q(\gamma)$, setting all
other entries to zero. The star restricts the sum to primitive residue
classes. The translation eigenvalues make the summand independent of the
representatives. For $\Gamma$ the moduli $c$ run through the positive
multiples of $N$, and for $\Gamma_1$ through all positive integers $c$.

The leading coefficient $C_\nu(s)$ of $b_{\nu,s}$ at zero is
\[
 C_\nu(s)=(4\pi|\nu|)^{s+k/2-1}
              \frac{\Gamma(s-\sgn(\nu)k/2)}{\Gamma(2s)}
                    \quad(\nu\ne0),\qquad
 C_0(s)=\frac{1}{2s-1}.
\]
The coefficient of $\e(\mu u)$ in $B_{\nu,b}^\Gamma$ is
\begin{equation}\label{eq:kloos}
 \begin{split}
  &\mathbf1_{\mu=\nu} b_{\nu,s}(v)b+d_{\mu,s}(v)\mathcal S_{\mu,\nu}(s)b,\\
  &\mathcal S_{\mu,\nu}(s)b=
   \frac{\pi\,2^{2-2s}\Gamma(2s)C_\mu(s)C_\nu(s)}
                  {\Gamma(s+k/2)\Gamma(s-k/2)}\\
  &\qquad{}\times\sum_c c^{1-2s} H_c(\nu,\mu)b\,
       {}_0F_1\left(\,;2s;-\frac{4\pi^2\mu\nu}{c^2}\right).
 \end{split}
\end{equation}
The series converges absolutely for $\Rea s>1+|k|/2$. Elsewhere the formula
denotes the continuation of the entire coefficient. In particular we need no
convergence assertion for the unregularised Kloosterman series at $s_0$.

To prove \eqref{eq:kloos}, unfold the right translations for each
nonidentity bottom row. Since $(x+iv)^{-k}=e^{-\pi i k/2}(v-ix)^{-k}$, the
integral multiplying $H_c(\nu,\mu)b$ equals
\[
 \int_{\RR}\frac{b_{\nu,s}(v/(c^2|x+iv|^2))}
                   {c^{k-1}(v-ix)^k}
       \e\left(-\frac{\nu x}{c^2|x+iv|^2}-\mu x\right)\dd x .
\]
Divide by $c^{1-2s}C_\nu(s)v^{s-k/2}$ and use the beta integral for the
Kummer function in $M$. The integrand becomes
\[
 \frac{\e(-\mu x)}{(v-ix)^{s+k/2}(v+ix)^{s-k/2}}
 \sum_{p,q\ge0}\frac{(s+k/2)_p(s-k/2)_q}{(2s)_{p+q}p!q!}
 \left(\frac{-2\pi\nu}{c^2(v-ix)}\right)^p
 \left(\frac{2\pi\nu}{c^2(v+ix)}\right)^q .
\]
For $\nu<0$ we first substitute $u\mapsto1-u$ in the beta integral. For
$\nu=0$ only the term $p=q=0$ remains. The Fourier transform of
$(v-ix)^{-a}(v+ix)^{-b}$ at $\mu$ is
\[
 \frac{2\pi}{\Gamma(a)\Gamma(b)}
 \int_{\max(0,-2\pi\mu)}^\infty
    (u+2\pi\mu)^{a-1}u^{b-1}e^{-v(2u+2\pi\mu)}\dd u
\]
by convolution of two Laplace integrals. The rising factorials cancel, and
the terms of total degree $p+q=j$ have binomial sum
$(-4\pi^2\mu\nu/c^2)^j/j!$. The remaining integral is the Laplace integral
for the Whittaker function $W$ if $\mu\ne0$ and the gamma integral if
$\mu=0$. Restoring $v^{s-k/2}$ gives $d_{\mu,s}(v)$ times
$\pi\,2^{2-2s}\Gamma(2s)C_\mu(s)/(\Gamma(s+k/2)\Gamma(s-k/2))$ in either
case. The bound $|v\pm ix|\ge v$ and exponential decay of the majorants for
the transformed integrals justify the interchanges in the initial
half-plane. This proves the vector-valued version of
\cite[Theorem 3.4]{Fay}.

\subsection{The simultaneous Fourier expansion}
Let $p_\nu$ be the orthogonal projection onto $V_\nu$ and let $\cB_\nu$ be a
real orthonormal basis of this space. We extend the matrices in
\eqref{eq:kloos} by zero on $V_\nu^\perp$. The sums run over rational
frequencies for which $V_\nu\ne0$.

\begin{theorem}\label{thm:double}
In the region $vy_0>1$ the resolvent has the matrix expansion
\begin{equation}\label{eq:double}
\begin{split}
 R_s(\tau,\mathfrak z)
 &=\sum_{\nu}\e(\nu(u-x_0))
     b_{\nu,s}(\min(v,y_0))d_{\nu,s}(\max(v,y_0))p_\nu\\
 &\quad+\sum_{\mu,\nu}\e(\mu u-\nu x_0)
         d_{\mu,s}(v)d_{\nu,s}(y_0)\mathcal S_{\mu,\nu}(s).
\end{split}
\end{equation}
The first line is the periodic free kernel, understood distributionally on
$v=y_0$ or by ordinary limits away from the diagonal. After clearing
spectral poles, the second line is smooth across $v=y_0$ and converges
normally, together with all derivatives, on compact subsets.
\end{theorem}
\begin{proof}
For $b\in\cB_\nu$ we use the symmetry of the resolvent in the normalisation
of \eqref{eq:reskernel} and apply \eqref{eq:allheights} in the other
variable. This gives
\begin{equation}\label{eq:reverseR}
\begin{split}
 \int_0^1R_s(\tau,\mathfrak z)b\,\e(\nu x_0)\dd x_0
   &=d_{\nu,s}(y_0)B_{\nu,b}(\tau,s)\\
   &\quad+\sum_{\gamma\in\Gamma_\infty\backslash\overline\Gamma_1}
    \big(\mathbf1_{v>y_0}\e(\nu u) W_{\nu,s}(y_0,v)b\big)|_k\gamma(\tau).
\end{split}
\end{equation}
The slash operator also acts on the height in the indicator. If $vy_0>1$,
only the identity coset can contribute, since the remaining heights are at
most $1/v$. Substituting \eqref{eq:kloos} now gives the minimum and maximum
in \eqref{eq:double}.

The jump condition and the two end conditions identify the first line with
the translation sum of the free kernel. Subtracting this sum removes all
singularities on the product of the two horizontal periods in the stated
region. Interior regularity and repeated integration by parts in both real
variables give normal convergence of the remainder. At infinity for $\Gamma$
the same argument applies on $vy_0>N^{-2}$.
\end{proof}

\section{Fourier expansion in the pole}\label{sec:harm}
\subsection{Dual parabolic values}
We now regard a Fourier coefficient of the meromorphic series as a function
of the pole. For $\mu\ge0$ and a real vector $d\in V_\mu$ put
\begin{equation}\label{eq:dualparabolic}
    G_{\mu,d}=\xi_k\CT_{s=s_0} B_{\mu,d}^{\Gamma_1}(\cdot,s).
\end{equation}
The elliptic coefficient in \eqref{eq:jetfourier} can be written as a
residue. For any smooth $F$ we have
\[
       (1-X)^{k-2}\xi_k F
           =y_0^{k-1}(1-|X|^2)^k
            \overline{\partial_{\bar X}\big((1-X)^{-k}F\big)}.
\]
Above the orbit of every pole this gives
\begin{equation}\label{eq:jetdual}
 \pair{[q^\mu]\mathbb P_{\mathfrak p}}{d}
          =-2\pi i\sum_p\Res_p(\mathbb P_{\mathfrak p},G_{\mu,d}).
\end{equation}
The residue of $B_{\mu,d}$ is holomorphic and hence annihilated by $\xi_k$.
The factor $4\pi m y_0^k$ in \eqref{eq:jetfourier} accounts for
differentiation and the change of coordinate in \eqref{eq:resfunctional}.

\begin{lemma}\label{lem:dual}
The form $G_{\mu,d}$ is harmonic. Its holomorphic part is
$q^{-\mu}d+O(e^{-\delta v})$ for some $\delta>0$, with no other nonpositive
powers. It is orthogonal to $S_{\kappa,L}$ for the regularised pairing. Its
shadow belongs to $M_{k,L}$ and represents the Fourier coefficient
functional under the Petersson pairing as follows.
\begin{equation}\label{eq:riesz}
 (b,\xi_{2-k}G_{\mu,d})_k=\pair{[q^\mu]b}{d}
                    \qquad (b\in M_{k,L}).
\end{equation}
These conditions determine the form uniquely.
\end{lemma}
\begin{proof}
Expand $B_{\mu,d}(\cdot,s)=B_{-1}/(s-s_0)+B_0+\cdots$. Comparing Laurent
coefficients in the eigenvalue equation and using \eqref{eq:parametrix}
gives $B_{-1}\in M_{k,L}$ and $\cL_k B_0=-(2s_0-1) B_{-1}$. It follows that
$\xi_{2-k}G_{\mu,d}=(2s_0-1)B_{-1}$, so $G_{\mu,d}$ is harmonic.

For $\mu>0$ substitute $d_{\mu,s_0}=e^{-2\pi\mu v}$ in \eqref{eq:wronskian}
to obtain $(\partial_v+2\pi\mu)b_{\mu,s_0}=v^{-k}e^{2\pi\mu v}$. At zero
frequency we have $\partial_v b_{0,s_0}=v^{-k}$. In either case the incident
term maps to $q^{-\mu}d$. All nonzero outgoing modes decay exponentially
together with their parameter derivatives. The outgoing constant term of
$B_0$ is affine in $\log v$, so it contributes only a multiple of $v^{k-1}$
to $G_{\mu,d}$.

Apply \eqref{eq:fpstokes} to $B_0\cdot g\dd\tau$ for
$g\in S_{\kappa,L}$. The boundary integral vanishes because
the growing term of $B_0$ has nonnegative frequency and $g$
is cuspidal. This proves orthogonality. Applying the same
formula to $b\cdot G_{\mu,d}\dd\tau$ gives \eqref{eq:riesz}. Two solutions
therefore have the same shadow. Their difference is a holomorphic cusp form
orthogonal to the entire cusp space and hence vanishes.
\end{proof}

Since $f-\mathbb P_{\mathfrak p}$ is smooth in $\HH$, we may replace
$\mathbb P_{\mathfrak p}$ by $f$ in each local pairing in
\eqref{eq:jetdual}. Combining the elliptic and parabolic terms of
\eqref{eq:pure} gives the Fourier coefficients above the poles.
\begin{equation*}
 \begin{aligned}
 [q^\mu]h_f^+&=[q^\mu]b+
     \sum_{\nu<0}(4\pi|\nu|)^{1-k}\mathcal S_{\mu,\nu}(s_0)c_\nu,\\
 \pair{[q^\mu]f}{d}
  &=\pair{[q^\mu]h_f^+}{d}-2\pi i\sum_p\Res_p(f,G_{\mu,d}),
                    \qquad \mu\ge0,\quad d\in V_\mu\ \text{real}.
\end{aligned}
\end{equation*}
The first equality follows from \eqref{eq:kloos} and \eqref{eq:niebur},
where the superscript $+$ denotes the holomorphic part. The residue
condition \eqref{eq:obstruction} cancels the nonholomorphic tails at
negative frequencies.

\subsection{The meromorphic kernel}
To vary the pole while keeping the cusp indices of
Definition~\ref{def:meromorphic} fixed, introduce the matrix kernel
\begin{equation}\label{eq:kernel}
\begin{aligned}
 \mathcal K^\Gamma(\tau,\mathfrak z)
   &=2iy_0^k\partial_{\mathfrak z}\CT_{s=s_0}R_s^\Gamma(\tau,\mathfrak z)
        +\sum_{j=1}^r F^{L,\Gamma}_{d_j,m_j}(\tau)g_j(\mathfrak z)^t,\\
 \mathcal K&=\Tr_\Gamma^{\Gamma_1}\mathcal K^\Gamma .
\end{aligned}
\end{equation}
Because the trace acts in $\tau$ alone, each form $g_j$ retains its level.
We apply the functional $\ell$ of \eqref{eq:jet} to the transpose of each
row. We recover the series and its trace in the form
\begin{equation}\label{eq:orig}
 F(\tau)=\ell\mathcal K^\Gamma(\tau,\mathfrak z),\qquad
 f(\tau)=\ell\mathcal K(\tau,\mathfrak z).
\end{equation}
The holomorphic part of the Taylor expansion of $\Ima\mathfrak z_\zeta$ is
$y_0/(1-\zeta)$ and $\partial_\zeta\mathfrak z_\zeta=
2iy_0/(1-\zeta)^2$. The chain rule gives the normalisation of
\eqref{eq:fayjet}. Any residue of the resolvent is annihilated by
$\partial_{\mathfrak z}$.

Each column of $\mathcal K$ is meromorphic in $\tau$ and orthogonal to
$M_{k,L}$. Away from points with nontrivial stabiliser this follows from
\eqref{eq:canonicalH} and the trace pairing. At those points it follows by
continuity of the regularised pairing. The transpose of the kernel has
weight $\kappa$ and dual type in $\mathfrak z$. Write
$q_{\mathfrak z}=\e(\mathfrak z)$.

For $\nu\ge0$ and $b\in\cB_\nu$ we modify $G_{\nu,b}$ of
\eqref{eq:dualparabolic} by subtracting the linear combination of dual basis
elements with the prescribed coefficients. Explicitly, we set
\[
 \widetilde G_{\nu,b}=G_{\nu,b}-\sum_j\ell_j(G_{\nu,b}^+)g_j.
\]
Extend this definition by real linearity in $b$. For $\mu<0$ and
$b\in\cB_\mu$ put
\begin{equation}\label{eq:F}
 f_{b,\mu}(\tau)=F^L_{b,\mu}(\tau)
       -\sum_j(b^t[q^{-\mu}]g_j)F^L_{d_j,m_j}(\tau).
\end{equation}
All the parabolic series on the right are taken at full level.

\begin{lemma}\label{lem:dualcoeff}
The forms $f_{b,\mu}$ are weakly holomorphic and orthogonal to $M_{k,L}$.
The parabolic series satisfy the coefficient relation
\begin{equation}\label{eq:coefficientduality}
 b^t[q^\nu]F^{L,+}_{d_j,m_j}=-\ell_j(G_{\nu,b}^+).
\end{equation}
\end{lemma}
\begin{proof}
For each $g\in S_{\kappa,L}\subset S_{\kappa,L}(\Gamma)$, expansion in the
dual basis gives $b^t[q^{-\mu}]g=\sum_j(b^t[q^{-\mu}]g_j)\ell_j(g)$. By
\eqref{eq:fpstokes} the shadow in \eqref{eq:F} therefore pairs
to zero with every $g$ and hence vanishes. Orthogonality follows
term by term.

Next apply \eqref{eq:fpstokes} to $(F^L_{d_j,m_j})^t G_{\nu,b}\dd\tau$. Both
interior pairings vanish by orthogonality. The nonholomorphic tails tend to
zero in the boundary integral, while the holomorphic constant term is the
sum of the two coefficients in \eqref{eq:coefficientduality} with the same
sign. This also holds at $\nu=0$.
\end{proof}

\subsection{Projection in the integration variable}
For $\nu\ge0$ and $b\in\cB_\nu$ the Fourier coefficient at height $v$ is
\begin{equation}\label{eq:mov}
 e^{2\pi\nu v}\int_0^1 \mathcal K(\tau,\mathfrak z)^t b\,\e(-\nu u)\dd u
 =\widetilde G_{\nu,b}(\mathfrak z)-
   \sum_{\gamma\in\Gamma_\infty\backslash\overline\Gamma_1}
      (\mathbf1_{y_0>v}q_{\mathfrak z}^{-\nu}b)|^*_{\kappa}\gamma(\mathfrak z).
\end{equation}
Apply $2iy_0^k\partial_{\mathfrak z}$ to the Laurent constant of
\eqref{eq:allheights}. The derivative annihilates the residue in the source
variable multiplying $\partial_s d$. The outgoing term gives $G_{\nu,b}$,
and \eqref{eq:coefficientduality} accounts for the prescribed cusp terms.

For $v<h$ the unit Wronskian \eqref{eq:wronskian} gives
\[
 e^{2\pi\nu v} W_{\nu,s_0}(v,h)
       =-e^{-2\pi\nu h}\int_v^h r^{-k}e^{4\pi\nu r}\dd r.
\]
Once the phase $\e(-\nu x_\gamma)$ is inserted, the prefactor depending on
$\gamma\mathfrak z$ is antiholomorphic. The derivative therefore acts only
on the upper endpoint. The identity
$\overline{J_\gamma(\mathfrak z)}^{-2k}\gamma'(\mathfrak z)y_0^k h_\gamma^{-k}
=J_\gamma(\mathfrak z)^{-2\kappa}$ gives the dual slash operator, and the
minus sign comes from the integral above. The kernel difference vanishes at
$v=h$, so the first derivative of the indicator contributes nothing. Thus
\eqref{eq:mov} holds distributionally in $v$ and pointwise off the source
heights. Further derivatives act on the indicator.

The Wronskian identity remains valid for $\nu<0$, since $e^{-2\pi\nu v}$
solves the equation for every real $\nu$ at $s_0$. For $\nu<0$ the term in
\eqref{eq:mov} that depends on the source heights is therefore unchanged.
Above all the sources the coefficient is
$\sum_{j:m_j=\nu}(b^t d_j)g_j(\mathfrak z)$ by \eqref{eq:kernel}.

\subsection{Projection in the pole variable}
The indicator in the second term of \eqref{eq:reverseR} leads to
the truncated sum
\[
 Q^{y_0}_{\mu,b}(\tau)=\sum_{\gamma\in\Gamma_\infty\backslash\overline\Gamma_1}
       \left(\mathbf1_{v>y_0}q^\mu b\right)|_k\gamma(\tau).
\]
With the normalisation of Section~\ref{sec:intropole} we have
$L_0(y_0)=y_0^{k-1}/(1-k)$. For every allowed frequency the projection is
\begin{equation}\label{eq:reverseP}
 [q_{\mathfrak z}^{-\mu}]_{y_0}\mathcal K(\tau,\mathfrak z)b
 = Q^{y_0}_{\mu,b}(\tau)-
 \begin{cases}
 f_{b,\mu}(\tau),&\mu<0,\\
  L_\mu(y_0)(\xi_\kappa G_{\mu,b})(\tau),&\mu\ge0 .
 \end{cases}
\end{equation}
To prove this identity, apply
$y_0^k e^{-2\pi\mu y_0}(\partial_{y_0}+2\pi\mu)$ to \eqref{eq:reverseR}. For
$\mu<0$ this operator sends $e^{2\pi|\mu|y_0}\Gamma(1-k,4\pi|\mu|y_0)$ to
$-(4\pi|\mu|)^{1-k}$. Together with the prescribed cusp terms this gives
$-f_{b,\mu}$.

For $\mu\ge0$ integrate the differential equation from infinity. Near $s_0$
we obtain
\[
 y_0^k e^{-2\pi\mu y_0}(\partial_{y_0}+2\pi\mu)d_{\mu,s}(y_0)
 =\lambda(s)\int_{y_0}^\infty
               r^{k-2}e^{-2\pi\mu r}d_{\mu,s}(r)\dd r .
\]
At zero frequency the formula follows directly from $d_{0,s}$. Combining the
residue $\xi_\kappa G_{\mu,b}/(1-k)$ with $\lambda'(s_0)=-(1-k)$ gives the
term $-L_\mu(y_0)\xi_\kappa G_{\mu,b}$.

On $y_0<h$ the same operator sends $W_{\mu,s_0}(y_0,h)$ to $e^{-2\pi\mu h}$.
Indeed, the limit from below at $y_0=h$ follows from \eqref{eq:wronskian},
and the derivative vanishes by the homogeneous equation at $\lambda=0$. This
gives the term $+Q^{y_0}_{\mu,b}$.

\begin{corollary}[Fourier expansion of the exponents]\label{cor:exps}
For $\nu\ge0$ and a real vector $d\in V_\nu$ we have
\begin{equation}\label{eq:fullG}
\begin{split}
 \widetilde G_{\nu,d}(\mathfrak z)
   &=q_{\mathfrak z}^{-\nu}d
       -\sum_{\mu<0}\ \sum_{b\in\cB_\mu}
         q_{\mathfrak z}^{-\mu} b\,(d^t[q^\nu]f_{b,\mu})\\
   &\quad-\sum_{\mu\ge0}\ \sum_{b\in\cB_\mu}
       q_{\mathfrak z}^{-\mu} L_\mu(y_0)b\,(d^t[q^\nu]\xi_\kappa G_{\mu,b}).
\end{split}
\end{equation}
Applying $\ell$ to \eqref{eq:fullG} recovers $d^t[q^\nu]f$ from the Fourier
expansion of a harmonic Maass form in $\mathfrak z$.
\end{corollary}
\begin{proof}
Choose $v>y_0$ with $vy_0>1$. No translate of $\mathfrak z$ then lies above
$v$, and only the identity coset contributes to $Q^{y_0}_{\mu,b}$. Comparing
the two projections \eqref{eq:mov} and \eqref{eq:reverseP} over the same two
periods determines every Fourier coefficient at any prescribed height
$y_0>0$. Smoothness and Fourier inversion give local normal convergence with
all derivatives in $\mathfrak z$.
\end{proof}

In the common region $vy_0>1$ we can combine both projections in one
formula. With $\alpha$ running through the allowed exponents in $[0,1)$ we
obtain
\begin{equation*}
 \begin{split}
 \mathcal K(\tau,\mathfrak z)
 &=\sum_{\alpha}
       \frac{\e(\alpha(\tau-\mathfrak z))}{1-\e(\tau-\mathfrak z)}p_\alpha
    +\sum_j q^{m_j}d_jg_j(\mathfrak z)^t\\
 &\quad+\sum_{\nu\ge0}\ \sum_{b\in\cB_\nu}
   q^\nu b\,\big(\widetilde G_{\nu,b}(\mathfrak z)-q_{\mathfrak z}^{-\nu}b\big)^t .
\end{split}
\end{equation*}
Differentiating the first line of \eqref{eq:double} gives the Cauchy term.
For $v>y_0$ its geometric expansion uses $\nu\ge0$. For $v<y_0$ the
expansion is $-\sum_{\nu<0}q^\nu q_{\mathfrak z}^{-\nu}p_\nu$. For $v>y_0$
the remaining terms follow from meromorphy and \eqref{eq:mov}. Subtracting
the Cauchy term leaves a function of $\tau$ without poles in the strip
$v>1/y_0$. Its Fourier expansion converges normally on compact subsets of
this strip. When the line of integration crosses the pole, the change in the
expansion of the Cauchy term contributes to the lift.

\section{The regularised theta lift}\label{sec:theta}
We prove Theorem~\ref{thm:properties} and compare the truncations for
$\Gamma$ and $\Gamma_1$. We then unfold the elliptic series and the
resolvent to prove Theorems~\ref{thm:ellipticlift} and~\ref{thm:reverse}.

Multiplication by $v^{1-k}$ makes the Siegel theta function of
Section~\ref{sec:main} a form of weight $k$ and type
$\varrho_L$ in $\tau$. For signature $(b^+,b^-)$ with $b^+-b^-=2k$ we use
the measure $v^{b^+/2}\dd\mu$ in \eqref{eq:mainlift}. This convention also
covers the lattices obtained by splitting off one or two hyperbolic planes
over $\QQ$.

\begin{proof}[Proof of Theorem~\ref{thm:properties}]
\emph{Transformation law.}
An isometry $\sigma\in\mathrm O^+(L)$ permutes the standard basis of
$\CC[L'/L]$ and commutes with the Weil representation. Changing the
summation variable from $\lambda$ to $\sigma\lambda$ gives
$\Theta_L(\tau,\sigma Z)=\sigma\Theta_L(\tau,Z)$. The Hermitian pairing
is invariant under this permutation, so the two integrands agree before
any finite parts are taken. Elements of $\Gamma(L)$ fix $f$.
For $\alpha\in K$ the Eichler transformation
\[
 x\longmapsto x+(x,z)\alpha-(x,\alpha)z-q(\alpha)(x,z)z
\]
lies in $\Gamma(L)$ and takes $Z_L$ to $(Z+\alpha)_L$, by
\cite[(3.48)]{Br}. This gives periodicity.

\emph{Regularity.}
If the Fourier coefficients are real, then
$f(-\bar\tau)=\overline{f(\tau)}$ by meromorphic continuation. The
theta kernel has the same symmetry. Reflection of the truncated domain
therefore gives a real finite part.

On a compact truncation, Lemma~\ref{lem:circlefp} bounds the
principal values by finitely many derivatives of the test density.
The density depends real analytically on $Z$. Above the poles
we integrate over a complete period. The contribution of a
vector $\lambda$ is then
\[
 c_f(\lambda+L,q(\lambda))e^{-4\pi v q(\lambda_Z)}\,\frac{\dd v}{v}.
\]
The zero vector accounts for the subtraction $c_f(0,0)\log T$. Fix a height
$v_0$ above the poles. The positive Fourier coefficients satisfy
$|c_f(\delta,\nu)|\ll_{v_0} e^{2\pi v_0\nu}$. For
$\nu=q(\lambda)\ge0$ we have
\[
 |c_f(\lambda+L,\nu)|e^{-4\pi vq(\lambda_Z)}
 \ll_{v_0}e^{-2\pi vq_Z(\lambda)}
 \qquad(v\ge v_0),
\]
since $2q(\lambda_Z)=q_Z(\lambda)+\nu$. For $-M\le\nu<0$ the same
argument gives a bound by a constant times $e^{-\pi vq_Z(\lambda)}$
whenever $q_Z(\lambda)\ge 2M$. On a compact set of planes the majorants
$q_Z$ are uniformly positive definite. Apart from finitely many vectors
the Gaussian bounds thus persist, with smaller constants in the
exponents, in a complex neighbourhood of the real coordinates. The
remaining tail converges normally there. On smaller compact sets the
Cauchy estimates give the same conclusion for every derivative. The
constant subtraction is independent of $Z$.

\emph{Singularities.}
Among the finitely many terms set aside, only the nonzero vectors
perpendicular to $Z_0$ can give singularities near $Z_0$. Each contributes
\[
 c_f(\lambda+L,q(\lambda))\,\Gamma(0,4\pi v_0q(\lambda_Z)).
\]
Since $\Gamma(0,t)+\log t$ is analytic at zero,
\[
 \Phi^L(Z,f)+
 \sum_{\substack{\lambda\in L',\ q(\lambda)<0\\ \lambda\perp Z_0}}
 c_f(\lambda+L,q(\lambda))\log q(\lambda_Z)
\]
extends real analytically across $Z_0$. We omit zero coefficients.
Locally represent the oriented plane by an isotropic line with a
nonvanishing holomorphic section $Z_L$. Then
\[
 q(\lambda_Z)=\frac{|(\lambda,Z_L)|^2}{(Z_L,\overline{Z_L})}.
\]
Indeed, the real and imaginary parts of $Z_L$ are orthogonal and have
equal norm. The denominator is positive and $(\lambda,Z_L)$ is a local
equation of $\lambda^\perp$ with a simple zero. If $g=0$ defines a
component of multiplicity $a$ in $H(f)$, grouping the proportional
vectors gives $-4a\log|g|$, since \eqref{eq:heegner} counts both
signs with a factor of $1/2$.
When the total multiplicity vanishes, the logarithms cancel and the
lift continues real analytically across that component.

Integration in a transverse complex coordinate shows that each logarithm
is locally in $L^p$ for $1\le p<\infty$ with respect to the invariant
measure $\dd X\dd Y/q(Y)^l$. There are only
finitely many such terms near each point, even at an intersection.
Off their zero sets the logarithms of absolute values of holomorphic
functions are pluriharmonic. Hence $\partial\bar\partial$ of the lift
there agrees locally with $\partial\bar\partial$ of the real analytic
remainder. These extensions agree on overlaps and are invariant
by~\textup{(i)}. In particular, the classical Laplacian of the lift
off $H(f)$ extends real analytically across $H(f)$.

\emph{The invariant Laplacian.}
We use the differential equation of \cite[Proposition 4.5]{Br},
\begin{equation}\label{eq:thetaheat}
 \cL_k\bigl(v^{1-k}\Theta_L(\tau,Z)\bigr)
       =-2v^{1-k}\Omega_Z\Theta_L(\tau,Z).
\end{equation}
We give the calculation in local coordinates so that it applies also
when $l=1,2$ or $L$ has no rational isotropic vector. With
$h=-\partial\bar\partial\log(Z_L,\overline{Z_L})$ as Hermitian matrix,
the operator in \cite[(4.1)]{Br} is
$\Omega=\frac14\operatorname{tr}(h^{-1}\partial\bar\partial)$.
Indeed, in tube coordinates $(Z_L,\overline{Z_L})=4q(Y)$. If $S$
is the Gram matrix of the bilinear form on the tube, differentiation
gives $h^{-1}/4=YY^t-q(Y)S^{-1}$, as in \cite[(4.1)]{Br}.

At any fixed plane choose an oriented orthonormal basis $e_1,e_2$
and an orthogonal basis $d_1,\ldots,d_l$ of its complement with
$(d_j,d_j)=-1$. With $U=e_1+ie_2$ a local section is
\[
 Z_L(t)=U+\sum_{j=1}^l t_jd_j+\frac14\sum_{j=1}^l t_j^2\,\bar U .
\]
Then $(Z_L(t),\overline{Z_L(t)})=2-\sum_j|t_j|^2+O(|t|^4)$, so at
$t=0$ we have $\Omega=\frac12\sum_j\partial_{t_j}\partial_{\bar t_j}$.
Write $P=q(\lambda_Z)$ and $Q=q(\lambda_{Z^\perp})$. Differentiating
the quotient for $P$ above gives at the origin
\[
 \sum_j\partial_{t_j}\partial_{\bar t_j}P=\frac l2P-Q,\qquad
 \sum_j|\partial_{t_j}P|^2=-PQ.
\]
Since $P+Q=q(\lambda)$ is fixed, the $Z$-dependence of
$\e(\tau P+\bar\tau Q)$ is through $e^{-4\pi vP}$. Thus, for
$G=v^{1-k}\e(\tau P+\bar\tau Q)$,
\[
 -2\Omega G=(2\pi lvP-4\pi vQ+16\pi^2v^2PQ)G=\cL_kG.
\]
The last equality follows by inserting
$v^k\partial_{\bar\tau}G=\tfrac i2(1-k+4\pi vQ)\e(\tau P+\bar\tau Q)$
in the definition of $\cL_k$. Normal convergence with derivatives
on compact sets gives~\eqref{eq:thetaheat}.

Put $B(\tau,Z)=\xi_k(v^{1-k}\Theta_L(\tau,Z))$. This is a smooth
form of weight $2-k$ and type $\varrho_L^*$, so $f\cdot B\dd\tau$
is invariant. Away from the poles of $f$, holomorphy and
$\dd\bar\tau\wedge\dd\tau=2i\dd u\wedge\dd v$ give
\begin{align*}
 \dd(f\cdot B\dd\tau)
 &=\pair{f}{\cL_k(v^{1-k}\Theta_L)}\,v^k\dd\mu\\
 &=-2\Omega_Z\pair{f}{\Theta_L}\,v\dd\mu .
\end{align*}
Indeed, $2i\partial_{\bar\tau} B$ is the complex conjugate of
$-4\partial_\tau(v^k\partial_{\bar\tau}(v^{1-k}\Theta_L))$.

First take $Z$ off the individual hyperplanes with nonzero
coefficient in \eqref{eq:heegner}. The estimate in
Lemma~\ref{lem:circlefp} applies at every pole to the kernel
and its derivatives in $Z$. At the cusp we integrate over
a period before removing the cutoff. By~\textup{(ii)} the
remaining terms and their derivatives decay exponentially,
apart from the subtraction $c_f(0,0)\log T$, which is
independent of $Z$. We may therefore apply $\Omega_Z$ under
the integral by Appendix~\ref{app:unfold}. Applying
Lemma~\ref{lem:fpstokes} to $f\cdot B\dd\tau$ gives
\begin{equation}\label{eq:lapstokes}
 \Omega\Phi^L(Z,f)=
 \frac12\FP_T\int_0^1(f\cdot B)(u+iT,Z)\dd u
        +\pi i\sum_p\Res_p(f,B).
\end{equation}
Differentiating the theta series gives
\[
 B(\tau,Z)=\sum_{\lambda\in L'}
  \bigl(1-k+4\pi vq(\lambda_{Z^\perp})\bigr)
  \e\bigl(-\bar\tau q(\lambda_Z)-\tau q(\lambda_{Z^\perp})\bigr)
  \ve_{\lambda+L}.
\]
The period integral in \eqref{eq:lapstokes} is therefore
\begin{equation*}
 \sum_{\lambda\in L'}c_f(\lambda+L,q(\lambda))
   \bigl(1-k+4\pi Tq(\lambda_{Z^\perp})\bigr)e^{-4\pi Tq(\lambda_Z)}.
\end{equation*}
The nonzero vectors with nonvanishing coefficient give exponential
decay by~\textup{(ii)}. The zero vector gives $(1-k)c_f(0,0)$.
Since $(1-k)/2=l/4$, this proves \eqref{eq:laplacian}.

To express the same residue in the coordinate $\tau-\mathfrak z$,
set $\bar X=0$ in the Taylor series of $B$. This sets
$\bar\tau=\overline{\mathfrak z}$, so the resulting holomorphic germ
has coefficients $\partial_\tau^r B(\mathfrak z,Z)/r!$. The residue
of its product with $f\dd\tau$ is invariant under the holomorphic
change of coordinate. Pairing with the Laurent coefficients of $f$
now gives \eqref{eq:polecontribution}. The finite sum is real analytic in $Z$.
By~\textup{(ii)} the identity extends across every component of
multiplicity zero.

\emph{Wall crossing.}
At a rational cusp the sum over the fibres of $p$ gives the form $f_K$
of type $\varrho_K$, as shown at the start of
Section~\ref{sec:generalcusp}. The arrangement \eqref{eq:walls} is locally
finite. At a point on a wall we have
$q_w(\lambda)=-q(\lambda)\le M$, and the positive definite norms are
uniformly comparable on compact subsets. We keep all multiples in
\eqref{eq:walls}, even if their coefficients sum to zero over a fibre of
$p$.

The integral over the compact truncation is real analytic, so it suffices to
examine the cusp above all poles. Integrating over a period at height $v>H$
pairs each vector $\lambda$ with the coefficient
$c_{f_K}(\lambda+K,q(\lambda))$. Apart from this coefficient the resulting
integral is
\begin{align*}
 \sqrt{q(Y)}\int_H^\infty e^{-\pi(\lambda,Y)^2v/q(Y)}
                      \frac{\dd v}{v^{3/2}}
  ={}&2\sqrt{\frac{q(Y)}H}\,e^{-\pi(\lambda,Y)^2 H/q(Y)}\\
 &-2\pi|(\lambda,Y)|\erfc\left(|(\lambda,Y)|\sqrt{\frac{\pi H}{q(Y)}}\right).
\end{align*}
The only nonanalytic term is $-2\pi|(\lambda,Y)|$, since
$\erfc(t)-1$ is odd and analytic. The Gaussian estimates in the proof
of~\textup{(ii)} apply to the remaining sum after we remove the finitely
many roots through a given point. Pairing a root with its negative
gives the term
\[
 -4\pi c_{f_K}(\lambda+K,q(\lambda))\,|(\lambda,Y)|.
\]
When $(\lambda,Y)$ changes from positive to negative, the linear
expression changes by $8\pi c_{f_K}(\lambda+K,q(\lambda))(\lambda,Y)$.
Summing over the fibres gives \eqref{eq:walljump}.

Local finiteness along a segment joining two chambers makes the sum finite.
Each root contributes only its net change of sign, so the jump is
independent of the path. Removing the resulting linear terms leaves a
function analytic even at intersections of walls. Scaling $Y$ proves
homogeneity.

When $f_K$ is weakly holomorphic, the homogeneous Lorentzian integral is
piecewise linear by \cite[Theorem 10.3]{Borcherds}. On a ray this follows
from homogeneity alone. In both cases we can take the linear part to be the
entire integral.
The regularity in~\textup{(ii)} shows that crossing a wall away from
the Heegner divisor produces no singularity in $\Phi^L$.
\end{proof}

\subsection{The input level and the cusp heights}
The group $\Gamma=\Gamma_0(N)$ acts on the input variable. To compare the
lift of the trace with the pairing \eqref{eq:pairing} on the subgroup, we keep
the theta kernel fixed and compare truncation heights. At each cusp choose
$\sigma_{\mathfrak a}\in\Gamma_1$ with
$\sigma_{\mathfrak a}\infty=\mathfrak a$, and denote the cusp width by
$h_{\mathfrak a}$. In coordinates of width one we have
\[
 F_{\mathfrak a}(\tau)=h_{\mathfrak a}^{k/2}
      (F|_k\widetilde\sigma_{\mathfrak a})(h_{\mathfrak a}\tau),
 \qquad
 (v^{1-k}\Theta_L)_{\mathfrak a}(\tau,Z)
 =h_{\mathfrak a}^{1-k/2}v^{1-k}\Theta_L(h_{\mathfrak a}\tau,Z).
\]
Under this scaling the translation matrix is
$\varrho_L(T)^{h_{\mathfrak a}}$. For meromorphic $F$ write
$c_{\mathfrak a}(r,\nu)$ for the coefficient of $q^\nu\ve_r$. The allowed
exponents satisfy $\nu\equiv h_{\mathfrak a}q(r)\bmod\ZZ$.

\begin{proposition}\label{prop:width}
For $f=\Tr_{\Gamma}^{\Gamma_1} F$ and $\mu\equiv q(r)\bmod\ZZ$ we have
\begin{align}
   [q^\mu]f_r
       &=\sum_{\mathfrak a}h_{\mathfrak a}^{\,1-k/2}
             c_{\mathfrak a}(r,h_{\mathfrak a}\mu),\label{eq:widthcoef}\\
 \FP(F,v^{1-k}\Theta_L)_{k,\Gamma}
      &=\Phi^L(Z,f)+\sum_{\mathfrak a}
             h_{\mathfrak a}^{\,1-k/2}
                c_{\mathfrak a}(0,0)\log h_{\mathfrak a} .
                                                 \label{eq:widthlift}
\end{align}
The same identities hold for the holomorphic coefficients and lifts of the
harmonic inputs in \eqref{eq:remove}. They hold off the Heegner divisors
attached to the individual cusp data and extend by continuation wherever the
singularities cancel.
\end{proposition}
\begin{proof}
Choose the coset representatives $\sigma_{\mathfrak a}T^j$ with
$0\le j<h_{\mathfrak a}$. Summing the phases
$\e(j(\nu/h_{\mathfrak a}-q(r)))$ gives \eqref{eq:widthcoef}. The translates
of the truncated domain for the full group cut the normalised cusp at height
$T/h_{\mathfrak a}$. They preserve the polar radii, and the coset
multiplicities account for the quotient angles.

At each cusp the sole term with logarithmic primitive is
$h_{\mathfrak a}^{\,1-k/2}c_{\mathfrak a}(0,0)\dd v/v$, since the scaled
theta kernel starts with $h_{\mathfrak a}^{\,1-k/2}v^{1-k}\ve_0$.
Cutting at $T/h_{\mathfrak a}$ subtracts $\log h_{\mathfrak a}$
from the finite part of $\int\dd v/v$ by Appendix~\ref{app:cusp}.
This gives \eqref{eq:widthlift}. The exponentially decaying
harmonic tails affect neither calculation.
\end{proof}

For a meromorphic input $F$ on $\Gamma$, the Laplace equation takes
the form
\[
 \Omega_Z\FP(F,v^{1-k}\Theta_L)_{k,\Gamma}
 =\frac l4\sum_{\mathfrak a}h_{\mathfrak a}^{\,1-k/2}
            c_{\mathfrak a}(0,0)
   +\pi i\,\sum_p\Res_{\Gamma,p}\bigl(F,\xi_k(v^{1-k}\Theta_L)\bigr).
\]
Indeed, the correction in \eqref{eq:widthlift} is independent of $Z$,
and \eqref{eq:widthcoef} gives the first term. Each $\Gamma$-orbit
above a full-level pole occurs $\omega_{\mathfrak z}/\omega_{\mathfrak z,N}$
times in the trace. The circular boundary integral is invariant under
the change of variable in each coset. Division by $\omega_{\mathfrak z}$
in \eqref{eq:polecontribution} therefore gives exactly the factor
$1/\omega_{\mathfrak z,N}$ in \eqref{eq:resfunctional}. This argument
also applies when the traced principal parts cancel.

For the meromorphic Poincar\'e series \eqref{eq:primary} the functional
$\ell$ of \eqref{eq:jet} determines both the pole term and the jumps
of the Weyl vector.
With $B(\tau,Z)=\xi_k(v^{1-k}\Theta_L(\tau,Z))$, the pole term in
\eqref{eq:laplacian} is $-\tfrac12\ell B$ by \eqref{eq:resfunctional}.
For the first two elliptic orders this gives
\[
 -\frac12\ell B=-\frac{2\pi y_0}{\omega_{\mathfrak z,N}}\,a^t
 \begin{cases}
 B(\mathfrak z,Z), &m=1,\\
 (2-k)B(\mathfrak z,Z)+2iy_0\,\partial_\tau B(\mathfrak z,Z), &m=2.
 \end{cases}
\]
The term $(2-k)B$ comes from differentiating $(1-\zeta)^{k-2}$ in
\eqref{eq:jet}. The only cusp at which \eqref{eq:canonicalH} can have
a pole is infinity, of width one. Hence \eqref{eq:widthcoef} gives
the principal part of the trace at infinity as
$\sum_{j=1}^r(\ell g_j)q^{m_j}d_j$. Thus \eqref{eq:walljump} becomes
\[
 \varrho_f(W')-\varrho_f(W)=
 \sum_{j=1}^r(\ell g_j)
 \sum_{\substack{\lambda\in K',\ q(\lambda)=m_j\\
                  (\lambda,W)>0,\;(\lambda,W')<0}}
 \ \sum_{p(\delta)=\lambda+K}(d_j)_\delta\,\lambda .
\]
In particular, when $S_{\kappa,L}(\Gamma)=0$ this series has no walls,
although its pole can still contribute to the Laplacian.

If we use the heights inherited from the full-group truncation, the trace
identity holds without a correction. We can also compare the two truncations
before specialising the spectral parameter. Suppose the outgoing constant
term in component zero at the normalised cusp is
$C_{\mathfrak a}(s)v^{-\varepsilon}$, where $\varepsilon=s-s_0$. Tracing
over the cusps gives the coefficient
\begin{equation}\label{eq:widthspectral}
  \sum_{\mathfrak a}
         h_{\mathfrak a}^{1-k/2+\varepsilon} C_{\mathfrak a}(s).
\end{equation}
To pass from the traced lift to the subgroup pairing for the Laurent
constant of a logarithmic resolvent, add
\[
  \sum_{\mathfrak a}h_{\mathfrak a}^{1-k/2}
   \left(C_{\mathfrak a,0}\log h_{\mathfrak a}
         +\tfrac12 C_{\mathfrak a,-1}\log^2 h_{\mathfrak a}\right),
 \qquad C_{\mathfrak a,j}=[\varepsilon^j]C_{\mathfrak a}(s).
\]
Indeed, the primitive in the height variable is $h_{\mathfrak a}^{1-k/2}$
times $C_{\mathfrak a,0}\log v-
C_{\mathfrak a,-1}\log^2 v/2$ up to an additive constant. Equivalently, the
correction is the coefficient of $\varepsilon$ in \eqref{eq:widthspectral}
minus $\sum_{\mathfrak a} h_{\mathfrak a}^{1-k/2}C_{\mathfrak a,1}$. This is
precisely the change in the subtraction in \eqref{eq:ellipticlift}.

\subsection{Unfolding the elliptic source in the theta integral}
For the three families $F_s$ of Theorem~\ref{thm:ellipticlift}, the
outgoing coefficient $C(s)$ at frequency zero is given by
\eqref{eq:fayfourier}, \eqref{eq:jetfourier} and \eqref{eq:kloos},
respectively.

For the elliptic lift $\Phi^L(Z,F_s)$ we insert
$v^{1-k}\Theta_L(\tau,Z)$ in \eqref{eq:unfoldpolar} in the half-plane
of convergence. The angular integral then has test function
\[
 (1-X)^{-k}(\Ima\mathfrak z_X)^{1-k}\Theta_L(\mathfrak z_X,Z).
\]

For a parabolic series of negative index $\nu$, integration over one period
selects the vectors with $q(\lambda)=\nu$. Set
$u_\lambda=2|\nu|/(q_Z(\lambda)+|\nu|)$. Each such vector contributes
$a_{\lambda+L}$ times
\begin{equation}\label{eq:radialeval}
\begin{aligned}
 &(4\pi|\nu|)^{1-k}\int_0^\infty
       b_{\nu,s}(v)e^{-2\pi v q_Z(\lambda)}\,\frac{\dd v}{v}\\
 &\qquad=\frac{\Gamma(s-k/2)\Gamma(s+k/2)}{\Gamma(2s)}
  u_\lambda^{s-k/2}\,
   {}_2F_1(s-k/2,s+k/2;2s;u_\lambda).
\end{aligned}
\end{equation}
To evaluate the integral put $t=4\pi|\nu|v$. The Whittaker factor in
\eqref{eq:bm} becomes $e^{-t/2}t^{s-k/2}{}_1F_1(s+k/2;2s;t)$. Combining the
two exponentials and integrating the Kummer series term by term against
$e^{-t/u_\lambda}\dd t/t$ gives the stated hypergeometric expression, since
$u_\lambda<1$ away from $\lambda^\perp$. This is Bruinier's radial integral
\cite[Chapter 2]{Br} with the normalisation of \eqref{eq:niebur}.

\begin{proof}[Proof of Theorem~\ref{thm:ellipticlift}]
In a reduced cusp the estimate $v^{k/2}\|v^{1-k}\Theta_L\|=O_Z(v^{1-k/2})$
allows us to apply Lemma~\ref{lem:unfoldings} for $\Rea s>2+|k|$. This gives
the angular integral. For the parabolic series we use the strip argument of
the same lemma with test function $v^{1-k}\Theta_L$. Near the lower end the
extra factor $O_Z(v^{k/2-1})$ from reduction leaves the band estimates
summable.

At the upper end we integrate the growing incident term over complete
periods. Away from the corresponding Heegner divisors all matching terms
decay exponentially, as in the proof of
Theorem~\ref{thm:properties}\textup{(ii)}. This also
follows directly from $q_Z(X)-|\nu|=2q(X_Z)>0$ for $q(X)=\nu<0$.

Fix $V_0$ above all source heights. After integration over a
period the only term above $V_0$ without exponential decay is
$C(s)v^{-1-\varepsilon}\dd v$. On the compact part
Lemma~\ref{lem:circlefp} allows us to take the Laurent coefficients
under the integral. After clearing the spectral poles, the
Gaussian bounds and the expansions following
\eqref{eq:parametrix} hold uniformly on a small circle about
$s_0$. Thus the same is true of the decaying tail by
Appendix~\ref{app:unfold}.

For the remaining term the integral up to $T$ is
\begin{equation}\label{eq:resonanttail}
      C(s)\frac{V_0^{-\varepsilon}-T^{-\varepsilon}}{\varepsilon}.
\end{equation}
Taking $\FP_T$ in \eqref{eq:resonanttail} for $\varepsilon\ne0$
gives $C(s)V_0^{-\varepsilon}/\varepsilon$ by \eqref{eq:cuspfp}.
By \eqref{eq:fpcorrection} its Laurent constant exceeds the
finite part of the corresponding term for $F^{[0]}$ by $C_1$.
The polar terms
are $C_{-1}/\varepsilon^2$ and
$(C_0-C_{-1}\log V_0)/\varepsilon$. The term
$-C_{-1}\log V_0$ is the contribution of the same interval
to $\Phi^L(Z,F^{[-1]})$. Adding the compact part and the
decaying tail gives both assertions.
\end{proof}

For \eqref{eq:primary} we trace the two summands in \eqref{eq:canonicalH}
separately. The elliptic family \eqref{eq:elliptic} and the parabolic
families $(4\pi|m_j|)^{1-k}B^\Gamma_{m_j,d_j}(\cdot,s)$ are regular at
$s_0$. Thus \eqref{eq:ellipticlift} applies to their sum, and the term to
subtract is the derivative of \eqref{eq:widthspectral}.

\subsection{Fourier modes of the pole in the theta integral}\label{sec:reverse}
To deduce \eqref{eq:matrixlift} from \eqref{eq:orig}, we must
pass $\ell$ through the integral. Near the pole we translate
the test density as in Appendix~\ref{app:unfold} and use
\eqref{eq:purepv} for the higher derivatives. At the cusp the
Gaussian bounds in the proof of
Theorem~\ref{thm:properties}\textup{(ii)} hold uniformly for
$\mathfrak z$ in a compact set, with all the derivatives in
$\ell$, away from the prescribed divisors. This proves the identity.

We adopt the same column convention for $R_s=R_s^{\Gamma_1}$. Fix a
frequency $\mu$ and a vector $b\in\cB_\mu$. We first compute the ordinary
coefficient of $\e(-\mu x_0)$ and defer the exponential normalisation in
$[q_{\mathfrak z}^{-\mu}]_{y_0}$.

\begin{proposition}
For $\Rea s>2+|k|/2$ the lift of the level-one resolvent satisfies\label{pr:radial}
\begin{equation}\label{eq:radialPhi}
 \begin{aligned}
 \int_0^1 b^t\Phi^L(Z,R_s)\e(\mu x_0)\dd x_0
  =\sum_{q(X)=\mu} b_{X+L}\int_0^\infty
     & b_{\mu,s}(\min(v,y_0))\,d_{\mu,s}(\max(v,y_0))\\
     &{}\cdot e^{-2\pi q_Z(X)v}\,\frac{\dd v}{v}.
 \end{aligned}
\end{equation}
We continue the right-hand side as a whole. At $\mu=0$ the zero vector
contributes $b_0$ times
\begin{equation}\label{eq:Xzero}
 \frac{y_0^{1-k}}{2s-1}
       \left(\frac1{s-k/2}+\frac1{s-s_0}\right).
\end{equation}
\end{proposition}
\begin{proof}
Insert \eqref{eq:reverseR} in the truncated theta integral.
The logarithmic singularity is integrable on the product with
the $x_0$ period by Appendix~\ref{app:unfold}. Unfold the first
term as in \eqref{eq:unfoldfay} and the second in the same strip,
retaining its lower
cutoff $v>y_0$. On $v>y_0$ the two incident terms combine to give
\[
 d_{\mu,s}(y_0)b_{\mu,s}(v)+W_{\mu,s}(y_0,v)
                  =b_{\mu,s}(y_0)d_{\mu,s}(v).
\]
For $v<y_0$ only the first term occurs. Integration over a complete period
selects the theta vectors with $q(X)=\mu$, and the measure reduces to
$v\,\dd v/v^2=\dd v/v$.

It remains to restore the omitted cusp images. The small-$v$ branch is
$O_{y_0}(v^{\Rea s-k/2})$, while
$\sum_X e^{-2\pi q_Z(X)v}\ll_Z v^{-(l+2)/2}$. Hence the omitted integrals
tend to zero. At the upper end the incident terms cancel at the same cutoff,
even at zero frequency, leaving only the outgoing solution. These estimates
justify the regularised unfolding and the interchange of integrals. For
$X=0$ we integrate each power on its interval to obtain~\eqref{eq:Xzero}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reverse}]
In \eqref{eq:radialPhi} we take the Laurent constant with the correction
\eqref{eq:ellipticlift} in each column. At finite height we apply
$y_0^k e^{-2\pi\mu y_0}(\partial_{y_0}+2\pi\mu)$ to the Laurent constant
of \eqref{eq:reverseR}. Adding the prescribed cusp terms gives the
two cases of~\eqref{eq:reversePhi} by~\eqref{eq:reverseP}.

We next unfold $Q^{y_0}_{\mu,b}$. Its support condition $v>y_0$ excludes all
the omitted lower horoballs once $T>1/y_0$. The moving boundary has area
zero, so smooth approximation gives the same pushforward measure. The
matching condition $q(X)=\mu$ reduces the integral from $y_0$ to $T$ to
\[
 \int_{y_0}^T e^{-2\pi(q_Z(X)+\mu)v}\,\frac{\dd v}v.
\]
For $X\ne0$ this gives the indicated exponential integral away from the
corresponding divisor. For the zero vector the constant term is $-\log y_0$.
At fixed $\mu$ the identity $2q(X_Z)=q_Z(X)+\mu$ controls the tail of the
lattice sum.

The simple pole of the kernel is locally integrable in
$\tau-\gamma\mathfrak z$. At the cusp the period integral
after subtraction of the logarithmic term converges uniformly
for $y_0$ in a compact subinterval of $(0,\infty)$.
Appendix~\ref{app:unfold} therefore allows us to interchange
the $\tau$ and $x_0$ integrals.

We take the higher elliptic coefficients after this interchange.
Translation of the test density near each pole gives smooth dependence
on $\mathfrak z$. The Fourier series of the combined coefficients therefore
converges locally normally with all derivatives off the output divisor. In
each mode the singularities at $q(X_Z)=0$ cancel against those in the lift
of the matching principal part. Hence only the prescribed cusp data can
contribute singularities to the full lift.
\end{proof}

\section{Unfolding at a rational cusp}\label{sec:generalcusp}
We use the cusp data $z,z',\zeta,K$ and the projection $p$ of
Section~\ref{sec:introcusp}. To prove Theorem~\ref{thm:orbit} we first
describe the fibres of $p$. Subtracting a suitable multiple of $\zeta$
from a vector of $L'_0$ gives a representative perpendicular to $z$, so
$q(\delta)\equiv q(p(\delta))\pmod{\ZZ}$. The kernel of the map is generated
by $z/N_z+L$ and has order $N_z$. As abelian groups we have
$L=K\oplus\ZZ z\oplus\ZZ\zeta$, and each $\lambda\in K'$ lifts to a vector
$\lambda+t z$ with $(\lambda,\zeta)+tN_z\in\ZZ$.

Summation over the fibres intertwines the Weil representations. For $T$ this
follows from the congruence of the norms. For $S$, summing over $b z/N_z$
with $b\bmod N_z$ restricts the finite Fourier transform to $L'_0/L$ and
contributes the factor $N_z=\sqrt{|L'/L|/|K'/K|}$.

In the tube coordinates of Section~\ref{sec:introcusp}, projection
onto the positive plane $Z$ and the line $w=\RR Y$ gives
\begin{equation}\label{eq:projZ}
 (z_Z,z_Z)=\frac1{2q(Y)},\quad
 q((\lambda+t z)_Z)=\frac{(t+(\lambda,X))^2+(\lambda,Y)^2}{4q(Y)},
 \quad q(\lambda_w)=\frac{(\lambda,Y)^2}{4q(Y)}
\end{equation}
for every $\lambda\in K\otimes\RR$. In the region $q(Y)>M$ all components of
\eqref{eq:heegner} that meet the tube come from $z^\perp$. Indeed, if
$\alpha\in L'$ is perpendicular to $Z$, Cauchy's inequality on the negative
definite orthogonal complement gives $q(Y)(\alpha,z)^2\le -q(\alpha)$. For a
contributing vector the right-hand side is at most the maximal pole order at
infinity. The integral pairing on the left must therefore vanish. The
possible equations are therefore $(\lambda,Z)+(\delta,z')\in\ZZ$ with
$p(\delta)=\lambda+K$ and $c_f(\delta,q(\lambda))\ne0$.

\subsection{The horizontal integral as a distribution}
Fix $\delta\in L'/L$ and $\nu\in\ZZ+q(\delta)$. The distribution in
\eqref{eq:rootintegral} acts on $\varphi\in C^\infty_c(0,\infty)$ by
\[
 \pair{c_f(\delta,\nu;v)}{\varphi}_{\rm dist}
  =\FP\int_{\ZZ\backslash\HH} f_\delta(\tau)\e(-\nu\tau)
                         \varphi(v)\dd u\dd v .
\]
The quotient is by translations, and the distribution pairing is bilinear.
If the germ is $\sum_{m\ge1}(1-X_p)^kX_p^{-m}a_{p,m}$, the Laurent
coefficients are
\begin{equation}\label{eq:germtolaurent}
 \beta_{p,r}(\delta,\nu)=\e(-\nu p)
 \sum_{m\ge r}(a_{p,m})_\delta\sum_{j=r}^m
       \binom{m-k}{m-j}(2ih_p)^j
              \frac{(-2\pi i\nu)^{j-r}}{(j-r)!}.
\end{equation}
Multiply the binomial expansion of $(2ih_p)^k(\tau-\bar p)^{m-k}/(\tau-p)^m$
by the exponential.

\begin{lemma}\label{lem:distribution}
On the open half-line we have the distributional identity
\begin{equation}\label{eq:dist}
 c_f(\delta,\nu;v)=c_f(\delta,\nu)+
  2\pi i\sum_{p\bmod\ZZ}\sum_{j=1}^{m_p}
           \frac{(i/2)^{j-1}}{(j-1)!}\,
           \beta_{p,j}(\delta,\nu)\,\partial_v^{j-1}\mathbf1_{v<h_p}.
\end{equation}
In particular, a double pole contributes the point mass
$\pi\beta_{p,2}(\delta,\nu)\delta_{h_p}$ in addition to the step function
determined by the simple residues.
\end{lemma}
\begin{proof}
Suppose first that the line at height $v$ contains no pole. Integrate around
a rectangle of width one whose upper edge lies above all poles. Periodicity
cancels the vertical sides, and the residue theorem gives
\begin{equation}\label{eq:jump}
 c_f(\delta,\nu;v)=c_f(\delta,\nu)
                  +2\pi i\sum_{h_p>v}\beta_{p,1}(\delta,\nu).
\end{equation}
To determine the terms supported at the pole heights, subtract the principal
parts locally on the cylinder using the periodic kernels
\[
 \frac{(-1)^{j-1}}{(j-1)!}\partial_\tau^{j-1}
                      \bigl(\pi\cot(\pi(\tau-p))\bigr).
\]
The kernel has principal part $(\tau-p)^{-j}$. By
\eqref{eq:purepv}, differentiating the cotangent as a
distribution gives the circular principal value of the
displayed kernel. The cotangent itself has horizontal integral
$2\pi i(\mathbf1_{v<h_p}-1/2)$. Under horizontal integration $\partial_\tau$
becomes $-(i/2)\partial_v$. The holomorphic remainder has constant
horizontal integral across the heights under consideration, giving
\eqref{eq:dist}.
\end{proof}

\subsection{The integral attached to a Fourier index}
Fix $d\ge1$, $\lambda\in K'$, $p(\delta)=\lambda+K$ and $\nu=q(\lambda)$.
We first evaluate the incomplete integral in \eqref{eq:Gaussian}.
Differentiation with respect to $h$ and the value at the lower endpoint give
\[
 I_{d,\lambda}(h;Y)=
 \frac12\sum_{\pm}e^{\pm2\pi d|(\lambda,Y)|}
 \erfc\left(d\sqrt{\frac{\pi q(Y)}h}
           \ \pm |(\lambda,Y)|\sqrt{\frac{\pi h}{q(Y)}}\right).
\]
Here $\erfc(s)=2\pi^{-1/2}\int_s^\infty e^{-t^2}\dd t$. Letting $h$ tend
to infinity gives $I_{d,\lambda}(\infty;Y)=e^{-2\pi d|(\lambda,Y)|}$.
Pairing \eqref{eq:dist} with the Gaussian now gives
\eqref{eq:rootintegral}. Moving $\partial_v$ onto the Gaussian accounts
for the sign, and the subtraction of $c_f(\delta,0)$ occurs only for
$\lambda=0$. There are only finitely many poles modulo translations
above any positive height. The estimates in the proof below justify
the passage to both endpoints.

\begin{proof}[Proof of Theorem~\ref{thm:orbit}]
\emph{The two orbits.} Assume first that $q(Y)>2M$. Fix the height $T$ and
the elliptic cutoffs in \eqref{eq:pairing}. Poisson summation in the $z$
direction decomposes the theta kernel into rows indexed by $(c,d)$. Here
$c=(\alpha,z)$ for the original lattice vector $\alpha$, and $d$ is the
Fourier index in the $z$ direction.

For $c=0$ fix a class $\delta$ and let $\lambda\in p(\delta)+K$, with any
choice of representative of $p(\delta)$. The coordinates $t$ in
$\lambda+t z$ run through $(\delta,z')+\ZZ$. By \eqref{eq:projZ}, Poisson
summation on the part of the conjugate theta kernel that depends on $t$
gives
\[
 \sum_{t\in(\delta,z')+\ZZ} e^{-\pi v(t+(\lambda,X))^2/q(Y)}
 =\sqrt{\frac{q(Y)}v}\sum_{d\in\ZZ}e^{-\pi d^2 q(Y)/v}
                         \e\big(d((\lambda,X)+(\delta,z'))\big).
\]
The zero row contributes $\sqrt{q(Y)}\,\Phi^K(w,f_K)$ in the limit. After
integration over a period the power at infinity is $v^{-3/2}$, so the
integral converges even for a root perpendicular to the positive line.

For the remaining rows we use the theta transformation in
\cite[Theorems 2.4 and 2.6, (2.36)--(2.37)]{Br}. After contraction with the
input and inclusion of the power of $v$, the row $(0,d)$ at $g\tau$ equals
the row $(0,d)g$ at $\tau$. Translation gives the identity for $T$. Poisson
summation on $K$ gives it for $S$, since the finite Fourier transform on
$L'/L$ cancels against the transformation of $f$. Since this identity holds
before integration, it remains valid at fixed cutoffs.

We take the representatives $(0,d)$ with $d\ge1$. The two signs give a
factor of two since $f_{-\delta}=f_\delta$. Unfolding the primitive bottom
rows to the translation strip leaves, apart from the phase and the factor
$2\sqrt{q(Y)}$, the integral
\begin{equation}\label{eq:rowstrip}
 \int f_\delta(\tau)\e(-\nu u)
         e^{-\pi d^2 q(Y)/v-2\pi v q_w(\lambda)}
                      \frac{\dd u\dd v}{v^{3/2}},
 \qquad q_w(\lambda)=2q(\lambda_w)-\nu .
\end{equation}
For cutoff $T$ the domain is the strip below $T$ with the other translates
of the cusp neighbourhood and the pole discs excised. Factoring out
$f_\delta(\tau)\e(-\nu\tau)$ leaves the Gaussian in \eqref{eq:Gaussian}
divided by $d\sqrt{q(Y)}$.

\emph{Removing the cutoffs.} On a compact band the sum over
rows converges uniformly with the derivatives required in
Lemma~\ref{lem:circlefp}. In a band $\epsilon\le v\le2\epsilon$
there are $O(1+\epsilon^{-1})$ pole discs by
Appendix~\ref{app:unfold}. On each disc, Taylor subtraction in
$(\tau-p)/h_p$ bounds the principal value by a power of $h_p^{-1}$.
Outside the discs, reduction to $\cF$ bounds $f$ by a
power of $v^{-1}$ times $e^{2\pi M/v}$. The uniform positive definiteness of
$q_w$ on compact sets now bounds the integrand in \eqref{eq:rowstrip} by
polynomial factors times
\begin{equation*}
 \exp\big(-c(d^2/\epsilon+\epsilon\|\lambda\|^2)\big)
\end{equation*}
for some $c>0$ and a fixed Euclidean norm. These bounds are summable even
after differentiation. The excised cusp translates below $1/T$ contain no
pole discs once $T$ is large, so their contribution vanishes in the limit.

Choose $H$ above all pole heights and integrate over a period first. For
$\nu>0$ the estimate $|c_f(\delta,\nu)|\ll e^{2\pi H\nu}$ leaves Gaussian
decay in $\lambda$ because $(\lambda,Y)^2/q(Y)\ge4\nu$. For $-M\le\nu\le0$
and $\lambda\ne0$, the quantity $|(\lambda,Y)|$ grows at least linearly with
$\|\lambda\|$ outside a finite set, uniformly on compact subsets. Indeed,
$q_w(\lambda)=(\lambda,Y)^2/(2q(Y))-\nu$. For the finitely many remaining
vectors with nonzero coefficient the hypothesis keeps the pairing away from
zero. The arithmetic--geometric mean inequality now gives convergence of the
upper integral summed over $d,\lambda\ne0$. This justifies integrating
\eqref{eq:dist} and removing the cutoffs in the nonconstant terms.

For $\lambda=0$ the subtracted coefficient contributes
\[
 2\sum_{p(\delta)=0}c_f(\delta,0)
       \sum_{d\ge1}\e(d(\delta,z'))\frac{\erfc(d\sqrt{\pi q(Y)/T})}{d}
                      -c_f(0,0)\log T .
\]
When $\delta\ne0$, summation by parts followed by pairing opposite classes
gives the logarithms in \eqref{eq:orbit}. For $\delta=0$ we use
\[
 2\sum_{d\ge1}\frac{\erfc(ad)}d
    =-2\log a+\gam-2\log 2+o(1) \qquad (a\downarrow0).
\]
Mellin inversion gives the integrand
$2\Gamma((s+1)/2)\zeta(1+s)a^{-s}/(\sqrt\pi\,s)$. Shifting the line of
integration to $\Rea s=-1/2$ crosses a double pole at zero whose residue is
the displayed main term. This proves the expansion for $q(Y)>2M$.

\emph{Normal convergence for $q(Y)>M$.} To reach the full range of heights
we must estimate the two summands of \eqref{eq:rootintegral} together.
Rescaling at the poles as above gives
\[
 |\beta_{p,j}(\delta,\nu)|\ll
       (1+h_p^{-1}+|\nu|)^C e^{2\pi\nu h_p}
\]
for the polar coefficients. If $\nu\le0$ and $0<v\le h_p$, multiplying the
exponential in this bound by the Gaussian exponential in \eqref{eq:Gaussian}
gives at most
\[
  \exp\big(-\pi d^2 q(Y)/v-2\pi q_w(\lambda)v\big).
\]
A fixed fraction of the term in $d^2/v$ absorbs the powers of $h_p^{-1}$ in
the sum. Combining the rest with $q_w$ gives exponential decay in
$d\|\lambda\|$ for $\lambda\ne0$. Derivatives at the endpoints introduce
only polynomial factors. For $\lambda=0$ the uniform upper bound on the pole
heights gives exponential decay in $d^2$. The estimates for the upper
integral already cover the ordinary coefficients with $\nu\le0$.

Suppose now that $\nu>0$. We have $|(\lambda,Y)|\ge2\sqrt{\nu q(Y)}$ and
$|(\lambda,Y)|\gg\|\lambda\|$ locally uniformly in $Y$. Since $M<q(Y)$, we
may choose $\epsilon>0$ such that
\[
 \nu s+M/s\le 2(1-2\epsilon)\sqrt{\nu q(Y)}
\]
on a fixed small relative interval about $\sqrt{q(Y)/\nu}$. For large $\nu$
we choose a height $s$ in this interval at distance $\gg s^3$ from all pole
heights there. The disc count shows that intervals about these heights of
radius a sufficiently small multiple of $s^3$ cannot cover the whole
interval. Reduction and the Laurent estimates now give
\[
 |c_f(\delta,\nu;s)|\ll(1+\nu)^C e^{2\pi(\nu s+M/s)} .
\]
Use \eqref{eq:jump} to substitute this horizontal coefficient for
$c_f(\delta,\nu)$ in \eqref{eq:rootintegral}. For each $h_p>s$ the simple
residue now multiplies the difference of $I_{d,\lambda}(h_p;Y)$ and the
complete integral, namely $-\int_{h_p}^\infty K_{d,\lambda}(v;Y)\dd v$. The
higher derivatives are unchanged. On this tail the inequality
$2\nu h_p\le(\lambda,Y)^2v/(2q(Y))$ leaves exponential decay in
$d|(\lambda,Y)|$. Both the number of such heights and the corresponding
values of $h_p^{-1}$ are polynomially bounded.

For $h_p\le s$ the exponential from the polar coefficient is at most
$e^{2\pi\nu s}$. Using a small fraction of the Gaussian to absorb the
polynomial factors and the pole count leaves
$e^{-2\pi(1-\epsilon)d|(\lambda,Y)|}$. Our choice of $s$ gives exponential
decay in $d\|\lambda\|$ for these terms and for the new horizontal
coefficient. For bounded positive indices the same estimates apply with any
fixed regular height $s$.

The bounds extend to small complex neighbourhoods of the real parameters if
we decrease the Gaussian constants slightly. In particular they absorb the
extra factor $e^{2\pi d|(\lambda,\Ima X)|}$. The calculation at the upper
end of the strip shows that $\sqrt{q(Y)}\,\Phi^K$ is real analytic off the
stated hyperplanes. By Theorem~\ref{thm:properties}\textup{(ii)} and
\eqref{eq:projZ} the left-hand side is real analytic there as well.
Continuing along each ray from large $q(Y)$ proves \eqref{eq:orbit} in the
full range.
\end{proof}

\subsection{The elliptic factors as Poincar\'e series}\label{sec:joint}
For the meromorphic input \eqref{eq:primary}, the infinite residue sum in
\eqref{eq:rootintegral} has a Poincar\'e expansion. Setting $\nu=q(\lambda)$
and $b=(\ve_\delta+\ve_{-\delta})/2$, we obtain
\begin{equation}\label{eq:joint}
 B^{\rm ell}_{d,\lambda,\delta}(Y)
  =-\ell\sum_{\gamma\in\Gamma_\infty\backslash\overline\Gamma_1}
       \big(q_{\mathfrak z}^{-\nu}
            I_{d,\lambda}(y_0;Y)b\big)
                                     |^*_\kappa\gamma(\mathfrak z).
\end{equation}
For $\nu\ge0$ the accompanying coefficient is
$c_f(\delta,\nu)=\ell\widetilde G_{\nu,b}$. For $\nu<0$ it is
$\sum_{j:m_j=\nu}(b^td_j)\ell g_j$. Thus the resolvent and the parabolic
series determine both contributions to each factor.

To prove the formula, pair \eqref{eq:mov} with the Gaussian in
\eqref{eq:Gaussian}. The indicator at height $\Ima(\gamma\mathfrak z)$
integrates to $I_{d,\lambda}(\Ima(\gamma\mathfrak z);Y)$. Applying
\eqref{eq:jet} gives the endpoint derivatives of \eqref{eq:rootintegral}.
For a moving pole we translate the test density before taking
the pure derivatives in \eqref{eq:purepv}. At a fixed point we
average the local branches over the stabiliser as in
Appendix~\ref{app:unfold}.

At small heights the Gaussian gives a bound for each fixed derivative of the
summand indexed by $\gamma$. The bound is a polynomial in
$|c_\gamma\mathfrak z+d_\gamma|$ times
$e^{-c_1|c_\gamma\mathfrak z+d_\gamma|^2}$ for some $c_1>0$ at fixed
$d,\lambda$. We may therefore differentiate the series for each index. In
the outer sums the ordinary coefficient stays grouped with \eqref{eq:joint},
as in Theorem~\ref{thm:orbit}.

\section{Weyl chambers and the product}\label{sec:generalwalls}
Theorem~\ref{thm:properties}\textup{(iv)} determines the differences of
the Weyl vectors. To obtain the product in a given chamber we still need
one initial vector.

\subsection{The initial Weyl vector}
If $K$ contains no rational isotropic line and $\dim K>1$, we may normalise
the Weyl vectors for meromorphic input as follows. Choose $Y_0\in W_0$ and
take the differential at $Y_0$ of $\sqrt{q(Y)}\,\Phi^K(\RR Y,f_K)/(8\pi)$ as
the linear functional $(\varrho_f(W_0),\,\cdot\,)$. The estimates in the
proof of Theorem~\ref{thm:properties} justify differentiation under
the integral off the walls. Changing the common linear
term in \eqref{eq:linear} leaves the norm in \eqref{eq:generalnorm}
unchanged.

Suppose now that $K$ contains a rational isotropic line. We use the
vectors $z_1,z_1'$ of \eqref{eq:bernvector} and put $h=(Y,z_1)$.
The Bernoulli polynomial is the one in \cite[(3.14)]{Br}. The term
involving the integral of $f_D$ comes from the orthogonal decomposition
$q(Y)/h=(Y,z_1')-h q(z_1')+q(Y_D)/h$.

\begin{proof}[Proof of \eqref{eq:bernvector}]
In the second Poisson summation the projection of $\lambda+t z_1$ onto
$\RR Y$ has norm $q((\lambda+t z_1)_w)=((\lambda,Y)+ht)^2/(4q(Y))$. The zero
row contributes $q(Y)\Phi^D(f_D)/h$. The remaining rows give, as in
\eqref{eq:rowstrip},
\begin{equation}\label{eq:secondrows}
 \begin{aligned}
 &\frac{2q(Y)}h \sum_{d\ge1}\sum_{\lambda\in D'}
 \sum_{p_1(\delta)=\lambda+D}
 \e\left(d\left(\frac{(\lambda,Y)}h+(\delta,z_1')\right)\right)\\
 &\qquad{}\times\int_0^\infty c_{f_K}(\delta,q(\lambda);v)
     e^{-\pi d^2 q(Y)/(h^2v)}\frac{\dd v}{v^2}.
 \end{aligned}
\end{equation}
We interpret the integral distributionally. For $q(Y)>2Mh^2$ the preceding
dyadic estimate controls the lower endpoint. At the upper endpoint only
finitely many elements of $D'$ contribute to the ordinary period. The
integral of the Gaussian against $\dd v/v^2$ equals $h^2/(\pi d^2 q(Y))$.
Pairing opposite signs and using
$\sum_{d\ge1}\cos(2\pi d t)/d^2=\pi^2\mathbb B_2(t)$ gives the Bernoulli
term of \eqref{eq:bernvector} from the ordinary coefficients
$c_{f_K}(\delta,q(\lambda))$.

For the elliptic contribution to \eqref{eq:secondrows} we replace
$c_{f_K}(\delta,q(\lambda);v)$ by
$c_{f_K}(\delta,q(\lambda);v)-c_{f_K}(\delta,q(\lambda))$. This contribution
is real analytic. Each residue contains the factor
$e^{-2\pi|q(\lambda)|h_p}$, and up to powers the incomplete integrals and
their endpoint derivatives contribute $e^{-c d^2/h_p}$. These bounds hold
locally for every $Y$ in the positive cone. For $\lambda=0$ we use the
uniform upper bound on $h_p$.

Subtracting \eqref{eq:bernvector} from the sum of the zero row and the
ordinary periods leaves the real analytic expression
\[
 \frac{q(Y_D)}h\,\Phi^D(f_D)
    +\frac{2\pi}h\sum_{\lambda\in D'}\sum_{p_1(\delta)=\lambda+D}
          c_{f_K}(\delta,q(\lambda))\,(\lambda,Y)^2.
\]
The subtraction of $(\lambda,Y)^2/h^2$ in \eqref{eq:bernvector} makes the
formula linear wherever $\lfloor(\lambda,Y)/h+(\delta,z_1')\rfloor$ is fixed
for each term. The linear expression changes at
$(\lambda+((\delta,z_1')-n)z_1,Y)=0$ for $n\in\ZZ$. These are precisely the
contributing walls perpendicular to $z_1$. For a root defining any other
wall, Cauchy's inequality gives $-q(\alpha)\ge q(Y)(\alpha,z_1)^2/h^2$ after
projecting $z_1$ onto $w^\perp$. Such a wall cannot meet $q(Y)>2Mh^2$.

The jumps agree with \eqref{eq:walljump} because
$\mathbb B_2(n+t)=1/6-|t|+t^2$ for $|t|<1$. Thus the initial vectors are
compatible and \eqref{eq:walljump} extends them to every chamber. For weakly
holomorphic input the residue term vanishes. The displayed expression with
denominator $h$ must then be linear on an open set by
Theorem~\ref{thm:properties}\textup{(iv)}. Its numerator depends only on $Y_D$, so it vanishes
identically.
\end{proof}

\subsection{The product in a Weyl chamber}
For the norm formula we assume $f_\delta(-\bar\tau)=
\overline{f_\delta(\tau)}$ in each component. Equivalently, the Fourier
coefficients at infinity are real. Reflecting the integral in
\eqref{eq:dist} shows that $B_{d,\lambda,\delta}$ is real as well. For
complex coefficients the expansion \eqref{eq:orbit} holds without change. To
obtain the two real norm formulas, decompose $f$ with respect to the
antilinear involution $f(\tau)\mapsto\overline{f(-\bar\tau)}$. The
transformation laws for $T$ and $S$ show that this involution preserves the
type.

\begin{proof}[Proof of Theorem~\ref{thm:generalproduct}]
For $q(\lambda)\ge0$ and $\lambda\ne0$, adding the logarithms in the bracket
gives
\[
 -\sum_{d\ge1}\e\big(d((\lambda,X)+(\delta,z'))\big)
                    B_{d,\lambda,\delta}(Y)/d.
\]
Theorem~\ref{thm:orbit} gives normal convergence in precisely this grouping.
The exponential on the second line of \eqref{eq:generalproduct} includes
both signs. Its exponent is real and independent of the chamber. By the
estimates for nonpositive indices it converges normally across the walls.
For vectors of negative norm, the bounded range of the principal part
ensures that the ordinary factors converge separately off the walls.

Opposite classes and vectors have the same $B_{d,\lambda,\delta}$ and
opposite phases. Multiplying the log modulus by $-4$ recovers
\eqref{eq:orbit} by \eqref{eq:linear} and proves~\eqref{eq:generalnorm}.

The identity $\sigma Z_L=j(\sigma,Z)(\sigma Z)_L$ and
$(Z_L,\overline{Z_L})=4q(Y)$ give
\[
 q(\Ima(\sigma Z))=q(Y)/|j(\sigma,Z)|^2
\]
as in \cite[Lemma 3.20]{Br}. The first law in \eqref{eq:productlaw}
follows from \eqref{eq:generalnorm} and
Theorem~\ref{thm:properties}\textup{(i)}. For $\alpha\in K$ all the
terms involving $(\lambda,Z)$ with $\lambda\in K'$ are unchanged under
$Z\mapsto Z+\alpha$, since $(\lambda,\alpha)\in\ZZ$. Only the Weyl
factor changes, giving the second law.

On crossing a wall, only the factors attached to the finitely many
contributing multiples reverse orientation. Put $t=(\lambda,Z)+(\delta,z')$.
Before taking powers the ratio of the new binomial to the old is
$(1-\e(-t))/(1-\e(t))=-\e(-t)$. The factor $\e(-(\lambda,Z))$ cancels with
the change of Weyl vector in \eqref{eq:walljump}. What remains is a product
of constants $(-\e(-(\delta,z')))^{c_f(\delta,q(\lambda))}$ over the
reversed factors, with the indicated choice of branches. Once these finitely
many factors are removed, the remaining product extends across the wall by
the same normal convergence estimates. For weakly holomorphic input the
elliptic contributions vanish and Theorem~\ref{thm:properties}\textup{(iv)} allows us to take
$\xi^K=0$.
\end{proof}

We can also apply \eqref{eq:generalnorm} separately to the two lifts in
\eqref{eq:reversePhi}. Both $f_{b,\mu}$ and $\xi_\kappa G_{\mu,b}$ are
weakly holomorphic. Reflection and uniqueness in \eqref{eq:riesz} and
\eqref{eq:F} show that their coefficients are real. Each Fourier mode in the
pole variable therefore has an ordinary Borcherds product with its own Weyl
chambers.

For each mode we continue the norm by the corresponding theta integral and
combine it with the incomplete gamma terms of that frequency.
Theorem~\ref{thm:reverse} then justifies summing and applying $\ell$. Only
the combined coefficients need to converge at a common point. Even when $f$
is bounded at the cusp, $f_{b,\mu}$ may have a principal part.

\section{Signature \texorpdfstring{$(2,1)$}{(2,1)}. Products on \texorpdfstring{$X_0(N)$}{X0(N)}}\label{sec:lift}
\subsection{The positive ray and restriction from the split lattice}
Write $z=x+iy$, $q_z=\e(z)$ and $\nu_n=n^2/(4N)$. We use the ternary lattice
$L_N$ whose dual consists of the matrices
\[
 X(a,b,d)=\begin{pmatrix} b/(2N)&-a/N\\d&-b/(2N)\end{pmatrix},
 \qquad q(X)=-N\det X=\frac{b^2}{4N}-ad,\qquad a,b,d\in\ZZ .
\]
The lattice itself is defined by $2N\mid b$, so $X$ has class $b\bmod 2N$.
Conjugation by $\Gamma_0(N)$ fixes these classes \cite[\S2.4]{BO}. For the
isotropic pair $X(-1,0,0)$, $X(0,0,1)$ we have $K=\ZZ e$ with $e=X(0,2N,0)$.
Taking $Z=ze$ gives
\[
 q(Y)=Ny^2,\qquad
 q(X_z)=\frac{|Nd z^2-bz+a|^2}{4Ny^2},\qquad
 \lambda=\frac{n}{2N}e,\quad q(\lambda)=\nu_n,\quad(\lambda,Z)=nz .
\]
Thus a pair $\pm X$ of norm $q(X)<0$ contributes order $c_f(b,q(X))$ at the
root of $Nd z^2-bz+a$ in $\HH$, by \eqref{eq:heegner}. On the quotient
curve, this order is divided by the effective stabiliser order at that
point.

The positive ray $y>0$ has no walls. In \eqref{eq:linear} the zero orbit
reduces to a unary theta integral, and the exponent of $q_z$ is
\begin{equation}\label{eq:weyl}
 \varrho_f(W)=\frac{\sqrt N}{8\pi}\FP(f,\theta_N)_{1/2},
 \qquad
 \theta_N(\tau)=\sum_{n\in\ZZ}q^{\nu_n}\ve_n .
\end{equation}
We read component indices modulo $2N$. The constant term is integrable
against $v^{-3/2}\dd v$, so the change of cusp width in \eqref{eq:widthcoef}
contributes no logarithm to this pairing. For the original series
\eqref{eq:primary}, orthogonality to the unary theta function forces the
exponent to vanish.

Write $n$ for the pair $(\lambda,\delta)=(ne/(2N),n\bmod 2N)$ in
\eqref{eq:Gaussian}--\eqref{eq:rootintegral}. For real input $f$ and
$y>\sqrt{M/N}$ the product is
\begin{equation}\label{eq:product}
\begin{aligned}
 \Psi(z,f)={}&q_z^{\varrho_f(W)}
     \exp\left(-\frac12\sum_{d\ge1}\frac{B^{\rm ell}_{d,0}(y)}d\right)\\
 &{}\times\prod_{n\ge1}\left[
  (1-q_z^n)^{c_f(n,\nu_n)}
  \exp\left(-\sum_{d\ge1}\frac{\e(dnx)}d B^{\rm ell}_{d,n}(y)\right)
 \right].
\end{aligned}
\end{equation}
The norm identity \eqref{eq:generalnorm} becomes
\begin{equation}\label{eq:norm}
 \Phi^{L_N}(z,f)=-4\log\bigl(y^{c_f(0,0)/2}|\Psi(z,f)|\bigr)
             -c_f(0,0)\bigl(\log(4\pi N)-\gam\bigr).
\end{equation}
The binomial exponent in each bracket is
$\ell\widetilde G_{\nu_n,(\ve_n+\ve_{-n})/2}$ for \eqref{eq:primary}. The
same elliptic coefficient gives the exponential factor through
\eqref{eq:joint}. We evaluate the two terms in each bracket together.

For the meromorphic Poincar\'e series $F$ of \eqref{eq:input} we can obtain
the lift of $F\theta_N$ by restriction from $M_2(\ZZ)$ with $q=-\det$. In
the coordinates of Section~\ref{sec:split} the identity is
\begin{equation*}
 \Phi^{M_2(\ZZ)}((Nz,z),F)=\Phi^{L_N}(z,F\theta_N).
\end{equation*}
For an integral matrix $A$ put $a=-A_{12}$, $d=A_{21}$, $b=A_{11}-NA_{22}$
and $t=A_{11}+NA_{22}$. The inverse change of variables is integral
precisely when $t\equiv b\bmod 2N$. On $Z=(Nz,z)$ we have
$-\det A=q(X)-t^2/(4N)$ and $q(A_Z)=q(X_z)$. Thus the contraction of the
theta series gives identical integrands at every cutoff.

For $F=1$ the same restriction and the constant lift \eqref{eq:constantlift}
give
\begin{equation}\label{eq:eta}
 \Psi(z,\theta_N)=\eta(z)\eta(Nz),\qquad
 \varrho_{\theta_N}(W)=\frac{1+N}{24}.
\end{equation}
In fact $c_{\theta_N}(n,\nu_n)=1+\mathbf1_{N\mid n}$ for $n>0$, and the
leading coefficient determines the phase. If we restrict the input to
$\Gamma_0(2)$, the trace of $\theta_2$ is $3\theta_2$. The cusp of width two
contributes $2\log2$ in \eqref{eq:widthlift}, so the lift taken on the
subgroup is $3\Phi^{L_2}(z,\theta_2)+2\log2$.

\subsection{CM poles of orders one, two and three}
We first take a simple pole at $\mathfrak z=i\sqrt2$ and set
\[
 f(\tau)=\mathbb P^{\mathfrak z}_{1/2,-1}(\tau)\theta_N(\mathfrak z)
       =\Tr_{\Gamma_0(N)}^{\Gamma_1}
        \mathbb P^{\mathfrak z}_{1/2,-1,N}(\tau)\theta_N(\mathfrak z).
\]
Contracting $\theta_N$ with a dual cusp form of weight $3/2$ gives an
element of $S_2(\Gamma_1)=0$. The obstruction therefore vanishes, and the
series is meromorphic without negative cusp coefficients. Reflection and
uniqueness give a real input. Since $\varrho_f(W)=0$ and $M=0$, the product
\eqref{eq:product} converges throughout $\HH$. Its binomial exponents are
\[
 c_f(n,\nu_n)=4\pi\sqrt2\,\theta_N(i\sqrt2)\cdot
             G_{\nu_n,(\ve_n+\ve_{-n})/2}(i\sqrt2).
\]
The highest pole on the translation cylinder has height $\sqrt2$ and residue
$2i\sqrt2\,\theta_N(i\sqrt2)$. Its contribution to $B^{\rm ell}_{d,n}(y)$ is
\[
 -4\pi\sqrt2\,(\theta_N)_n(i\sqrt2)
       e^{2\pi\sqrt2\,\nu_n} I_{d,n}(\sqrt2;y).
\]
Every other image has height at most $1/\sqrt2$, so shifting the period to
$v=1$ in \eqref{eq:jump} yields
\[
 c_f(n,\nu_n)=4\pi\sqrt2\,(\theta_N)_n(i\sqrt2)
                  e^{2\pi\sqrt2\,\nu_n}+O(e^{2\pi\nu_n}).
\]
Every component of $\theta_N(i\sqrt2)$ is positive, so the logarithms of the
binomial factors alone give a divergent series at every $z$. In the combined
bracket the leading exponential multiplies the Gaussian tail
$I_{d,n}(\infty;y)-I_{d,n}(\sqrt2;y)$ above the pole. This is the
cancellation used in Theorem~\ref{thm:orbit}.

For $N=1$ we can compare the three possible stabiliser orders using
$j_1=j-744$ and the split product $\Psi(\tau,\mathfrak z)$ evaluated in
\eqref{eq:Widentify} of Section~\ref{sec:split}. Put
$\rho=\e(1/3)=(-1+i\sqrt3)/2$. At the points $\mathfrak z=i\sqrt2,i,\rho$
the respective stabiliser orders are $\omega_{\mathfrak z}=1,2,3$. With
$u_1$ as in \eqref{eq:locW}, define
\begin{equation}\label{eq:CMvector}
 a_j=\frac1{u_1}[\zeta^{\omega_{\mathfrak z}-j}]
       (1-\zeta)^{-1/2}\theta_1(\mathfrak z_\zeta),\qquad
 f=\sum_{j=1}^{\omega_{\mathfrak z}}\mathcal Y_{1/2,-j,1}(\mathfrak z,\tau)a_j .
\end{equation}
For $N=1,2$ the cusp space $S_{3/2,L_N}$ vanishes. Contracting a form in
this space with $\sum_{n\in\ZZ}q^{n^2/(4N)}\e(nw)\ve_n$ gives an even Jacobi
cusp form of weight two and index $N$. Its Taylor coefficients at $w=0$ of
orders $0,2,\ldots,2N$ vanish successively. Otherwise the first nonzero
coefficient among them would be a cusp form on $\Gamma_1$ of weight $2,4$ or
$6$. By the elliptic transformation law and the argument principle a nonzero
section has only $2N$ zeros in a period parallelogram. Hence the Jacobi form
vanishes, and its Fourier coefficients in $w$ recover all components of the
original form.

The principal parts in \eqref{eq:CMvector} coincide with those of
$\theta_1(\tau)/\Psi(\tau,\mathfrak z)$. Indeed, after
$u_1\zeta^{\omega_{\mathfrak z}}$ the next term in \eqref{eq:locW} has order
at least $2\omega_{\mathfrak z}$. The stabiliser conditions thus hold. The
difference of the two forms is holomorphic and hence a multiple of
$\theta_1$ by \cite[Lemma 4.1]{BS}. Comparing constant terms gives
\begin{equation}\label{eq:CMcoefs}
 \begin{aligned}
 f(\tau)&=\theta_1(\tau)\left(c_f(0,0)+\frac1{\Psi(\tau,\mathfrak z)}\right),\\
 c_f(0,0)&=\frac{4\pi y_0}{\omega_{\mathfrak z}}
 \sum_{j=1}^{\omega_{\mathfrak z}}
 a_j^t[\zeta^{j-1}](1-\zeta)^{-3/2}G_{0,\ve_0}(\mathfrak z_\zeta).
 \end{aligned}
\end{equation}
The second equality follows from \eqref{eq:jetdual}. In the notation of
\cite[Lemma 9.4]{Borcherds} we have $G_{0,\ve_0}=-12\widehat{\mathcal H}$,
where
\begin{align*}
 \widehat{\mathcal H}(\tau)
  &=-\tfrac1{12}\ve_0+\sum_{D>0}H(D)q^{D/4}\ve_{D\bmod 2}
      +\frac{\ve_0}{4\pi\sqrt v}\\
  &\quad+\frac1{4\sqrt\pi}\sum_{m\ge1}
       m\,\Gamma(-1/2,\pi m^2v)q^{-m^2/4}\ve_{m\bmod 2}.
\end{align*}
For the Hurwitz class numbers $H(D)$ we use $H(3)=1/3$ and $H(4)=1/2$. We
set $H(D)=0$ unless $D\equiv0,3\bmod4$. The shadow of
$-12\widehat{\mathcal H}$ is $3\theta_1/(2\pi)$, and $\|\theta_1\|^2=2\pi/3$
by \eqref{eq:weyl} and \eqref{eq:eta}. The characterisation in
\eqref{eq:riesz} therefore identifies the form. For $n=1,2,3$,
multiplication of the series in \eqref{eq:CMcoefs} gives the binomial
exponents
\[
 2c_f(0,0),\qquad 1+2c_f(0,0),\qquad
 2j_1(\mathfrak z)+2c_f(0,0),
\]
respectively. The last exponent is $1968+2c_f(0,0)$ at $i$ and
$-1488+2c_f(0,0)$ at $\rho$.

For the double pole at $i$, the two coefficient vectors are
\[
 a_2=\frac{\theta_1(i)}{-2j''(i)},\qquad
 a_1=\frac{\theta_1(i)/2+2i\theta_1'(i)}{-2j''(i)} .
\]
For the highest image, \eqref{eq:germtolaurent} gives
\[
 \begin{aligned}
 \beta_{i,2}(n,\nu_n)&=-4e^{2\pi\nu_n}(a_2)_n,\\
 \beta_{i,1}(n,\nu_n)&=2ie^{2\pi\nu_n}
       \left((a_1)_n+\left(\frac32+4\pi\nu_n\right)(a_2)_n\right).
 \end{aligned}
\]
This image contributes to $B^{\rm ell}_{d,n}(y)$ the expression
\[
 2\pi i\beta_{i,1}(n,\nu_n) I_{d,n}(1;y)+\pi\beta_{i,2}(n,\nu_n)K_{d,n}(1;y).
\]
The second summand comes from the point mass at height one in
\eqref{eq:dist}. At the triple pole $\rho$ the same Laurent expansion gives
$\beta_{\rho,3}(n,\nu_n)=(i\sqrt3)^3\e(-\nu_n\rho)(a_3)_n$ for the highest
image. In addition to the first two contributions at height $\sqrt3/2$ we
obtain
\[
 -\frac{\pi i}{4}\beta_{\rho,3}(n,\nu_n)
     \left(\frac{4\pi d^2 y^2}{3}-\pi n^2-\sqrt3\right)
                     K_{d,n}(\sqrt3/2;y).
\]
This term comes from differentiating the Gaussian once. In both cases the
dual slash operator in \eqref{eq:joint} supplies the other images, and
\eqref{eq:jet} already accounts for the stabiliser.

\subsection{When the elliptic factors are necessary}
The square indices in \eqref{eq:product} detect every interior pole of the
traced input, even when several poles share a height. On the translation
cylinder put
\[
 R_{h,j}(n)=\sum_{p:\,h_p=h}\beta_{p,j}(n,\nu_n)
\]
with missing coefficients understood to be zero.

\begin{proposition}\label{prop:squares}
If $f$ has an interior pole, the heights for which $R_{h,1}(n)\ne0$ for at
least one $n>0$ have a maximum $H_*$. Moreover,
\begin{equation}\label{eq:growth}
 \limsup_{n\to\infty}\frac{\log\max(1,|c_f(n,\nu_n)|)}{n^2}
            =\frac{\pi H_*}{2N}.
\end{equation}
Consequently the logarithmic series of the ordinary product has radius of
convergence zero, and the Laplacian of the lift is nonconstant near
infinity. If there are no interior poles, the ordinary product converges for
$y>\sqrt{M/N}$ and the Laplacian of the lift is $-2c_f(0,0)$ there.
\end{proposition}
\begin{proof}
Fix a height $h$ and a residue class $0\le r<2N$. Write $n=r+2Nk$, so that
$\nu_n=r^2/(4N)+rk+Nk^2$. Group the real parts $u_p$ modulo $\QQ$ and choose
a representative $\alpha$ of each class. Split $k$ into arithmetic
progressions modulo a common denominator for the rational differences
$u_p-\alpha$. On each progression we have
\begin{equation}\label{eq:polys}
 e^{-2\pi\nu_n h}R_{h,1}(n)=
 \sum_{\alpha}\e(-\nu_n\alpha)
    \sum_{\substack{h_p=h\\u_p\in\alpha+\QQ}}\e(-\nu_n(u_p-\alpha))
              \sum_{j=1}^{m_p}
              \frac{(-2\pi i\nu_n)^{j-1}}{(j-1)!}
              [(\tau-p)^{-j}]f_r(\tau).
\end{equation}
For fixed $\alpha$ the inner phases are constant on the progression. Thus
the coefficient of $\e(-\nu_n\alpha)$ is a polynomial in $\nu_n$. Suppose
the largest degree among the nonzero polynomials is $d$. Divide by $\nu_n^d$
and average the squared absolute value. The limit is the sum of the squared
moduli of the leading coefficients of degree $d$. The phase in every cross
term has irrational quadratic coefficient, so its mean vanishes by Weyl's
theorem. One can also apply van der Corput differencing once and sum the
resulting geometric progression.

It follows that $e^{-2\pi\nu_n h}|R_{h,1}(n)|$ is bounded below by a
positive constant on a subsequence unless all the polynomials vanish. In the
latter case the sums $R_{h,j}(n)$ vanish for every order as well. Suppose
that all the residue sums vanish. By \eqref{eq:polys}, at each height and
for every residue class $r$, Laurent order $j$ and class of real parts
modulo $\QQ$ we have
\begin{equation}\label{eq:classvanish}
  \sum_{p\ \text{in the class}}\e(-\nu_{r+2Nk}u_p)
       [(\tau-p)^{-j}]f_r(\tau)=0
                  \quad\text{for every }k\in\ZZ.
\end{equation}

\emph{A non-CM pole.} Suppose first that $\mathfrak z$ is a non-CM pole.
Within its $\SL(\QQ)$-orbit the poles form finitely many $\Gamma_1$-orbits,
say $\Gamma_1 g_i \mathfrak z$ with $g_i\in\SL(\QQ)$. The stabiliser of
$\mathfrak z$ in $\SL(\QQ)$ is $\{\pm I\}$, since a nonscalar stabiliser
would give a rational quadratic equation for $\mathfrak z$.

The row lattices $\ZZ^2g_i$ are distinct and have covolume one. Choose a row
$(s,b)\in\ZZ^2g_i$ with smallest positive first coordinate among all these
lattices. The row is primitive. Every lattice in the collection containing
it projects onto $s\ZZ$ in the first coordinate and hence has basis
$(s,b),(0,1/s)$. Thus only one lattice contains the chosen row.

Choose $\gamma\in \Gamma_1$ so that $\gamma g_i$ has bottom row $(s,b)$ and
reduce $p=\gamma g_i\mathfrak z$ modulo translations. If $p+t$ is a pole for
$t\in\QQ$, then
$\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)\gamma g_i
=\pm\gamma' g_j$ for some $\gamma'\in \Gamma_1$. Comparing bottom rows
forces $j=i$, and hence $t\in\ZZ$. The rational class of $p$ in
\eqref{eq:classvanish} is therefore a singleton, contradicting the existence
of a nonzero principal part there.

\emph{CM poles.} Among the CM poles choose one of maximal absolute primitive
discriminant $D>0$. In its $\Gamma_1$-orbit we may choose a root
$p=(-B+i\sqrt D)/(2A)$ of a primitive positive form $[A,B,C]$ with
$(A,2ND)=1$. Indeed, for each prime dividing $2ND$ at least one of
$(1,0),(0,1),(1,1)$ gives a nonzero value modulo that prime, by primitivity.
Combine these choices by the Chinese remainder theorem. To obtain a
primitive integral lift, fix a nonzero first coordinate and choose the
second to avoid the remaining prime factors of the first. Completing this
vector to a unimodular change of variables gives the desired representative.

Every pole in the same horizontal rational class is CM, since its real part
and the square of its imaginary part are rational. Equality of heights gives
$A'/A=\sqrt{D'/D}$. The denominator in lowest terms divides $A$ and its
square divides $D$. Coprimality therefore makes the ratio integral. By
maximality of $D$ we have $A'=A$ and $D'=D$. The possible middle
coefficients $B$ are distinct modulo $2A$, have the same parity and satisfy
$B^2\equiv-D\pmod{4A}$.

Subtract the common parity from each $B$ and divide by two to obtain $b$.
Removing a common phase and a nonzero scalar from each column, we reduce the
functions of $k$ in \eqref{eq:classvanish} to
\[
           k\longmapsto \e\left(\frac{b(Nk^2+rk)}{A}\right).
\]
These functions are linearly independent for the indicated values of $b$. At
each prime power $l^a\Vert A$ the possible values of $B\bmod l^a$ are at
most two opposite roots, whose difference is a unit. If both occur, the
ratio of the two local functions is nonconstant. It suffices to compare the
values of $Nk^2+rk$ modulo $l$, since $l$ is odd and $l\nmid N$. By the
Chinese remainder theorem the columns form a subset of the tensor products
of these local functions, with each local phase multiplied by a fixed unit.
For $A=1$ there is just one column. Thus every negative Laurent coefficient
in the class vanishes, again a contradiction.

Local finiteness of the pole heights now gives the maximum $H_*$. Choose
$v_0<H_*$ so close to it that $[v_0,H_*)$ contains no pole height. By
\eqref{eq:jump},
\[
 c_f(n,\nu_n)=-2\pi i R_{H_*,1}(n)+O_{v_0}(e^{2\pi\nu_n v_0}).
\]
The polynomial upper bound and the subsequence found above prove
\eqref{eq:growth}. Along that subsequence the logarithmic terms of the
ordinary product fail to tend to zero for any $z$. Collecting powers of
$q_z$ cannot produce a positive radius of convergence, since M\"obius
inversion would transfer any exponential bound on the logarithmic
coefficients to $c_f(n,\nu_n)$.

It remains to compute the Laplacian. Apply the weight-zero operator $\cL_0$
in the variable $z$. The Gaussian in \eqref{eq:Gaussian} satisfies
\begin{equation*}
 -y^2\left(\partial_y^2-(2\pi dn)^2\right)K_{d,n}(v;y)
       =-4\pi Nd^2y^2\partial_v K_{d,n}(v;y).
\end{equation*}
Hence for $m\ge1$ the coefficient of $\e(mx)$ in $\cL_0\Phi^{L_N}(z,f)$ is
\begin{equation}\label{eq:harmonic}
 -16\pi^2 i N y^2
 \sum_{d\mid m} d\sum_{h}\sum_{j\ge1}
    \frac{(-i/2)^{j-1}}{(j-1)!}R_{h,j}(m/d)
                  \partial_h^{j-1}K_{d,m/d}(h;y).
\end{equation}
Here $h$ runs over the distinct pole heights in the translation strip, and
for each fixed $m$ this rearranged series converges absolutely.

Choose $m$ for which $R_{H_*,1}(m)\ne0$. All terms from greater heights
vanish by \eqref{eq:polys}. In \eqref{eq:harmonic} the unique term of
slowest exponential decay comes from $d=1,h=H_*$. It equals
$y^3\exp(-\pi Ny^2/H_*)$ times a nonzero polynomial in $y^2$. On dividing by
$K_{1,m}(H_*;y)$, the $(j-1)$st height derivative gives a polynomial of
degree $j-1$ with leading coefficient $(\pi N/H_*^2)^{j-1}$. Local
finiteness and the Gaussian bound at small heights give strictly faster
decay for the remaining terms. The Fourier coefficient therefore cannot
vanish identically near infinity.

In particular the lift cannot be a constant multiple of the logarithm of the
Petersson norm of a meromorphic modular form of fixed weight. Such a
logarithm has constant Laplacian off the divisor. In the absence of interior
poles the elliptic contributions in \eqref{eq:product} vanish, and
\eqref{eq:norm} gives the asserted constant.
\end{proof}

\subsection{Parabolic coefficients and prescribed CM zeros}
We apply \eqref{eq:radialeval} to the parabolic sum $F_{\mathfrak c}$ in
\eqref{eq:pure}. Let $C(s)$ be its outgoing coefficient as in
Theorem~\ref{thm:ellipticlift}, and write $m_{\mathfrak c}(P)$ for the sum
of the prescribed multiplicities over the pairs $\pm X$ at $P$. Here
$\Gamma=\Gamma_0(N)$ acts on the target. Denote by $R^{\Gamma,(0)}_t$ the
weight-zero resolvent of \eqref{eq:fay}.

For $k=1/2$ the argument in \eqref{eq:radialeval} is
$u_X=\operatorname{sech}^2 d(z,P)$, where $d$ is hyperbolic distance. The
quadratic transformation of the hypergeometric function identifies the
right-hand side with $4\pi R^{\HH,(0)}_t(z,P)$ for $t=2s-1/2$. The
substitution
\[
 u_X=\left(\frac{1-|X_P(z)|^2}{1+|X_P(z)|^2}\right)^2
\]
gives the radial equation of \eqref{eq:radial} with $k=m=0$ and spectral
parameter $t$. The duplication formula gives the leading coefficient
$\Gamma(t)^2/\Gamma(2t)$ of $(1-|X_P(z)|^2)^t$. The two signs give a factor
of two. To pass from the sum over the group to the orbit sum we divide by
$\omega_{P,N}$. Applying \eqref{eq:ellipticlift} and the residue formula
\eqref{eq:reskernel} with $t-1=2(s-s_0)$ gives
\begin{align}
 \Phi^{L_N}(z,F_{\mathfrak c})&=
 8\pi\sum_{P\bmod\Gamma}\frac{m_{\mathfrak c}(P)}{\omega_{P,N}}
      \CT_{t=1}R^{\Gamma,(0)}_t(z,P)
                      -C'(s_0),\label{eq:liftgreen}\\
 C(s_0)&=\frac{12}{[\Gamma_1:\Gamma]}
       \sum_{P\bmod\Gamma}\frac{m_{\mathfrak c}(P)}{\omega_{P,N}}.
                                                   \label{eq:mass}
\end{align}
We can remove the common spectral pole by subtracting the level-one term
$[\Gamma_1:\Gamma]^{-1}R^{\Gamma_1,(0)}_t$ from each resolvent in
\eqref{eq:liftgreen}. Since the residues are the reciprocals of the
corresponding areas, the difference is regular at one. Its Fourier
coefficients are the differences of the expressions in
\eqref{eq:allheights}.

For weakly holomorphic $F_{\mathfrak c}$, the positive Fourier coefficients
of \eqref{eq:liftgreen} follow from \eqref{eq:fayfourier}. Comparing them
with the logarithm of \eqref{eq:product} gives
\begin{equation}\label{eq:curveTrace}
 \sum_{d\mid n} d\,c_{F_{\mathfrak c}}(d,\nu_d)
    =\sum_{P\bmod\Gamma}\frac{m_{\mathfrak c}(P)}{\omega_{P,N}}
             J_n^\Gamma(P),\qquad
 J_n^\Gamma=4\pi n B^{\Gamma,(0)}_{-n,1}(\cdot,1).
\end{equation}
Both coefficients have a common factor $2/n$, which cancels. The constant
subtracted in \eqref{eq:liftgreen} affects only the mean.

On $X_0(2)$ we can now prescribe the divisor of the parabolic factor. Take
$N=2$ and put $P=\mathcal Y_{1/2,-1,1}(i\sqrt2,\tau)\ve_0$. For
$m_8,m_7,m_4\in\ZZ$ and $b\in\RR$ set
\[
 f=P+g,\qquad
 g=m_8F^{L_2}_{\ve_0,-1}
  +m_7F^{L_2}_{\ve_1+\ve_3,-7/8}
  +m_4F^{L_2}_{\ve_2,-1/2}+b\theta_2 .
\]
The vanishing of the cusp space proved above makes $P$ meromorphic and $g$
weakly holomorphic. Orthogonality and \eqref{eq:eta} give
$\varrho_f(W)=b/8$. Solving $2dz^2-b'z+a=0$ for the three negative indices
gives the following orders of the product attached to $g$.
\[
\begin{array}{cclcc}
\toprule
 b'^2-8ad & b'\bmod4 & z & \text{Order on }\HH
                  & \text{Order on }X_0(2)\\
\midrule
 -8&0&i/\sqrt2&m_8&m_8\\
 -7&1,3&(\pm1+i\sqrt7)/4&m_7\ \text{each}&m_7\ \text{each}\\
 -4&2&(1+i)/2&m_4&m_4/2\\
\bottomrule
\end{array}
\]
The final column takes the stabiliser into account. To see that the list is
complete, consider the reduced forms $[1,0,2]$, $[1,1,2]$ and $[1,0,1]$ of
the respective discriminants. A substitution gives an even leading
coefficient precisely when its first column spans an isotropic line modulo
two. The three forms have one, two and one such lines, respectively. In
discriminant $-7$ the two classes have different middle coefficients modulo
four. These account for all zeros and poles in $\HH$.

Write $\psi=\psi_1(z)=J_1^\Gamma(z)-16$. The evaluations in
Section~\ref{sec:coords} give $\psi=64$ at $i/\sqrt2$ and
$\psi+4096/\psi=-47$ at both points of discriminant $-7$. The Fricke
involution $W_2z=-1/(2z)$ sends $(1+i)/2$ to $(1+i)/2-1$. At this second
fixed point \eqref{eq:coordinates} gives $\psi=-64$. Thus $\psi-64$ vanishes
simply at $i/\sqrt2$, and $\psi+64$ has a double zero in $\HH$ at $(1+i)/2$.

Substituting the last column of the table in \eqref{eq:mass} gives
$c_g(0,0)=b+4m_8+8m_7+2m_4$. The product is
\begin{equation}\label{eq:onepole}
\begin{aligned}
 \Psi(z,f)={}&\Psi(z,P)\big(\eta(z)\eta(2z)\big)^{c_g(0,0)}\\
 &{}\times
 \frac{(\psi-64)^{m_8}(\psi^2+47\psi+4096)^{m_7}
                       (\psi+64)^{m_4/2}}
      {\psi^{m_8/2+m_7+m_4/4}} .
\end{aligned}
\end{equation}
We choose the branches with leading coefficient one. To prove the identity,
use \eqref{eq:product} to separate the contributions of $P$ and $g$. The
first factor never vanishes because $P$ has no negative cusp coefficients.
For $g$ we have an ordinary Borcherds product of weight $c_g(0,0)$ by
\cite[Theorem 13.3]{Borcherds}. Its Petersson norm is Fricke invariant,
since conjugation sends $X(a,b',d)$ to $X(d,-b',a)$ and $g_{-r}=g_r$.

The right-hand side of \eqref{eq:onepole} with $\Psi(z,P)$ removed has the
same weight and interior orders. Its leading power is
$q_z^{c_g(0,0)/8-m_8/2-m_7-m_4/4}=q_z^{b/8}$. By \eqref{eq:coordinates} its
norm is also Fricke invariant. The logarithm of the absolute value of the
quotient is therefore harmonic on the compact curve. Comparing the leading
coefficients gives equality.

For instance, set $m_7=1$ and $m_8=m_4=b=0$. At the two ordinary points of
discriminant $-7$ the first trace in \eqref{eq:curveTrace} is
$-47+2\cdot16=-15$, since $J_1^\Gamma=\psi_1+16$. The parabolic product
therefore starts with $(1-q_z)^{-15}$, and the complete product is
\[
 \Psi(z,P)\big(\eta(z)\eta(2z)\big)^8
                    \left(\psi+\frac{4096}{\psi}+47\right).
\]
For $m_8=m_7=1$, $m_4=2$ and $b=-16$ the weakly holomorphic summand equals
$j_1\theta_2$. The principal parts and constant terms agree, and
$M_{1/2,L_2}=\CC\theta_2$ by \cite[Lemma 4.1]{BS}. In this case the weight
is zero and the Weyl factor is $q_z^{-2}$. Combining the factors in
\eqref{eq:onepole} gives
\[
 \Psi(z,P+j_1\theta_2)=\Psi(z,P)
   \left(\psi-\frac{4096}{\psi}\right)\left(\psi+\frac{4096}{\psi}+47\right).
\]

\subsection{Cusp phases and the cusp \texorpdfstring{$1/2$ of $X_0(4)$}{1/2 of X0(4)}}
At a cusp $p/s$ with $s\mid N$ and $(p,s)=1$, write
\[
 \sigma=\mat{p}{q'}{s}{t}\in\Gamma_1,\qquad
 g=\gcd(s,N/s),\quad h=N/(sg),\quad
 z=\sigma(hZ),\quad Z=X+iY .
\]
The cusp has width $h$. In the coordinates
\[
 \sigma^{-1}X(a,b,d)\sigma
    =\begin{pmatrix} B/(2N)&-A/N\\ C/N&-B/(2N)\end{pmatrix}
\]
a vector belongs to $L_N'$ precisely when $A,B,C\in\ZZ$ and
$N\mid Ct^2+Bst+As^2$. In particular, $s\mid C$. On the isotropic line
$B=C=0$ a primitive vector of $L_N$ is $(-gh,0,0)$, of divisibility $g$. On
its orthogonal complement $C=0$ the congruence forces $B=gn$ and gives
\begin{equation}\label{eq:indices}
 sA+gnt\equiv0\bmod gh,\qquad
 b\equiv(pt+q's)gn+2psA\bmod 2N.
\end{equation}
There are $g$ choices for $A\bmod gh$. The null vector $(hNZ^2/g,2NZ/g,s)$
pairs with $(A,gn,0)$ to give $nZ-A/(gh)$. The quotient lattice therefore
has a generator of norm $N/g^2$, and \eqref{eq:linear} gives the Weyl
exponent
\[
 \frac{\sqrt N}{8\pi g}\FP(f_K,\theta_{N/g^2})_{1/2}.
\]
Each solution of \eqref{eq:indices} supplies a factor
$(1-\e(nZ-A/(gh)))^{c_f(b,\nu_{gn})}$ in \eqref{eq:generalproduct}. The
elliptic contribution uses the same phase, with index $gn$ and height $Y/g$
in the Gaussian of \eqref{eq:product}. After scaling the norm in weight
$c_f(0,0)$, the leading modulus is
\[
 g^{-c_f(0,0)/2}\!
 \prod_{\substack{A\bmod gh,\ A\ne0\\sA\equiv0\bmod gh}}
    |1-\e(-A/(gh))|^{c_f(2psA,0)/2}.
\]
The quadratic form in \eqref{eq:generalnorm} now has value $NY^2/g^2$. The
nontrivial phases at $n=0$ give the finite product in
\eqref{eq:generalproduct}.

For $N=4$ choose $\sigma=\mat1021$. Then $g=2$, $h=1$ and the two solutions
are $(A,b)=(0,2n),(1,2n+4)$ modulo $(2,8)$. For $f=\theta_4$ the two classes
give $f_K=\theta_1$, so the order is $1/12$. In the unary theta sum the term
$2n$ has phase one and the term $-2n$ has phase $(-1)^n$. With $Q=\e(Z)$
this gives
\[
 \frac{\eta(\sigma Z)\eta(4\sigma Z)}{2Z+1}
   =\frac{e^{-5\pi i/24}}{\sqrt2}\,Q^{1/12}
        \prod_{n\ge1}(1-Q^n)(1-(-1)^n Q^n).
\]
To determine the phase, write $\sigma=S T^{-2} S^{-1}$ and
$4\sigma Z=2-1/(Z+1/2)$. The transformation laws of $\eta$ reduce the
left-hand side to $e^{-\pi i/4}\eta(Z)\eta(Z+1/2)/\sqrt2$. The half
translation contributes the further phase $e^{\pi i/24}$. One can also
deduce the inversion formula for $\eta$ from the invariant norm of the
constant lift by fixing the phase at $i$.

For the meromorphic series $F=\mathcal Y_{0,-3,1}(\rho,\cdot)$ of
\eqref{eq:CMoriginal}, the two parameters in \eqref{eq:CPW} are $-Q,Q$.
Since their heights agree, the diagonal root contributes $1-(-1)=2$. Hence
\[
 \frac1{j(4\sigma Z)}-\frac1{j(\sigma Z)}
 =-\frac{\Psi(Z+1/2,Z)}
         {\Psi(Z+1/2,\rho)\Psi(Z,\rho)}
 =-2Q-713304Q^3+O(Q^5).
\]
The even powers cancel under the half translation. The coefficient of $Q^3$
equals $-2c_F(3)/c_F(1)$ by \eqref{eq:acoeff}. Indeed,
$j_3=j_1^3-3c_{j_1}(1)j_1-3c_{j_1}(2)$ gives
$c_F(3)/c_F(1)=j_1(\rho)^2-c_{j_1}(1)=356652$.

\section{Signature \texorpdfstring{$(2,2)$}{(2,2)}. Differences of values on \texorpdfstring{$X(1)$}{X(1)}}\label{sec:split}

\subsection{The determinant expansion and its Weyl factors}
Write $Z=(\tau_1,\tau_2)$, $y_j=\Ima\tau_j$ and $q_j=\e(\tau_j)$. For the
even unimodular lattice $L=M_2(\ZZ)$ with $q=-\det$ choose the basis
\[
 z=\mat0100,\quad z'=\mat0010,\quad e_1=\mat000{-1},\quad
 e_2=\mat1000,\qquad K=\ZZ e_1+\ZZ e_2 .
\]
In tube coordinates $Z=\tau_1e_2+\tau_2e_1$ we have $q(Y)=y_1y_2$. The null
vector is $\mat{\tau_1}{-\tau_1\tau_2}1{-\tau_2}$. Hence for
$\lambda=\mat{a}{b}{c}{d}$ we obtain
\[
 q(\lambda_Z)=\frac{|a\tau_2+b-\tau_1(c\tau_2+d)|^2}{4y_1y_2}.
\]
A matrix of determinant one therefore defines a translate of the diagonal.

Take $m=m_0\omega_{\mathfrak z}$ with $m_0$ a positive integer. Since
$S_2(\Gamma_1)=0$, Definition~\ref{def:meromorphic} with $a=1$ gives the
series of \cite[(5.9), Lemma 5.5]{BK}. Orthogonality to the constants fixes
its additive constant by the condition
\begin{equation}\label{eq:input}
 F(\tau)=\mathcal Y_{0,-m,1}(\mathfrak z,\tau),\qquad
 \FP\int_{\cF}F(\tau)\dd\mu(\tau)=0 .
\end{equation}
This series has principal part $X_{\mathfrak z}^{-m}$ and a pole on $X(1)$
of order $m_0$. Above all translates of the pole write
$F(\tau)=\sum_{n\ge0}c_F(n)q^n$. By \eqref{eq:fayjet} we have
$F(\tau)=4\pi m_0[\zeta^m]R(\tau,\mathfrak z_\zeta)$, where
$R=\CT_{s=1}R_s$. Put
\[
 E_0=\CT_{s=1}B_{0,1}(\cdot,s),\qquad
 J_n=4\pi n B_{-n,1}(\cdot,1)=\tfrac12 F^L_{0,-n}(\cdot,1).
\]
For $4\pi n B_{-n,1}(\cdot,s)$ we compute the outgoing constant term of
Theorem~\ref{thm:ellipticlift} from \eqref{eq:kloos}. Its coefficient is
\begin{equation}\label{eq:scattering}
 C(s)=\frac{4\pi^{s+1}n^s\sigma_{1-2s}(n)}
      {(2s-1)\Gamma(s)\zeta(2s)},\qquad C(1)=24\sigma_1(n).
\end{equation}
Here $\sigma_a(n)=\sum_{d\mid n}d^a$ and
$\sum_{c>0}c^{-2s}\sum_{d\bmod c}^{*}\e(nd/c)
=\sigma_{1-2s}(n)/\zeta(2s)$. At $s=1$ we obtain the parabolic expansions
\begin{align}
 j_n(\tau)&=J_n(\tau)-24\sigma_1(n)
       =q^{-n}+\sum_{r>0}c_{j_n}(r)q^r,\notag\\
 E_0(\tau)&=v-\frac3\pi\log v+
             \frac6\pi\left(\gam-1-\log2-\frac{\zeta'(2)}{\zeta(2)}\right)
             \notag\\
          &\qquad+\frac{12}{\pi}\Rea\sum_{n>0}\sigma_{-1}(n)q^n .
                                                      \label{eq:eG}
\end{align}
The constant in \eqref{eq:eG} is
$\CT_{s=1}\bigl(\sqrt\pi\,\Gamma(s-1/2)\zeta(2s-1)/
((2s-1)\Gamma(s)\zeta(2s))\bigr)$. The factor
$(2s-1)^{-1}$ accounts for the term $-6/\pi$. At this parameter the incident
solution of positive frequency is $\sinh(2\pi n v)/(2\pi n)$. Substitution
into \eqref{eq:jetfourier} gives
\begin{equation}\label{eq:acoeff}
 c_F(0)=4\pi m_0[\zeta^m]E_0(\mathfrak z_\zeta),\qquad
 c_F(n)=\frac{m_0}{n}[\zeta^m]j_n(\mathfrak z_\zeta)
 \quad(n>0).
\end{equation}

We now group the terms in \eqref{eq:reversePhi} by determinant. For
$\mu=-n<0$ we have $f_{1,-n}=J_n$. The constant function spans
$M_0(\Gamma_1)=\CC$ and has squared norm $\pi/3$. Thus $\xi_2 G_{0,1}=3/\pi$
and $\xi_2 G_{\mu,1}=0$ for $\mu>0$. By \eqref{eq:generalnorm} we have
$\Phi^L(Z,J_n)=24\sigma_1(n)\Phi^L(Z,1)-4\log|\Psi(Z,j_n)|$.

To collect the multiples of the constant lift, use \eqref{eq:eG} and
\eqref{eq:acoeff}. Since
$\ell(q_{\mathfrak z}^n)=-(m_0/n)[\zeta^m]\e(n\mathfrak z_\zeta)$, we obtain
\begin{equation}\label{eq:scalarzero}
 c_F(0)=4\pi m_0y_0-\frac{12}{\omega_{\mathfrak z}}
           -24\sum_{n\ge1}\sigma_1(n)\ell(q_{\mathfrak z}^n).
\end{equation}
Using $\ell(1/y_0)=4\pi/\omega_{\mathfrak z}$ in \eqref{eq:reversePhi} and
\eqref{eq:matrixlift} now gives the determinant expansion
\begin{equation}\label{eq:out}
\begin{aligned}
 &\exp\left(\frac{(c_F(0)-4\pi m_0y_0)\Phi^L(Z,1)
                               -\Phi^L(Z,F)}{4}\right)\\
 &\quad=\exp\bigg(\frac14\ell\bigg\{\log y_0-
       \sum_{\substack{0\ne\lambda\in L\\\det\lambda\le0}}
         q_{\mathfrak z}^{\det\lambda}\Gamma(0,4\pi y_0q(\lambda_Z))
                      \bigg\}\bigg)\\
 &\qquad{}\times\prod_{n\ge1}\bigg[
   |\Psi(Z,j_n)|^{-\ell(q_{\mathfrak z}^n)}
   \exp\bigg(-\frac14\ell\bigg\{q_{\mathfrak z}^n
      \sum_{\det\lambda=n}\Gamma(0,4\pi y_0 q(\lambda_Z))
             \bigg\}\bigg)\bigg].
\end{aligned}
\end{equation}
Here $\ell$ acts on $y_0$ as well, and powers of a positive base use the
real logarithm. Theorem~\ref{thm:reverse} gives normal convergence after the
logarithms within each bracket are combined.

For the constant input, \eqref{eq:bernvector} gives $\varrho_1=(e_1+e_2)/24$
from the mean $\pi/3$ and the value $\mathbb B_2(0)=1/6$. The isotropic
roots then give
\begin{equation}\label{eq:constantlift}
 \Phi^L(Z,1)=-4\log\big((y_1y_2)^{1/4}
           |\eta(\tau_1)\eta(\tau_2)|\big)-\log(4\pi)+\gam ,
 \qquad \eta(\tau)=q^{1/24}\prod_{r\ge1}(1-q^r).
\end{equation}
At an ordinary point of the diagonal the two matrices $\pm I$ contribute
logarithms that cancel the singularity of $4\log|\Psi(Z,j_1)|$. At a point
with stabiliser of order $\omega$ there are $2\omega$ such matrices. Thus
the full lift is smooth along the diagonal, in agreement with
Theorem~\ref{thm:properties}\textup{(ii)}.

To determine the Weyl factors of $\Psi(Z,j_n)$ in \eqref{eq:out}, take
$z_1=e_2$ and $z_1'=e_1$ in \eqref{eq:bernvector}. This gives $h=y_2$ and
$D=0$. Since $J_n$ is orthogonal to constants, the mean of $j_n$ is
$-8\pi\sigma_1(n)$. Its constant Fourier coefficient vanishes, so the
initial Weyl vector is $-\sigma_1(n)e_1$ for large $y_1/y_2$. Each root
$d e_1-a e_2$ with $ad=n$ and $a,d>0$ contributes once. The wall-crossing
formula \eqref{eq:walljump} gives
\begin{equation}\label{eq:Hall}
 \varrho_{j_n}(W)=
 -\sum_{\substack{ad=n\\dy_1>ay_2}}d e_1
 -\sum_{\substack{ad=n\\dy_1<ay_2}}a e_2.
\end{equation}
Each reversal introduces a minus sign. When $n=1$ the only root to
reverse is $e_1-e_2$. For $y_1y_2>1$, normalising the leading coefficient
to be one in $y_1>y_2$ gives the two expansions in \eqref{eq:denom}.
The exponent of this factor in \eqref{eq:out} is
$-\ell(q_{\mathfrak z})$. For a simple
pole on $X(1)$ we expand $q_{\mathfrak z_\zeta}=q_{\mathfrak z}
\exp(-4\pi y_0\zeta/(1-\zeta))$ in \eqref{eq:jet} to obtain
\[
 \ell(q_{\mathfrak z})=\frac{4\pi y_0 q_{\mathfrak z}}{\omega_{\mathfrak z}}
 \begin{cases}
 1,&m=1,\\
 2-4\pi y_0,&m=2,\\
 3-12\pi y_0+8\pi^2y_0^2,&m=3 .
 \end{cases}
\]
None of the three expressions vanishes in the standard fundamental domain,
where $y_0\ge\sqrt3/2$. The determinant-one factor therefore occurs with
nonzero exponent for every such fixed pole.

For determinant two the factors of positive norm give
$\prod_{a,b\ge1}(1-q_1^a q_2^b)^{c_{j_2}(ab)}$. In the region $y_1y_2>2$ the
Weyl monomial and the two negative-norm factors depend on the chamber as
follows.
\[
\begin{array}{ccl}
 \toprule
 y_1/y_2&\varrho_{j_2}(W)&\text{Weyl monomial and negative-norm factors}\\
 \midrule
 (2,\infty)&-3e_1&q_1^{-3}(1-q_1/q_2^2)(1-q_1^2/q_2)\\
 (1/2,2)&-2e_1-2e_2&-q_1^{-2}q_2^{-2}(1-q_2^2/q_1)(1-q_1^2/q_2)\\
 (0,1/2)&-3e_2&q_2^{-3}(1-q_2^2/q_1)(1-q_2/q_1^2)\\
 \bottomrule
\end{array}
\]
The walls $y_1=2y_2$ and $2y_1=y_2$ correspond to the roots $e_1-2e_2$ and
$2e_1-e_2$, respectively. On either wall we retain the corresponding
binomial as a finite factor. For each determinant $n$ we form the product in
$y_1y_2>n$ and then continue its norm by the lift, as in
Section~\ref{sec:generalwalls}.

\subsection{The difference from the determinant-one coefficient}
We evaluate the lift of $J_n$ in \eqref{eq:reversePhi} by the radial formula
\eqref{eq:radialeval}. When $\det\lambda=n>0$ we have
$u_\lambda=n/(n+q(\lambda_Z))
=1-|X_{\lambda\tau_2}(\tau_1)|^2$. Thus \eqref{eq:freefay} identifies the
radial contribution with $4\pi R_s^{\HH}(\tau_1,\lambda\tau_2)$. A matrix
and its negative determine the same point. Representatives for the left
$\Gamma_1$-orbits are $\mat{a}{b}{0}{d}$ with $ad=n$, $a,d>0$ and
$b\bmod d$. Combining \eqref{eq:ellipticlift} with \eqref{eq:scattering}
gives
\begin{equation}\label{eq:rawpos}
 \Phi^L(Z,J_n)=8\pi\sum_{ad=n}\sum_{b\bmod d}
        R\left(\tau_1,\frac{a\tau_2+b}{d}\right)-C'(1).
\end{equation}
At $n=1$ the sum consists of the single term $R(\tau_1,\tau_2)$. Replacing
$J_1$ by $j_1$ subtracts $24\Phi^L(Z,1)$ from the lift. The derivative of
\eqref{eq:scattering}, the constant lift \eqref{eq:constantlift} and the
zero mode \eqref{eq:eG} therefore give
\begin{equation}\label{eq:Znorm}
 \begin{aligned}
 -\frac1{2\pi}\log|\Psi(\tau_1,\tau_2)|
  ={}&R(\tau_1,\tau_2)-E_0(\tau_1)-E_0(\tau_2)\\
    &+\frac6\pi\left(\gam-1-\log2-\frac{\zeta'(2)}{\zeta(2)}\right).
 \end{aligned}
\end{equation}
Fix $\mathfrak z$ in the second variable. The logarithmic differential in
the first variable is
\[
 \dd_\tau\log\Psi(\tau,\mathfrak z)=
  -4\pi\,\partial_\tau\big(R(\tau,\mathfrak z)-E_0(\tau)\big)\dd\tau.
\]
The constant terms in the two differential equations cancel, so the
differential is holomorphic off the orbit and the cusp. Its residues are $1$
in the quotient coordinate at $\mathfrak z$ and $-1$ at infinity. Since
$X(1)$ has genus zero, exponentiating the integral of the differential
extends the normalised product to a single-valued function of degree one.
Antisymmetry then follows from the symmetry of \eqref{eq:Znorm} together
with the sign in \eqref{eq:denom}.

Above the orbit of $\mathfrak z$, Theorem~\ref{thm:double} gives
$[q^n]R(\tau,\mathfrak z)=J_n(\mathfrak z)/(4\pi n)$ for $n>0$ in the first
variable. Subtracting the expansion \eqref{eq:eG} in \eqref{eq:Znorm}
replaces $J_n$ by $j_n$. With the leading term fixed by \eqref{eq:denom},
exponentiation and M\"obius inversion give
\begin{equation}\label{eq:EP}
\begin{aligned}
 \Psi(\tau,\mathfrak z)
 &=q^{-1}\exp\left(-\sum_{n\ge1}\frac{j_n(\mathfrak z)}n q^n\right)\\
 &=q^{-1}\prod_{m\ge1}(1-q^m)^{\frac1m\sum_{n\mid m}\mu(m/n)j_n(\mathfrak z)}.
\end{aligned}
\end{equation}
Here $\mu$ is the M\"obius function. In particular the constant term of
$\Psi$ is $-j_1(\mathfrak z)$. Since the function has degree one, its first
two Fourier coefficients determine it uniquely. We obtain
\begin{equation}\label{eq:Widentify}
 \Psi(\tau,\mathfrak z)=j_1(\tau)-j_1(\mathfrak z).
\end{equation}

\begin{proof}[Proof of Corollary~\ref{cor:difference}]
Apply $4\pi m_0[\zeta^m]$ in the second target $\mathfrak z_\zeta$ of the
resolvent identity \eqref{eq:Znorm}. The terms $R$ and $E_0$ give $F(\tau)$
and $c_F(0)$ by \eqref{eq:fayjet} and \eqref{eq:acoeff}. The pure
holomorphic coefficient of positive order annihilates the antiholomorphic
part of the logarithm and any change of branch. This proves
\eqref{eq:jetprod}. Here we extract a coefficient in the second variable
of the determinant-one factor. The functional $\ell$ in \eqref{eq:out}
acts on the source and determines the exponent of that factor.

In the local quotient parameter $\zeta^{\omega_{\mathfrak z}}$, the
identification \eqref{eq:Widentify} gives
\begin{equation}\label{eq:locW}
\begin{aligned}
 \Psi(\tau,\mathfrak z_\zeta)
 &=\Psi(\tau,\mathfrak z)-\Psi(\mathfrak z_\zeta,\mathfrak z),\\
 \Psi(\mathfrak z_\zeta,\mathfrak z)
 &=\sum_{j\ge1}u_j\zeta^{j\omega_{\mathfrak z}},\qquad
 u_j=[\zeta^{j\omega_{\mathfrak z}}]j_1(\mathfrak z_\zeta).
\end{aligned}
\end{equation}
The zero on the quotient is simple, so $u_1\ne0$. For
$m=\omega_{\mathfrak z}$ we have $u_1=c_F(1)$ by \eqref{eq:acoeff}. The
first coefficient of the logarithm in \eqref{eq:jetprod} now gives
\eqref{eq:CPinf}. Subtracting the two values in \eqref{eq:CPinf} and
applying the first identity in \eqref{eq:locW} gives \eqref{eq:CPW}.
\end{proof}

The ordering of the three heights determines the chambers for all three
factors. For instance, if $y_1>y_0>y_2$, the leading terms of the numerator
and the two denominators are $q_1^{-1}$, $q_1^{-1}$ and
$-q_{\mathfrak z}^{-1}$. With the sign in the formula, the normalised
quotient begins with $q_{\mathfrak z}$. Orienting the root in
\eqref{eq:denom} for each pair gives the six cases in
Table~\ref{tab:chambers}.
\begin{table}[htbp]
\centering
\caption{Leading terms in \eqref{eq:CPW} divided by $c_F(1)$.
The vector gives powers of $(q_1,q_2,q_{\mathfrak z})$.
All pairwise products of heights exceed one.}
\label{tab:chambers}
\small
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
Heights & Term & Vector & Heights & Term & Vector\\
\midrule
$y_1>y_2>y_0$ & $-q_2$   & $(0,1,0)$  & $y_2>y_1>y_0$ & $q_1$ & $(1,0,0)$\\
$y_1>y_0>y_2$ & $q_{\mathfrak z}$  & $(0,0,1)$  & $y_2>y_0>y_1$ & $-q_{\mathfrak z}$ & $(0,0,1)$\\
$y_0>y_1>y_2$ & $-q_{\mathfrak z}^2/q_1$ & $(-1,0,2)$ &
$y_0>y_2>y_1$ & $q_{\mathfrak z}^2/q_2$ & $(0,-1,2)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Poincar\'e coordinates and products at CM poles}\label{sec:coords}
For $\Gamma=\Gamma_0(2)$ the Hauptmodul used in Section~\ref{sec:lift} is
\[
 \psi_1=4\pi B_{-1,1}^{\Gamma,(0)}(\cdot,1)-16.
\]
The superscript $(0)$ denotes scalar weight zero. The action on
$\mathbb P^1(\mathbb F_2)$ gives index three, two cusps, a single elliptic
point of order two and none of order three. The curve therefore has genus
zero and the parabolic series is weakly holomorphic.

Before subtraction of $16$ the constant term of the parabolic series at
infinity is $4\pi^2\sum_{2\mid c}\mu(c)/c^2=-8$ by \eqref{eq:kloos}. The
trace is $J_1$, whose constant term is $24$. Hence \eqref{eq:widthcoef}
gives constant term $(24+8)/2=16$ at the cusp zero. It follows that $\psi_1$
has a simple zero there and a simple pole at infinity, where
$\psi_1=q^{-1}-24+O(q)$. With $\psi=\psi_1(z)$ and $W_2 z=-1/(2z)$ the
coordinate identities are
\begin{equation}\label{eq:coordinates}
 \begin{split}
 \psi_1(W_2 z)&=4096/\psi,\\
 j_1(2z)&=\psi^2+48\psi+24+4096/\psi,\\
 j_1(z)&=\psi+24+\frac{4096}{\psi}
                    \left(48+\frac{4096}{\psi}\right).
 \end{split}
\end{equation}
The involution $W_2$ exchanges the cusps, so $\psi\psi_1(W_2z)$ is constant.
Comparing principal parts at both cusps shows that
$j_1(2z)-\psi^2-48\psi-\psi_1(W_2z)$ is constant as well. Applying $W_2$ and
comparing constant terms at infinity gives $24$.

The fibre over $\rho$ consists of one point of ramification index three.
Thus $\psi^2(j_1(z)-j_1(\rho))$ is a monic cubic in $\psi$ with a triple
root. Its linear and constant coefficients are $48\psi\psi_1(W_2z)$ and
$(\psi\psi_1(W_2z))^2$, respectively. The triple root forces the cube of the
linear coefficient to equal $27$ times the square of the constant term.
Hence $\psi\psi_1(W_2z)=48^3/27=4096$, proving \eqref{eq:coordinates}. The
cubic is $(\psi+256)^3$, so $j_1(\rho)=-744$.

The derivative of $j_1$ with respect to $\psi$ is
$(\psi+256)^2(\psi-512)/\psi^3$. The point $i$ has trivial effective
stabiliser in $\Gamma$ and stabiliser of order two on $X(1)$. Thus the
derivative has a simple zero there, giving $\psi_1(i)=512$ and $j_1(i)=984$.
With the usual normalisation $j=j_1+744$ we also obtain $j(2i)=287496$.

At $z=i/\sqrt2$ positivity on the imaginary axis selects the Fricke value
$\psi=64$, giving $j(i\sqrt2)=8000$. For $z=(1+i\sqrt7)/4$ we have
$-1/z=2z-1$. Equating the expressions for $j_1$ in \eqref{eq:coordinates}
yields $(\psi-4096/\psi)(\psi+4096/\psi+47)=0$. The point $W_2z=z-1/2$ is
inequivalent to $z$ under $\Gamma_0(2)$, since $|cz+d|>1$ for even $c\ne0$.
The second factor must therefore vanish, and $j(2z)=-3375$.

Setting $z=\tau$ and comparing the two expressions for $j_1(2\tau)$ gives
\begin{equation*}
 \psi^2+48\psi+\frac{4096}{\psi}
  =\psi_1(2\tau)+\frac{4096}{\psi_1(2\tau)}
                   \left(48+\frac{4096}{\psi_1(2\tau)}\right).
\end{equation*}
For $n\ge1$ the only new term in degree $n-2$ is $2[q^{n-1}]\psi$. The
off-diagonal products in $\psi^2$ occur twice. For even $n$ the diagonal
term is the square of the corresponding coefficient of $\psi_1(2\tau)$, and
an integer and its square have the same parity. Induction gives integrality
of the coefficients of $\psi_1$ and hence of $j_1$ by
\eqref{eq:coordinates}. In particular, $c_{j_1}(1)=196884$ and
$c_{j_1}(2)=21493760$.

For a simple CM pole on $X(1)$ take $m=\omega_{\mathfrak z}$. Keeping the
mean fixed by \eqref{eq:input}, we obtain from \eqref{eq:acoeff} and
\eqref{eq:CPinf} the evaluation
\begin{equation}\label{eq:CMoriginal}
 \mathcal Y_{0,-m,1}(\mathfrak z,\tau)
  =4\pi[\zeta^m]E_0(\mathfrak z_\zeta)
      +\frac{[\zeta^m]j_1(\mathfrak z_\zeta)}
             {\Psi(\tau,\mathfrak z)} .
\end{equation}
The first term is the constant in \eqref{eq:scalarzero} for $m_0=1$ and
cancels in a difference of values. At the two ramified points,
\eqref{eq:Widentify} and \eqref{eq:coordinates} identify the denominator
products as
\[
 j(\tau)=\Psi(\tau,\rho),\qquad j(\tau)-1728=\Psi(\tau,i).
\]

At $\rho$ take $m=3$, since the local parameter on the curve is $X_\rho^3$.
After removal of the constant term, division of \eqref{eq:CPinf} by $c_F(1)$
gives $1/j(\tau)$. Thus the difference formula \eqref{eq:CPW} specialises to
\begin{equation*}
 \frac1{j(\tau_1)}-\frac1{j(\tau_2)}
 =-\frac{\Psi(\tau_1,\tau_2)}{\Psi(\tau_1,\rho)\Psi(\tau_2,\rho)}
 =-\frac{j(\tau_1)-j(\tau_2)}{j(\tau_1)j(\tau_2)} .
\end{equation*}
To expand all three factors put $q_\rho=-e^{-\pi\sqrt3}$. For
$y_1>y_2>2/\sqrt3$ every pair lies in the first chamber of \eqref{eq:denom}.
Substitution gives
\begin{equation}\label{eq:cmproduct}
\begin{aligned}
 \frac1{j(\tau_1)}-\frac1{j(\tau_2)}
  ={}&-q_2\,\frac{1-q_1/q_2}{(1-q_1/q_\rho)(1-q_2/q_\rho)}\\
 &{}\times\prod_{a,b\ge1}
 \left(\frac{1-q_1^a q_2^b}
 {(1-q_1^a q_\rho^b)(1-q_2^a q_\rho^b)}\right)^{c_{j_1}(ab)} .
\end{aligned}
\end{equation}
The quotient of the three Weyl monomials contributes $q_2$. Interchanging
$y_1$ and $y_2$ reverses the sign.

At $i$ the local parameter is $X_i^2$. Taking $m=2$ in \eqref{eq:CPW} yields
\[
 \frac1{j(\tau_1)-1728}-\frac1{j(\tau_2)-1728}
  =-\frac{\Psi(\tau_1,\tau_2)}{\Psi(\tau_1,i)\Psi(\tau_2,i)} .
\]
For $y_1>y_2>1$ the product on the right is \eqref{eq:cmproduct} with
$q_\rho$ replaced by $e^{-2\pi}$. Both reciprocals have simple poles on the
modular curve. Their orders on $\HH$ are three and two, respectively.

The three other CM points evaluated by \eqref{eq:coordinates} have trivial
stabiliser. Their data for \eqref{eq:CMoriginal} and \eqref{eq:CPW} are
listed together with the two ramified cases.
\[
\begin{array}{ccrcc}
 \toprule
 \mathfrak z&m&j(\mathfrak z)&q_{\mathfrak z}&c_F(1)\\
 \midrule
 \rho&3&0&-e^{-\pi\sqrt3}&(i\sqrt3)^3 j_1'''(\rho)/6\\
 i&2&1728&e^{-2\pi}&-2j_1''(i)\\
 i\sqrt2&1&8000&e^{-2\pi\sqrt2}&2i\sqrt2\,j_1'(i\sqrt2)\\
 (1+i\sqrt7)/2&1&-3375&-e^{-\pi\sqrt7}&i\sqrt7\,j_1'(\mathfrak z)\\
 2i&1&287496&e^{-4\pi}&4i\,j_1'(2i)\\
 \bottomrule
\end{array}
\]
For example, the third row gives
\[
 \frac1{j(\tau_1)-8000}-\frac1{j(\tau_2)-8000}
     =-\frac{\Psi(\tau_1,\tau_2)}
              {\Psi(\tau_1,i\sqrt2)\Psi(\tau_2,i\sqrt2)} .
\]
For $y_1>y_2>\sqrt2$ we obtain \eqref{eq:cmproduct} by replacing $q_\rho$
with $e^{-2\pi\sqrt2}$. Crossing into the adjacent chamber
$y_1>\sqrt2>y_2>1/\sqrt2$ reverses the orientation of the second
denominator, so Table~\ref{tab:chambers} gives the leading term
$e^{-2\pi\sqrt2}$. The final two rows produce the analogous identities with
denominators $j+3375$ and $j-287496$.

\subsection{Products of the series themselves and of higher differences}
Suppose $F$ has a simple pole on $X(1)$ and $c_F(0)\ne0$. By
\eqref{eq:CMoriginal} its only zero is the point $\alpha$ on $X(1)$
determined by $j(\alpha)=j(\mathfrak z)-c_F(1)/c_F(0)$. This determines the
product for the series itself, including its leading constant,
\[
 F(\tau)=c_F(0)\frac{\Psi(\tau,\alpha)}{\Psi(\tau,\mathfrak z)} .
\]
If $c_F(0)=0$, the zero lies at the cusp and \eqref{eq:CPinf} gives the
product directly.

For $j(\mathfrak z)\in\QQ$ the normalised function $(F-c_F(0))/c_F(1)$
generates $\QQ(j)$ over $\QQ$ by \eqref{eq:Widentify}. The preceding
recurrence gives integral coefficients for $j_1$, and \eqref{eq:EP} then
determines the product exponents. For instance, the exponents in
\eqref{eq:EP} are $j_1(\mathfrak z)$ and
$(j_1(\mathfrak z)^2-393768-j_1(\mathfrak z))/2$ at indices $1$ and $2$,
since $j_2=j_1^2-393768$. The reciprocal products at the two ramified points
begin
\[
\begin{aligned}
 \frac1{j(\tau)}&=q(1-q)^{744}(1-q^2)^{-80256}
                  \prod_{m\ge3}(1-q^m)^{-\frac1m\sum_{n\mid m}\mu(m/n)j_n(\rho)},\\
 \frac1{j(\tau)-1728}&=q(1-q)^{-984}(1-q^2)^{-286752}
                  \prod_{m\ge3}(1-q^m)^{-\frac1m\sum_{n\mid m}\mu(m/n)j_n(i)} .
\end{aligned}
\]
These products converge for $v>\sqrt3/2$ and $v>1$, respectively. To see
that their exponents are integers, divide out the leading power and remove
successive binomial factors in order of increasing degree. At each step the
remaining unit series has integral coefficients.

For a pole of order $m=m_0\omega_{\mathfrak z}$ in the upper half-plane,
define the polynomial of degree $m_0$ by
\begin{equation*}
 P(T)=-m_0[\zeta^m]\log\big(1-T\Psi(\mathfrak z_\zeta,\mathfrak z)\big)
   =\sum_{r=1}^{m_0}\frac{m_0T^r}{r}[\zeta^m]\Psi(\mathfrak z_\zeta,\mathfrak z)^r.
\end{equation*}
Its leading coefficient is $u_1^{m_0}$. Combining \eqref{eq:jetprod} and
\eqref{eq:locW} gives
\begin{equation*}
 F(\tau)=c_F(0)+P\left(\frac1{\Psi(\tau,\mathfrak z)}\right).
\end{equation*}
Taking $m=6$ at $\rho$ gives $F-c_F(0)=2u_2/j+u_1^2/j^2$. Subtracting the
contribution of order $m=3$ and dividing by $u_1^2$ isolates the double
pole. Let $j(\alpha)=-j(\tau_2)$ with $j(\tau_2)\ne0$. The resulting
difference is
\[
 \frac1{j(\tau_1)^2}-\frac1{j(\tau_2)^2}
 =-\frac{\Psi(\tau_1,\tau_2)\Psi(\tau_1,\alpha)}
          {\Psi(\tau_1,\rho)^2\Psi(\tau_2,\rho)^2}.
\]
The second numerator factor accounts for the other point in the fibre of the
degree-two function.

More generally, fix $\tau_2$ away from the pole and factor
$P(T)-P(1/\Psi(\tau_2,\mathfrak z))$. Write its nonzero roots as
$1/\Psi(z_j,\mathfrak z)$ with multiplicities $d_j$. Each point $z_j$ is
unique on the quotient because $\Psi(\cdot,\mathfrak z)$ has degree one. One
of them is $\tau_2$. By \eqref{eq:Widentify} the factorisation is
\begin{equation*}
 F(\tau)-F(\tau_2)=
 \left(\frac{u_1}{\Psi(\tau,\mathfrak z)}\right)^{m_0}
 \prod_j\left(-\frac{\Psi(\tau,z_j)}{\Psi(z_j,\mathfrak z)}\right)^{d_j}.
\end{equation*}
A root at zero contributes only to the first factor. To obtain the product
for $F(\tau)$ itself, use the roots of $P(T)+c_F(0)$.

To continue the product to a lower interval of heights, take the cosets
$\gamma\in\Gamma_\infty\backslash\overline\Gamma_1$ for which
$h_\gamma=\Ima(\gamma\mathfrak z)>v$. Each image occurs with multiplicity
$\omega_{\mathfrak z}$. In this interval \eqref{eq:EP} takes the form
\begin{equation*}
 \begin{aligned}
 \Psi(\tau,\mathfrak z)={}&
 q^{-1}\prod_{h_\gamma>v}
   \big[-q\e(-\gamma\mathfrak z)(1-\e(\gamma\mathfrak z)/q)\big]\\
 &{}\times\exp\left[-\sum_{n\ge1}\frac{q^n}n
  \left(j_n(\mathfrak z)-\sum_{h_\gamma>v}\e(-n\gamma\mathfrak z)\right)\right].
\end{aligned}
\end{equation*}
Removing the factor $1-q\e(-\gamma\mathfrak z)$ in the upper chamber
subtracts $\e(-n\gamma\mathfrak z)$ from the coefficient in the exponential.
Reversing the removed factors gives the first line of the formula. The
remaining logarithm is holomorphic down to the next height because we have
removed exactly the intervening zeros. For instance, on crossing the highest
images of $\rho$ the power of $q$ in $1/j$ changes from $1$ to $-2$. For
$1/(j-1728)$ the corresponding change is from $1$ to $-1$.

\subsection{Cusp divisibility and the level-two lift at \texorpdfstring{$i$}{i}}
Both constant lifts that occur at level two come from isotropic extensions.
Let $L=U(r)\oplus K$, where $U(r)=\ZZ z+\ZZ u$, $q(z)=q(u)=0$ and
$(z,u)=r>0$. Choose $z'=u/r$. For a meromorphic Poincar\'e sum $g$ of type
$\varrho_K$ put
\[
 f=\sum_{b\bmod r}\ve_{bz/r+U(r)}\otimes g .
\]
The action of the generators of the Weil representation fixes the first
tensor factor. The construction therefore commutes with the formation of
Poincar\'e series, including the elliptic ones. We have $f_K=r g$, and each
$\lambda\in K'$ receives the $r$ phases $b/r$. For the overlattice
$\widetilde L=\ZZ(z/r)+\ZZ u+K$ the lifts satisfy
\begin{equation}\label{eq:isotropicextension}
 \Phi^L(Z,f)=\Phi^{\widetilde L}(rZ,g).
\end{equation}
Contraction with the theta kernel on the left sums the indicated cosets to
give the theta function of $\widetilde L$. Multiplying the null vector by
$r$ gives the coordinate $rZ$ for the primitive vector $z/r$. The integrands
thus agree before regularisation.

In \eqref{eq:orbit} the sum of the phases is $r\mathbf1_{r\mid d}$.
Substitution of $d=rn$ gives the Gaussian for $rY$ with prefactor $1/n$.
With the same normalisation on the two sides the Weyl vector scales by $r$.
The finite product in \eqref{eq:generalproduct} equals $r^{c_g(0,0)/2}$
since $\prod_{b=1}^{r-1}(1-\e(b/r))=r$. It accounts for the change from
$q(Y)$ to $r^2q(Y)$ in \eqref{eq:generalnorm}. For each $\lambda$ we can
combine the binomials by $\prod_{b\bmod r}(1-\e(t+b/r))=1-\e(rt)$. The
combined product converges in the larger region $r^2q(Y)>M$ by
Theorem~\ref{thm:orbit} applied to the right-hand side of
\eqref{eq:isotropicextension}.

At level two we use \eqref{eq:isotropicextension} for a meromorphic series
with vanishing scalar trace. Take $\Gamma=\Gamma_0(2)$ and
\[
 F(\tau)=\mathcal Y_{0,-1,2}(i,\tau),\qquad
 L=\left\{\mat{a}{b}{2c}{d}:a,b,c,d\in\ZZ\right\},\quad q=-\det .
\]
The point $i$ has trivial stabiliser in $\overline\Gamma$. The scalar trace
vanishes by \eqref{eq:trace}, since $X_i^{-1}$ changes sign under $S$. In
$L'/L$ denote by $\ve_{rs}$ the basis vector for the class of
$\mat0{r/2}s0$, with $r,s\bmod 2$. The generator formulas in
Section~\ref{sec:series} give
\[
 \varrho_L(T)\ve_{rs}=(-1)^{rs}\ve_{rs},\qquad
 \varrho_L(S)\ve_{00}=\tfrac12\sum_{r,s}\ve_{rs}.
\]
The representation factors through $\SL(\mathbb F_2)$ because $T^2$ and $-I$
act trivially. Thus $\ve_{00}$ is fixed by $\Gamma$, and the weight-two cusp
space vanishes since $X(2)$ has genus zero. The vector-valued form
$F\ve_{00}$ is therefore the level-two input of \eqref{eq:canonicalH}. Its
vector trace has principal vector $\ve_{00}-\frac12\sum_{r,s}\ve_{rs}\ne0$
at $i$.

For $\mu=-1$ and $b=\ve_{00}$ the parabolic series in \eqref{eq:reversePhi}
is $\Tr_{\Gamma}^{\Gamma_1}((\psi_1+16)\ve_{00})$ by \eqref{eq:niebur}. The
invariant vectors $\ve_{00}+\ve_{10}$ and $\ve_{00}+\ve_{01}$ give two
overlattices. By \eqref{eq:isotropicextension} their lifts are the constant
lift \eqref{eq:constantlift} evaluated at $(2\tau_1,2\tau_2)$ and
$(\tau_1,\tau_2)$, respectively. The first overlattice is the conjugate of
$M_2(\ZZ)$ by $\operatorname{diag}(1,2)$, and the second is $M_2(\ZZ)$
itself.

To remove the two constant coefficients at the cusp $z=\mat0100$, set
\[
 h=\Tr_\Gamma^{\Gamma_1}((\psi_1+16)\ve_{00})-16(\ve_{00}+\ve_{10})+8(\ve_{00}+\ve_{01}) .
\]
Here $z'=\mat0010$, $N_z=2$ and the fibre consists of the two classes
$00,10$. Evaluating the trace over the three cosets $1,S,ST$ gives
\[
 h_{00}+h_{10}=j_1,\qquad h_{00}-h_{10}=\psi_1 .
\]
Thus $h_K=j_1$, and the Weyl vector and the single negative root agree with
those in \eqref{eq:denom}. The second class contributes the phase $1/2$. For
$y_1>y_2$ and $y_1y_2>1$, the corresponding factor of \eqref{eq:reversePhi}
is
\begin{equation}\label{eq:levelsplit}
\begin{aligned}
 \Psi_2(\tau_1,\tau_2)&=\Psi(Z,h)\\
 &=q_1^{-1}(1-q_1/q_2)
 \prod_{a,b\ge1}(1-q_1^a q_2^b)^{[q^{ab}](j_1+\psi_1)/2}
               (1+q_1^a q_2^b)^{[q^{ab}](j_1-\psi_1)/2}.
\end{aligned}
\end{equation}
The width correction in \eqref{eq:widthlift} is independent of the two
targets.

In the determinant-one orbit of \eqref{eq:rawpos}, the matrices belonging to
the level-two lattice form precisely $\Gamma$. The same calculation gives
$8\pi\CT_{t=1}R_t^{\Gamma,(0)}$ up to the subtracted constant terms.
By \eqref{eq:constantlift}, the two invariant vectors in $h$ contribute, up
to an additive constant,
\[
 -8\pi\CT_{t=1}
 \big(B_{0,1}^{\Gamma,(0)}(\tau_1,t)+B_{0,1}^{\Gamma,(0)}(\tau_2,t)\big).
\]
To see this, separate the terms with even lower entries in the parabolic
series to obtain
\[
 B_{0,1}^{\Gamma,(0)}(\tau,t)=
 \frac{2^t B_{0,1}(2\tau,t)-B_{0,1}(\tau,t)}{2^{2t}-1}.
\]
We thus recover \eqref{eq:Znorm} at level two up to an additive constant,
which disappears on taking the elliptic coefficient.

By \eqref{eq:heegner} the only interior zero of $\Psi_2(\cdot,\tau_2)$ on
$X_0(2)$ is a simple zero at $\tau_2$ in the local coordinate on the
quotient. Its order at infinity is $-1$. Since the product has weight zero,
the degree formula gives order zero at the other cusp. The logarithm of the
absolute value of the ratio to $\psi_1(\tau_1)-\psi_1(\tau_2)$ is therefore
harmonic on the compact curve, hence constant. Comparing leading
coefficients gives $\Psi_2(\tau_1,\tau_2)=\psi_1(\tau_1)-\psi_1(\tau_2)$.
Taking the elliptic coefficient as in \eqref{eq:jetprod} and using
$\psi_1(i)=512$, we obtain
\[
 \frac{F(\tau_1)-F(\tau_2)}{2i\psi_1'(i)}
  =-\frac{\Psi_2(\tau_1,\tau_2)}
        {\Psi_2(\tau_1,i)\Psi_2(\tau_2,i)} .
\]
Here $\psi_1'(i)\ne0$ because $i$ is an ordinary point of $X_0(2)$.
Evaluating \eqref{eq:levelsplit} at $(\tau_j,i)$ gives the two denominator
products $\psi_1(\tau_j)-512$.

\section{Signature \texorpdfstring{$(2,3)$}{(2,3)}. Three adjacent chambers}\label{sec:higher}

\subsection{A CM pole and a negative cusp coefficient}
Let $L=U\oplus U\oplus D$, where $U$ is the hyperbolic plane and $D=\ZZ e$
with $q(e)=-1$. Then $k=-1/2$ and $L'/L=\ZZ/2\ZZ$ with $q(1)=-1/4$. The
first hyperbolic plane gives the quotient $K=U\oplus D$. Choose the
isotropic basis $z_1,z_1'$ of the second plane with $(z_1,z_1')=1$ and write
\[
 Z=\tau_1 z_1+\tau_2 z_1'+w e,\qquad
 Y=y_1 z_1+h z_1'+t e,\qquad q(Y)=y_1h-t^2,\quad h>0 .
\]
We take an input with one negative cusp coefficient and a simple CM pole,
\begin{equation*}
 f=g+P,\quad g=F^L_{\ve_0,-1},\quad
 P=\mathcal Y_{-1/2,-1,1}(\mathfrak z,\tau)\ve_0,\quad
 \mathfrak z=i\sqrt2 .
\end{equation*}
The parabolic summand $g$ has leading term $q^{-1}\ve_0$ by
\eqref{eq:niebur}.

To see that both summands are meromorphic, consider a cusp form of the dual
type and weight $5/2$. Its components have orders at least $1$ and $1/4$ at
infinity. The determinant formed with its derivative has weight $7$ for a
character of finite order and vanishes to order at least $5/4$ at infinity.
Applying the valence formula to a power with trivial character shows that
the determinant vanishes identically, since $5/4>7/12$. A nonzero form would
then span an invariant line. The eigenvalues of $T$ are distinct, and $S$
preserves neither eigenline. The obstruction space therefore vanishes. In
particular, $P$ is a single elliptic series. Reflection shows that both
inputs are real.

\subsection{The coefficients and the mean}
In dual weight $5/2$ the zero-frequency series in \eqref{eq:eG} takes the
form
\begin{equation}\label{eq:dualexample}
 G_{0,\ve_0}=\theta_1\,2i\partial_\tau E_0+
                \frac6\pi\left(2i\partial_\tau+\frac1{2v}\right)\theta_1 .
\end{equation}
Both summands have weight $5/2$, and their $1/v$ terms cancel. The constant
vector is $\ve_0$, so the identity follows from uniqueness in
Lemma~\ref{lem:dual}. The two components begin with
\[
 1-70q-120q^2+O(q^3),\qquad -10q^{1/4}+O(q^{5/4}),
\]
respectively. The weight-two differential $(g\cdot G_{0,\ve_0})\dd\tau$ has
zero residue at infinity. Comparing constant terms gives $c_g(0,0)=70$. For
the elliptic series, \eqref{eq:jetdual} gives
$c_P(0,0)=4\pi\sqrt2\,(G_{0,\ve_0})_0(\mathfrak z)$.

The scalar contractions are
\begin{equation}\label{eq:threecontractions}
\begin{aligned}
 g\cdot\theta_1&=j_1+72,&
 g\cdot G_{0,\ve_0}&=-\frac{j_1'}{2\pi i},\\
 P\cdot\theta_1&=c_P(0,0)+
       \frac{2i\sqrt2\,(\theta_1)_0(\mathfrak z)j'(\mathfrak z)}
            {\Psi(\tau,\mathfrak z)},&
 P\cdot G_{0,\ve_0}&=-\frac{c_P(0,0)}{2\pi i}
                           \partial_\tau\log\Psi(\tau,\mathfrak z).
\end{aligned}
\end{equation}
The principal parts and constant terms determine the first row. In the
second row the residues are $2i\sqrt2$ times the zeroth components of
$\theta_1$ and $G_{0,\ve_0}$ at $\mathfrak z$, respectively. By
\eqref{eq:Widentify} these are the residues on the right. The constant term
at infinity fixes the weight-zero identity, and $M_2(\Gamma_1)=0$ fixes the
weight-two identity. The determinant of $\theta_1,G_{0,\ve_0}$ has weight
three with a character. Its leading term is $-12q^{1/4}$, so the valence
formula leaves no interior zeros.

Equating coefficients of $q$ in the first row gives
\[
 c_g(0,1)+2c_g(1,3/4)=196744,\qquad
 c_g(0,1)-10c_g(1,3/4)=-191864.
\]
Solving these equations gives $c_g(1,3/4)=32384$ and $c_g(0,1)=131976$. The
same comparison in the second row gives
\[
 \begin{aligned}
 c_P(1,3/4)&=\frac{2i\sqrt2\,(\theta_1)_0(\mathfrak z)j'(\mathfrak z)
                         -7328\,c_P(0,0)}{12},\\
 c_P(0,1)&=10c_P(1,3/4)+7326\,c_P(0,0).
 \end{aligned}
\]
Since $\overline{\Theta_D}=\theta_1$, the first column of
\eqref{eq:threecontractions} determines the two means. For $g$ we use the
mean $-8\pi$ of $j_1$ from \eqref{eq:Hall}. For $P$ we apply
\eqref{eq:CMoriginal} and the mean-zero normalisation \eqref{eq:input} to
the same column. The resulting values are
\begin{equation}\label{eq:ellD}
\begin{aligned}
 \Phi^D(g)&=16\pi,\\
 \Phi^D(P)&=\frac\pi3\left(c_P(0,0)-4\pi(\theta_1)_0(\mathfrak z)
                         [\zeta]E_0(\mathfrak z_\zeta)\right)\\
           &=4\pi(\theta_1)_0(\mathfrak z)+16\pi i\sqrt2\,(\theta_1')_0(\mathfrak z).
\end{aligned}
\end{equation}
The last equality uses \eqref{eq:dualexample}.

\subsection{Wall crossings and the product}
Assume $q(Y)>\max(1,2h^2)$. Only the vectors $0,e,-e$ occur in the Bernoulli
sum in \eqref{eq:bernvector}, with respective coefficients
$70+c_P(0,0),1,1$. The term from the zero vector is the same in all three
chambers.

Since the periodic Bernoulli polynomial is even, the two nonzero terms
together contribute $4\pi h(\mathbb B_2(2t/h)-4t^2/h^2)$ to
$8\pi(\varrho_f(W),Y)$. On each of the three intervals below, the quadratic
term of the Bernoulli polynomial cancels the square in parentheses. The
remaining linear terms give
\begin{equation*}
 (\varrho_f(W),Y)=
 \left(2+\frac{\Phi^D(P)}{8\pi}\right)y_1
       +\left(3+\frac{c_P(0,0)}{24}\right)h+
 \begin{cases}
 t,&-h<2t<0,\\
 -t,&0<2t<h,\\
 h-3t,&h<2t<2h .
 \end{cases}
\end{equation*}
Normalise the leading sign to be positive in the middle chamber. There the
roots $-e$ and $z_1+e$ give the binomials $(1-\e(2w))(1-\e(\tau_2-2w))$.
Crossing $t=0$ reverses the first factor, and crossing $2t=h$ reverses the
second. Removing the monomial in $\tau_1,\tau_2$ common to the three
chambers leaves
\[
\begin{array}{cl}
\toprule
 \text{Chamber}&\text{Monomial and the two changing binomials}\\
\midrule
 -h<2t<0&-\e(w)(1-\e(-2w))(1-\e(\tau_2-2w))\\
 0<2t<h&\phantom{-}\e(-w)(1-\e(2w))(1-\e(\tau_2-2w))\\
 h<2t<2h&-\e(\tau_2-3w)(1-\e(2w))(1-\e(2w-\tau_2))\\
\bottomrule
\end{array}
\]
The two reversals shift the Weyl vector of the middle chamber by $-e$ and
$z_1+e$, respectively.

For $\lambda=m z_1+n z_1'+b e/2$, the binomial has argument
$n\tau_1+m\tau_2-bw$ and exponent $c_f(b\bmod2,mn-b^2/4)$. Taking $m=n=1$
and $b=\pm1$ gives the pair of factors
\[
 (1-\e(\tau_1+\tau_2\mp w))^{32384+c_P(1,3/4)}.
\]
At $b=0$ the exponent is $131976+c_P(0,1)$. Each binomial is paired with its
elliptic exponential in \eqref{eq:generalproduct}. As $P$ has one simple
pole modulo $\Gamma_1$, only $j=1$ occurs in~\eqref{eq:rootintegral}.

\subsection{The real analytic part of the zero orbit}
The parabolic summand $g$ is weakly holomorphic. For the elliptic summand
$P$ only the zero vector in $D'$ contributes to the constant period. The
real analytic remainder in \eqref{eq:linear} is
\begin{equation*}
 \begin{aligned}
 \xi^K(Y,f)={}&-\frac{t^2}{h}\Phi^D(P)\\
 &+4ih\sum_{d\ge1}\sum_{b\in\ZZ}\sum_{p\bmod\ZZ}
 \frac{\e(-dbt/h)}{d^2}\,
 \beta_{p,1}(b\bmod2,-b^2/4)
                e^{-\pi d^2q(Y)/(h^2h_p)} .
\end{aligned}
\end{equation*}
In \eqref{eq:secondrows} the step function of a simple pole restricts the
integral to $0<v<h_p$, and $\int_0^{h_p}e^{-a/v}\dd v/v^2=e^{-a/h_p}/a$. For
fixed $h,t$ the sum decays exponentially as $y_1\to\infty$.

To see that $\Phi^D(P)>0$, note that
$q_{\mathfrak z}=e^{-2\pi\sqrt2}<1/1000$. The derivative term in
\eqref{eq:ellD}, divided by $4\pi$, is therefore bounded in absolute value
by
\[
 16\pi\sqrt2\sum_{n\ge1}n^2 q_{\mathfrak z}^n
 =16\pi\sqrt2\,\frac{q_{\mathfrak z}(1+q_{\mathfrak z})}
                         {(1-q_{\mathfrak z})^3}<1,
\]
and $(\theta_1)_0(\mathfrak z)>1$. The term $-t^2\Phi^D(P)/h$ survives in
the limit and cannot be absorbed into a linear function of $Y$. Thus the
elliptic series $P$ alone contributes a nonlinear term to the zero orbit
even though it has no walls.

\appendix
\section{Regularisation at the poles and cusps}\label{app:reg}

We have selected the following arguments from Wang and Zhang~\cite{WZ}.

We use $\FP$ for an integral evaluated by cutting out discs about
the poles and truncating the cusps. At a pole we take the circular
Cauchy principal value. At a cusp we subtract the divergent terms
after integrating over a full period. We use $\CT_{s=s_0}$ for the
coefficient of $(s-s_0)^0$ in a meromorphic continuation.

\subsection{Circular principal values}\label{app:discs}

Write $X=X_{\mathfrak z}(\tau)=re^{i\theta}$. On the quotient we
integrate an invariant density over the full disc and divide by
$\omega_{\mathfrak z,N}$. We include the Jacobian and all smooth
factors in the test function.

\begin{lemma}\label{lem:circlefp}
For a smooth function $\varphi$ of compact support in the disc
and $m\ge1$, the limit
\begin{equation*}
 \FP\int X^{-m}\varphi(X)\dd x\dd y
   =\lim_{\epsilon\downarrow0}
       \int_{|X|>\epsilon} X^{-m}\varphi(X)\dd x\dd y,
       \qquad X=x+iy,
\end{equation*}
exists. It is unchanged if the discs are taken in another
holomorphic coordinate centred at the pole. As distributions,
\begin{equation}\label{eq:purepv}
 \partial_X^m\log|X|
     =\frac{(-1)^{m-1}(m-1)!}{2}\,\FP X^{-m}.
\end{equation}
\end{lemma}

\begin{proof}
In the Taylor expansion of $\varphi$ a term $X^a\bar X^b$
contributes to the angular integral only if $a-b=m$.
All terms of degree below $m$ therefore integrate to zero.
The remainder is bounded by a constant times
$r^m\|\varphi\|_{C^m}$. After angular integration the part
from $0<r<\epsilon$ is $O(\epsilon^2\|\varphi\|_{C^m})$.
For the logarithm the corresponding bound is
$O(\epsilon^2(1+|\log\epsilon|)\|\varphi\|_\infty)$.

The angular cancellation also gives
\begin{equation*}
 \FP\int X^{-m}\varphi(X)\dd x\dd y
   =\CT_{w=0}\int |X|^{2w}X^{-m}\varphi(X)\dd x\dd y.
\end{equation*}
The integral on the right converges absolutely for
$\Rea w>m/2-1$. After angular integration its radial integrand
is $O(r^{2\Rea w+1})$. This gives a holomorphic continuation
to $\Rea w>-1$, whose value at zero is the circular limit.

To compare two coordinates it suffices to compare the Taylor
monomials of degree below $m$, since the remainder is integrable.
Off zero we have
\begin{equation*}
 X^{a-m}\bar X^b\dd x\dd y
  =\frac{\dd(X^{a-m}\bar X^{b+1}\dd X)}{2i(b+1)} .
\end{equation*}
In either coordinate the primitive on the right contains at
least one power of the conjugate variable. On a circle of radius
$\epsilon$ a term $w^j\bar w^h\dd w$ integrates to zero unless
$j=h-1$, when its integral is $O(\epsilon^{2h})$. Both inner
boundary integrals thus tend to zero.

The first derivative of $\log|X|$ is $1/(2X)$, since the
boundary term is $O(\epsilon|\log\epsilon|)$. For the next
derivatives integrate by parts outside the disc. The boundary
integral for $\partial_X(\FP X^{-j})$ contains
$X^{-j}\varphi(X)\dd\bar X$. Its first possible angular term
in $\varphi$ has degree $j+1$, so the boundary integral is
$O(\epsilon^2)$. This proves \eqref{eq:purepv} by induction.
\end{proof}

For the elliptic seed in \eqref{eq:elliptic} we absorb the
polynomial in $|X|^2$ into $\varphi$. By the expansion after
\eqref{eq:betaseed}, the remaining terms are locally integrable.
After clearing the poles in $s$, the bounds are uniform on
compact sets. We may therefore take a Laurent coefficient
under the circular principal value.

If a horizontal line meets a pole, we multiply by a test
function of $v$ and take the principal value in the two
variables $u,v$ together. This defines the distribution in
\eqref{eq:dist} without assigning a value to the integral
along the line through the pole.

\subsection{The integral at a cusp}\label{app:cusp}

Use a coordinate of width one. We integrate first over $0\le u\le1$
at each finite height. The translation characters in a paired
component cancel, so this integral keeps only matching Fourier
indices. In particular a growing term with no matching index
contributes zero for every cutoff.

Above a fixed height $A$ the terms that require subtraction in
this paper have the form $v^\alpha(\log v)^j\dd v/v$.
We write $\FP_T$ for the term independent of $T$ and $\log T$
in the integral up to $T$. With $j\ge0$ we have
\begin{equation}\label{eq:cuspfp}
\begin{aligned}
 \FP_T\int_A^T v^\alpha(\log v)^j\frac{\dd v}{v}
 &=\CT_{w=0}\int_A^\infty v^{\alpha-w}(\log v)^j\frac{\dd v}{v}\\
 &=\begin{cases}
   -\partial_\alpha^j(A^\alpha/\alpha),&\alpha\ne0,\\
   -(\log A)^{j+1}/(j+1),&\alpha=0 .
 \end{cases}
\end{aligned}
\end{equation}
Indeed the ordinary primitive for $\alpha\ne0$ is
$\partial_\alpha^j(v^\alpha/\alpha)$. For $\alpha=0$ it is
$(\log v)^{j+1}/(j+1)$. The integral with $w$ converges for
$\Rea w>\Rea\alpha$ and equals
$\partial_\alpha^j(A^{\alpha-w}/(w-\alpha))$ there.
Expansion at $w=0$ gives the same values. The remainder terms
are $O(v^{-1-\eta})\dd v$ for some $\eta>0$, so their ordinary
integrals are holomorphic in $w$ near zero.

Each cusp and each pole has its own cutoff. Their neighbourhoods
are disjoint, so their contributions add. We can therefore take
the finite parts in any order. If the cusp
is cut at $T/h$ instead of $T$, a term $\dd v/v$ changes the
finite part by $-\log h$. A term $\log v\dd v/v$ changes it
by $(\log h)^2/2$. These are the changes of height used in
\eqref{eq:widthlift} and after \eqref{eq:widthspectral}.

In \eqref{eq:cuspfp} we hold $\alpha$ fixed while $w$ tends
to zero. For the resolvent and the theta lift the exponent
and the coefficient vary together.

\begin{lemma}\label{lem:changingpower}
Suppose $c(\varepsilon)=\sum_{j\ge-1}c_j\varepsilon^j$ near
zero. Then
\begin{equation}\label{eq:fpcorrection}
 \CT_{\varepsilon=0}\frac{c(\varepsilon)A^{-\varepsilon}}{\varepsilon}
  =\FP_T\int_A^T
       \CT_{\varepsilon=0}\big(c(\varepsilon)v^{-\varepsilon}\big)
                 \frac{\dd v}{v}+c_1 .
\end{equation}
\end{lemma}
\begin{proof}
For $\Rea\varepsilon>0$ the integral to infinity of
$c(\varepsilon)v^{-\varepsilon}\dd v/v$ is
$c(\varepsilon)A^{-\varepsilon}/\varepsilon$. Its Laurent
constant is $c_1-c_0\log A+c_{-1}(\log A)^2/2$. At fixed
$v$ the Laurent constant of $c(\varepsilon)v^{-\varepsilon}$
is $c_0-c_{-1}\log v$. Integrating these two terms by
\eqref{eq:cuspfp} gives $-c_0\log A+c_{-1}(\log A)^2/2$.
\end{proof}

\subsection{Stokes' formula}\label{app:stokes}

\begin{lemma}\label{lem:fpstokes}
Let $F$ have weight $k$ and principal parts $\mathfrak p$ as in
Section~\ref{sec:construct}, with a smooth remainder at each pole.
Let $B$ be smooth of weight $2-k$ and dual type. Suppose that the
cusp integrals below have the expansions of
Appendix~\ref{app:cusp}. Then
\begin{equation}\label{eq:fpstokes}
\begin{aligned}
 \FP\int_{\cF_\Gamma}\dd(F\cdot B\dd\tau)
  ={}&-\sum_{\mathfrak a}\FP_{T_{\mathfrak a}}
       \int_0^1(F_{\mathfrak a}\cdot B_{\mathfrak a})
                    (u+iT_{\mathfrak a})\dd u\\
     &-2\pi i\sum_p\Res_{\Gamma,p}(F,B).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Apply ordinary Stokes' formula with the discs removed and the
cusps truncated. The paired sides cancel by invariance of the
differential. Each top edge runs from right to left. Each inner
circle runs clockwise. In the coordinate $X=X_{\mathfrak z}(\tau)$
we have $\dd\tau=2i\Ima\mathfrak z\,(1-X)^{-2}\dd X$.
The term of order $m$ in the principal part gives the differential
\begin{equation*}
 2i\Ima\mathfrak z\,X^{-m}
  a_{\mathfrak z,m}\cdot (1-X)^{k-2}B(\mathfrak z_X)\dd X .
\end{equation*}
Only the coefficient of $X^{m-1}\bar X^0$ in the smooth factor
contributes to the limit. Each further surviving angular term
contains a positive power of the squared radius.
Multiplication by $-2\pi i/\omega_{\mathfrak z,N}$ and summation
give the last term of \eqref{eq:fpstokes} by
\eqref{eq:resfunctional}.
\end{proof}

\subsection{Unfolding and moving poles}\label{app:unfold}

For $\Rea s$ and $\Rea t$ large the series in
Lemma~\ref{lem:unfoldings} converge normally on the truncated
domain. We integrate each summand there and change variables.
The representation is unitary and the change in $v^k$ cancels
the two weight factors. Both $\dd\mu$ and the radii are
preserved, since $\Ima(\gamma\tau)=v/|c\tau+d|^2$ and
$|X_{\gamma\mathfrak z}(\gamma\tau)|=|X_{\mathfrak z}(\tau)|$.

For the parabolic series the translates fill a period strip
with all images of the discs and cusp neighbourhoods removed.
The top edge stays at $T_\infty$. In a cusp scaling the other
images have height
\begin{equation*}
 \frac{v}{|c\tau+d|^2}\le\frac{1}{c^2v},\qquad c\ne0 .
\end{equation*}
For $\Gamma_0(N)$ the nonzero $|c|$ are bounded below, since
each scaling is an integral matrix followed by a fixed diagonal
scaling. These images thus lie in $v\ll 1/\min_{\mathfrak a}
T_{\mathfrak a}$. For large cutoffs they miss the pole discs.

To bound the omitted integrals, divide the bottom of the strip
into bands $\epsilon\le v\le2\epsilon$ using smooth cutoffs
in $v/\epsilon$. Choose disjoint hyperbolic discs of fixed
radius about the distinct translates of the poles. A disc
meeting the band has centre $p=\gamma\mathfrak z$ of height
comparable to $\epsilon$, so
$|c\mathfrak z+d|^2\ll_{\mathfrak z}\epsilon^{-1}$.
There are $O(1+\epsilon^{-1})$ such bottom rows. Each determines
at most one centre modulo translations for a given $\mathfrak z$.
The hyperbolic area of the band is $O(\epsilon^{-1})$.
In the coordinate $(\tau-p)/\Ima p$ at a centre $p$,
Lemma~\ref{lem:circlefp} bounds the contribution of a pole
by finitely many derivatives of the test function. Thus if the
integral on each disc and the density relative to $\dd\mu$
outside the discs are $O(\epsilon^\sigma)$ with $\sigma>1$,
the band contributes $O(\epsilon^{\sigma-1})$.
Summing over $\epsilon=2^{-j}$ gives a vanishing tail. The
same bounds hold before the radii tend to zero. At the upper
end we first combine all terms with the same cutoff and then
apply \eqref{eq:cuspfp}.

For the elliptic series the sum over $\overline\Gamma$ fills
$\HH$ with the same exclusions. Only the seed at the centre
requires a principal value. Once the absolute integral outside
a fixed disc is finite, dominated convergence restores the other
deleted pieces. The factor $1/\omega_{\mathfrak z,N}$ in
\eqref{eq:elliptic} remains in the unfolded integral.
We continue the two unfolded integrals by their pairings on
the quotient, using \eqref{eq:parametrix} and \eqref{eq:cuspfp}.
When the exponent of $v$ vanishes we use \eqref{eq:fpcorrection}.

Finally let $\mathfrak z=x_0+iy_0$ vary with $y_0$ in a compact
subinterval of $(0,\infty)$. On a compact truncation the
singularities $\log|\tau-\gamma\mathfrak z|$ and
$1/(\tau-\gamma\mathfrak z)$ are locally integrable in the two
real coordinates of $\tau-\gamma\mathfrak z$. Only finitely many translates
meet the compact set. Fubini's theorem thus permits integration
over $x_0$ first. For higher coefficients we write
$\tau=\gamma\mathfrak z+w$ in each local integral. The pole is
now at $w=0$, so we may differentiate the smooth factors with
the disc fixed. Returning to $\tau$ gives the circular principal
values by \eqref{eq:purepv}. At an elliptic fixed point we sum
the local branches on a full disc before dividing by the
stabiliser order.

A single cusp height suffices above all these poles. After
integration over a period, subtract the explicit powers and
logarithms of Appendix~\ref{app:cusp}. If the remainder and its
required derivatives are bounded by an integrable function
uniformly in the parameters, ordinary Fubini and differentiation
under the integral apply to the remainder. The subtracted terms
are evaluated separately by \eqref{eq:cuspfp}. This also justifies
taking Laurent coefficients on a small circle in the parameter
whenever the same bound holds there.

\end{document}